\documentclass[10pt,a4paper]{article}
\usepackage[top=18mm,bottom=18mm,left=18mm,right=18mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,xcolor,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Variation of spherical harmonic sums on spheres},pdfauthor={Jiecheng Chen, Dashan Fan, Ziyao Liu}}
\newcommand{\1}{\mathbf 1}
\newcommand{\cD}{\mathcal D}
\newcommand{\cQ}{\mathcal Q}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\wh}{\widehat}

\newtheoremstyle{paper}{.5ex}{.5ex}{\normalfont}{}{\bfseries}{.}{.6em}{}
\theoremstyle{paper}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\usepackage{microtype}
\title{Variation of spherical harmonic sums on $\mathbb S^n$}
\author{%
Jiecheng Chen$^{1}$ \qquad Dashan Fan$^{1,2}$ \qquad Ziyao Liu$^{3,*}$\\[6pt]
\small $^{1}$Department of Mathematical Science, Zhejiang Normal University,\\[-1pt]
\small Jinhua, Zhejiang 321004, P. R. China\\[3pt]
\small $^{2}$Department of Mathematical Science, University of Wisconsin--Milwaukee,\\[-1pt]
\small Milwaukee, Wisconsin 53201, USA\\[3pt]
\small $^{3}$General Education College (Department of Military and Physical Education),\\[-1pt]
\small Jinhua University of Vocational Technology, Jinhua, Zhejiang 321016, P. R. China\\[3pt]
\small $^*$Corresponding author: \href{mailto:zyliu0604@163.com}{zyliu0604@163.com}}
\date{}
\begin{document}
\setlength{\abovedisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}
\setlength{\jot}{1pt}
\linespread{.96}\selectfont
\maketitle
\begin{abstract}
We study sharp spherical harmonic partial sums on $\mathbb S^n$, $n\ge2$.
For every $r>2$ we prove an $L^2$ variation estimate with squared spectral weight
$L_2^4L_3^{3/2}$, where $L_1(t)=1+\log(1+t)$ and $L_{j+1}=1+\log L_j$.
Consequently, double-logarithmic regularity of order greater than two implies
almost everywhere convergence. For $r=2$ we obtain the weight $L_1L_2^4$;
we also give lower bounds for square variation and an exact weighted
criterion for $1\le r<2$. The proof uses rotation generators, localized
thin spectral bands and finite-grid estimates.
\end{abstract}
\noindent\textit{Keywords:} spherical harmonics, variation, spectral sums, almost everywhere convergence.\\
\noindent\textit{2020 Mathematics Subject Classification:} 42B05, 42B25, 43A85.

\section{Introduction}
Let $n\ge2$, $h=n-1$, and $\mathbb S^n=\{x\in\mathbb R^{n+1}:|x|=1\}$. Denote by $\mathcal H_k$ the space of spherical harmonics of degree $k$ and by $P_k$ its orthogonal projection; see \cite[Chapters 1--2]{DaiXu}. Since $-\Delta_{\mathbb S^n}P_k=k(k+h)P_k$, we put
\[
 \Lambda=(-\Delta_{\mathbb S^n}+h^2/4)^{1/2},\qquad
 \mathcal N=\Lambda-h/2,\qquad
 \mathcal N P_k=kP_k,\qquad S_R=\sum_{0\le k\le R}P_k .
\]
For $1\le r<\infty$ and ordered $A$, put
\[
 V_K^r(a_t:t\in A)=\sup_{\mathcal I}
    \left(\sum_{(u,v]\in\mathcal I}|a_v-a_u|^r\right)^{1/r},\quad
 V^r=\sup_{K\in\mathbb N}V_K^r,\quad
 \mathcal V_r f= V^r(S_R f:R\ge-1).
\]
Here $\mathcal I$ consists of at most $K$ nonempty disjoint intervals with endpoints in $A$; $S_R=0$ for $R<0$. Set
\[
 \begin{gathered}
 L_1(t)=1+\log(1+t),\quad L_{i+1}=1+\log L_i,\\
 W_*=L_2^4L_3^{3/2},\quad W_2=L_1L_2^4,\quad
 \|f\|_w^2=\sum_{k\ge0}w(k)\|P_k f\|_2^2 .
\end{gathered}
\]

Carleson \cite{Carleson} settled almost everywhere convergence in $L^2(\mathbb S^1)$. The problem on $\mathbb S^n$, $n\ge2$, remains open; see \cite{BonamiClerc,SoggeRiesz,Meaney,LinWang} for related summability and convergence results. For related spectral convergence and variational inequalities see \cite{MMP,JSW}. For $r>2$, Oberlin et al. \cite{Oberlin} obtained the unweighted variation bound on $\mathbb S^1$, and Chen, Fan and Lin \cite{CFL} the squared weight $L_2^5$ for circular sums on $\mathbb T^2$. We adapt \cite{Torus,CFL} to oriented two-planes.

\begin{thm}\label{main}
For $n\ge2$ and $f\in L^2(\mathbb S^n)$,
\begin{align}
 \|\mathcal V_r f\|_2&\lesssim_{n,r}\|f\|_{W_*},\qquad 2<r<\infty,\label{goal}\\
 \|\mathcal V_2 f\|_2&\lesssim_n\|f\|_{W_2}.\label{goal2}
\end{align}
No restriction on the eigenspace components $P_k f$ is needed. In particular, $S_R f\to f$ almost everywhere if $\sum_k L_2(k)^{2\alpha}\|P_k f\|_2^2<\infty$ for some $\alpha>2$.
\end{thm}

\begin{center}
\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\definecolor{good}{RGB}{27,112,82}
\definecolor{bad}{RGB}{148,54,45}
\node[anchor=west] at (0,2.0) {$r>2$, squared weight $L_2^{2\alpha}$};
\draw[gray,densely dashed,thick] (0,1.15)--(5,1.15);
\draw[good,very thick] (5,1.15)--(10,1.15);
\draw[draw=good,fill=white,thick] (5,1.15) circle (2pt);
\node[below] at (5,1.15) {$2$};
\node[below] at (2.5,1.15) {not settled here};
\node[below,good] at (7.5,1.15) {strong type};
\node[anchor=west] at (0,.45) {$r=2$, squared weight $L_1^\gamma$};
\draw[bad,very thick] (0,-.4)--(5,-.4);
\draw[good,very thick] (5,-.4)--(10,-.4);
\draw[draw=black,fill=white,thick] (5,-.4) circle (2pt);
\node[below] at (5,-.4) {$1$};
\node[below,bad] at (2.5,-.4) {weak type fails};
\node[below,good] at (7.5,-.4) {strong type};
\end{tikzpicture}

\small Figure 1. Pure logarithmic weights; the two boundary values remain open here.
\end{minipage}
\end{center}

The pure weight $L_2^4$ is not obtained in \eqref{goal}. The weak square-variation bound fails for $L_2^\gamma$ ($\gamma<\infty$) and $L_1^\gamma$ ($\gamma<1$); see Theorem~\ref{hd:obstruction}. Necessity of $\alpha>2$ for fixed $r>2$ is not proved.

Let $J_\lambda(f)$ be the maximal number of disjoint increments of modulus greater than $\lambda$. Since both $\sup_{R\ge0}|S_Rf|$ and $\sup_{\lambda>0}\lambda J_\lambda(f)^{1/r}$ are bounded pointwise by $\mathcal V_r f$,
\[
 \big\|\sup_{R\ge0}|S_R f|\big\|_2+
 \big\|\sup_{\lambda>0}\lambda J_\lambda(f)^{1/r}\big\|_2
 \lesssim_{n,r}\|f\|_{W_*}.
\]
The sufficient pure double-logarithmic condition follows from $L_3^{3/2}\lesssim_\alpha L_2^{2\alpha-4}$ for every $\alpha>2$.

For $r>2$ put $\delta_r=1/2-1/r$. Write $F_J=(S_{2^{J+1}}-S_{2^J})f$ and $N=2^J$. 
For each annulus choose a continuous circle action $t\mapsto R_{J,t}$ in $SO(n+1)$ of period $2\pi$. Define
\[
 f_{k,m}(x)=\int_0^{2\pi}(P_k f)(R_{J,t}x)e^{-imt}\,\frac{dt}{2\pi},
 \qquad N<k\le2N,\quad m\in\mathbb Z .
\]
Since rotations commute with degree projections, all $(k,m)$ components are mutually orthogonal, and $P_kf=\sum_m f_{k,m}$. The sum is finite for every $k$. Let $g_J:\mathbb Z_{\ge0}\to\mathbb Z_{\ge0}$ be nondecreasing and write
\[
 D_{k,m}=|k-g_J(|m|)|,\qquad
 B_J=\sum_{s\ge0}\left(\sum_{\substack{N<k\le2N,\ m\in\mathbb Z\\D_{k,m}\ge2^s}}
                           \|f_{k,m}\|_2^2\right)^{1/2}.
\]

\begin{thm}\label{hd:orbit}
Uniformly over the circle actions and functions $g_J$, for $2<r<\infty$,
\begin{align*}
 \|\mathcal V_r f\|_2^2&\lesssim\delta_r^{-1}\|f\|_2^2+\sum_{J\ge0}B_J^2,\\
 \|\mathcal V_2 f\|_2^2&\lesssim\sum_{k\ge0}L_1(k)\|P_kf\|_2^2+\sum_{J\ge0}B_J^2.
\end{align*}
In particular, for every $\varepsilon>0$,
\begin{equation}\label{hd:dist}
 \sum_J B_J^2\lesssim_\varepsilon
 \sum_{k\ge2,m} L_1(D_{k,m})^2L_2(D_{k,m})^{1+\varepsilon}\|f_{k,m}\|_2^2 .
\end{equation}
If all nonzero components in the $J$th annulus satisfy $D_{k,m}\le M_J$, then
\begin{equation}\label{hd:block}
 B_J\lesssim L_1(M_J)\|F_J\|_2.
\end{equation}
\end{thm}

\begin{thm}\label{hd:below}
For $1\le r<2$ and every positive sequence $w(k)$, the following assertions are equivalent:
\[
 \begin{gathered}
 \|\mathcal V_rf\|_2\lesssim\|f\|_w
 \quad\Longleftrightarrow\quad
 \|\mathcal V_rf\|_{2,\infty}\lesssim\|f\|_w\quad\text{for finite sums}\\
 \Longleftrightarrow\quad \sum_k w(k)^{-r/(2-r)}<\infty .
 \end{gathered}
\]
\end{thm}

\begin{thm}\label{hd:obstruction}
For every integer grid $0\le R_0<\cdots<R_M$, $M\ge1$, the norm of $V^2(S_{R_i}:0\le i\le M)$ from $L^2$ to weak $L^2$ is at least $cL_2(M)^{1/2}$. On the full integer grid of $[N,2N]$, $N\ge2$, the norm is at least $c_nL_1(N)^{1/2}$ even on the subspace spanned by $(x_1+ix_2)^k$, $N<k\le2N$. Thus for $r=2$, no squared weight $L_2^\gamma$ with finite $\gamma$, or $L_1^\gamma$ with $\gamma<1$, yields a weak estimate. For $2<r\le3$, the best weak estimate constant with squared weight $L_2^\gamma$ satisfies
\begin{equation}\label{hd:cost}
 C_{r,\gamma}\gtrsim_{n,\gamma}
 (r-2)^{-1/2}\big(1+\log(1/(r-2))\big)^{-\gamma/2},
 \qquad\gamma\ge0.
\end{equation}
\end{thm}

In $n\ge3$ we derive the Euclidean reverse square-function and tube estimates from the scalar energy theorem and variational formula of the preprint \cite[Proposition 5.1]{Wave}. For $n=2$ we give direct proofs. Appendix~\ref{euclid} compares signed energies on common trial functions, related to \cite{Temur}, without its additional hypotheses. For a weak-type criterion see \cite{WeakCriterion}.

After localization in Section~\ref{caps}, we prove Theorem~\ref{main} in Section~\ref{coarse}. The remaining proofs are in Section~\ref{uncond}.

Throughout, $d\sigma$ is surface measure, $d$ is geodesic distance and $|E|$ denotes the underlying measure. Unless specified, $\|\cdot\|_2$ is on $\mathbb S^n$. The Euclidean Fourier kernel is $e^{-ix\cdot\xi}$, and $\|g\|_{2,\infty}=\sup_{\lambda>0}\lambda|\{|g|>\lambda\}|^{1/2}$. Write $A\lesssim B$ for $A\le CB$ and $A\sim B$ for two-sided inequalities. Constants depend on $n$ and fixed cutoffs unless indicated.

\section{Preliminary estimates}\label{caps}
\begin{prop}\label{euclidean}
Let $q\ge2$, $p=2n/(n-1)$, and
$A_1=(4+n/2)/p,\qquad A_2=4/p .$
Suppose the Fourier supports of $u_\theta$ are contained in fixed enlargements of caps of radial thickness $O(q^{-2})$ and angular aperture $O(q^{-1})$ about the unit sphere, with $q^{-1}$-separated center directions. Then
\begin{equation}\label{RS}
 \left\|\sum_\theta u_\theta\right\|_{L^p(\R^n)}
 \lesssim (1+\log q)^{A_1}
 \left\|\left(\sum_\theta|u_\theta|^2\right)^{1/2}\right\|_{L^p(\R^n)} .
\end{equation}
Let $\mathcal M_{q,b}$ take the supremum of averages of $|f|$ over tubes containing the point, of length $bq$ and width $b$ in each of the $n-1$ transverse directions. Uniformly for $b>0$,
\begin{equation}\label{NK}
 \|\mathcal M_{q,b} f\|_{L^n(\R^n)}
 \lesssim (1+\log q)^{A_2}\|f\|_{L^n(\R^n)} .
\end{equation}
\end{prop}

For $n=2$ take $A_1=0$, $A_2=1$; cf. the planar circular multiplier and Kakeya estimates in \cite{Cordoba}. Divide the circle into arcs of length $\le\pi/8$; within one arc and for large $q$, a point in a sum of two caps is
$2\cos((s-t)/2)e^{i(s+t)/2}+O(q^{-2}),$
where $s,t$ are actual frequency angles within $O(q^{-1})$ of the two center angles. Its argument determines $(s+t)/2$ up to $O(q^{-2})$ and its modulus determines $|s-t|$ up to $O(q^{-1})$, by $|\cos a-\cos b|\gtrsim|a-b|^2$ for $0\le a,b\le\pi/4$. Thus the unordered center pair has bounded multiplicity. Plancherel applied to the square of the sum gives
\[
 \|\textstyle\sum_\theta u_\theta\|_4^4
 \lesssim\sum_{\theta,\theta'}\|u_\theta u_{\theta'}\|_2^2
 =\|(\textstyle\sum_\theta |u_\theta|^2)^{1/2}\|_4^4.
\]
Doubling sides in \eqref{NK}, let $D(A)$ be the supremum of the centered rectangle maximal $L^2$ norms with fixed sides $a\ge b$, $a/b\le A$, initially over finite direction sets. Disk comparison gives $D(A)<\infty$. For linearized rectangles $R_x,R_y$ at angle $\theta$, put $d_0=\min(a,b+a|\sin\theta|)$. Intersection implies center displacement $O(a),O(d_0)$ along and across $R_x$. Rectangle area and strip overlap give
$(ab)^{-2}|R_x\cap R_y|\lesssim(ad_0)^{-1}.$
Round $d_0$ to dyadic widths in $[b,a]$. Each $TT^*$ kernel is bounded by the corresponding rectangle average with enlarged sides. Thus $D(A)^2\lesssim(1+\log A)D(A)$; use monotone convergence over a dense direction set.

Let $1\le W\le N$, $\ell=(NW)^{-1/2}$, $H=1+\log(N/W)$ and $\lambda\sim N$. Suppose that $|Y\cap B(x,\ell)|\le\eta|B(x,\ell)|$ for all centers and that $\supp\wh U\subset\{\xi:\big||\xi|-\lambda\big|\le CW\}$. Then
\begin{equation}\label{ED}
 \|\1_Y U\|_2^2\lesssim H^C\eta^{1/(2n)}\|U\|_2^2 .
\end{equation}
Following \cite{Torus}, cover the band by $W\times\ell^{-1}\times\cdots\times\ell^{-1}$ boxes on a $q^{-1}=\sqrt{W/N}$-separated net. Let $B_\theta$ be smooth real cutoffs equal to one on these boxes and supported in fixed enlargements, and $Q_\theta=1$ on $\supp B_\theta$ with support in $B(\lambda\theta,C/\ell)$. These balls have bounded overlap, and
\[
 \|(B_\theta f_\theta)_\theta\|_{L^p(\ell^2)}\lesssim H^{A_2/2}\|f\|_{L^p(\ell^2)},
 \qquad
 \sum_\theta |Q_\theta g|^2\lesssim R_\ell*|g|^2,\quad
 R_\ell(x)=\ell^{-n}(1+|x|^2/\ell^2)^{-2n}.
\]
For $w\ge0$, Cauchy--Schwarz and the Schwartz kernel bounds give
\[
 \int\sum_\theta|B_\theta f_\theta|^2w
 \lesssim\int\sum_\theta |f_\theta|^2\sum_{j\ge0}2^{-j}\mathcal M_{q,2^j\ell}w,
 \qquad q=(N/W)^{1/2}.
\]
Apply \eqref{NK} and $(p/2)'=n$. For the second estimate, $(1+|x-y|^2/\ell^2)^nK_{Q_\theta}(x-y)$ has unchanged Fourier support and $L^2$ norm $O(\ell^{-n/2})$. Apply Bessel's inequality to $g(y)(1+|x-y|^2/\ell^2)^{-n}$.

Put $Tf=\sum B_\theta f_\theta$. Scaling \eqref{RS} (Young's inequality for bounded $q$) and inserting $Q_\theta$ on the dual side give
\[
 \begin{aligned}
 \|\1_Y T\|_{L^p(\ell^2)\to L^p}&\lesssim H^{A_1+A_2/2},\\
 \|T^*(\1_Yg)\|_{L^p(\ell^2)}
 &\lesssim H^{A_2/2}\|(R_\ell*(\1_Y|g|^2))^{1/2}\|_p
 \lesssim H^{A_2/2}\eta^{1/(2n)}\|g\|_p .
 \end{aligned}
\]
Indeed, $\|R_\ell*\1_Y\|_\infty\lesssim\eta$, and $v\mapsto R_\ell*(\1_Yv)$ has $L^1,L^\infty$ norms $O(1),O(\eta)$. Interpolate at $p/2$ and take a square root. Duality and midpoint interpolation at $p,p'$ give squared loss $H^{A_1+A_2}$. Partition $\wh U$ among boxes to get \eqref{ED}.

For an oriented two-plane $P$, let $z_P(x)=\operatorname{proj}_{P^\perp}x$ and let $\phi$ be the polar angle in $P$. A geodesic tube is $U=\{\phi\in I,\ |z_P|<b/2\}$, where $|I|=a\le2\pi$, $1/N\le b\le\min(a,1)$ and $|U|\sim ab^{n-1}$. For $1\le W_0\le N$ define $p(a)=\max(1,W_0a)$ and
\[
 M_{N,W_0}f(x)=\sup_{U\ni x}\frac{1}{p(a)|U|}\int_U |f|\,d\sigma,\qquad
 \widetilde M_{N,W_0} f=M_{N,W_0}f+\frac{\|f\|_1}{W_0|\mathbb S^n|}.
\]
\begin{lem}\label{rect}
$\|\widetilde M_{N,W_0} f\|_n\lesssim (1+\log(N/W_0))^{A_2+2}\|f\|_n$.
\end{lem}
\begin{proof}
Take a finite set of poles $p$ such that for all $x,y$ some pole satisfies $\min(|x\cdot p|,|y\cdot p|)\ge c>0$ (use the longer of $x\pm y$ and compactness). The two branches
$u=x/(x\cdot p)-p\in p^\perp$
have bounded distortion. For fixed $x\in U$ use the charts containing $x$. The projected branches contain the image of $x$, have diameter $O(a)$ and, for $b<c/4$, distance $O(b)$ from $(P-p)\cap p^\perp$, since $|\operatorname{proj}_P p|\gtrsim c$ and $\operatorname{proj}_{P^\perp}(u+p)=O(b)$. Larger $b$ are covered by bounded balls. Hence finitely many Euclidean tube averages dominate each spherical average.

Group the lengths according to $2^{i-1}<W_0a\le2^i$ for $i\ge1$, and $W_0a\le1$ for $i=0$. Round both sides up to powers of two, giving $O((1+\log(N/W_0)+i)^2)$ pairs of lengths. Apply \eqref{NK} to each pair and sum with weights $O(2^{-i})$. Tubes with aspect ratio below two are handled by ball averages.
\end{proof}

\begin{lem}
Let $C_t$ be the Fourier projection onto $(-\infty,t]$ on the real line, or the corresponding prefix projection on the circle. For every finite $\Xi$ and $K\ge1$,
\begin{equation}\label{circle}
  \|V_K^2(C_t h:t\in\Xi)\|_2\lesssim\sqrt{\log(2K)}\|h\|_2 .
\end{equation}
\end{lem}
\begin{proof}
The real-line estimate is \cite[Proposition 2.1]{CFL}; $K$ counts disjoint increments, independently of $|\Xi|$. For a $2\pi$-periodic trigonometric polynomial $h$, take a Schwartz function $\varphi$ with compact Fourier support and $|\varphi|\ge1$ on $[-1,1]$. Put $h_D(x)=\varphi(x/D)h(x)$. For large $D$ the translated Fourier supports are disjoint. At the cutoff $\lfloor t\rfloor+1/2$ the real-line partial sum is the circle partial sum times $\varphi(x/D)$. Plancherel and periodicity give
\[
 \|h_D\|_2^2=D\|\varphi\|_2^2\|h\|_{L^2(\T)}^2,\qquad
 D\|V_K^2(C_t h:t\in\Xi)\|_{L^2(\T)}^2
 \lesssim\int_{-D}^D V_K^2(C_{\lfloor t\rfloor+1/2} h_D:t\in\Xi)^2\,dx.
\]
With normalized circle measure, \eqref{circle} follows by density and monotone convergence.
\end{proof}

Let $N=2^J$, $F=(S_{2N}-S_N)F$, $0\le j\le J$, $\mathcal G_j=N+N2^{-j}\{0,\ldots,2^j\}$ and $H_0=1+j$. The main annular estimate is
\begin{equation}\label{refinedgrid}
 \|V^r(S_R F:R\in\mathcal G_j)\|_2
 \lesssim_r L_1(H_0)^2 L_2(H_0)^{3/4}\|F\|_2,\quad r>2 .
\end{equation}
For lists of length $H_0^D$, \eqref{circle} costs $C_DL_1(H_0)^{1/2}$; the powers in \eqref{RS}, \eqref{NK} enter only through list counts. See Section~\ref{coarse}.

We use oriented two-planes in place of the single rotation axis on $\mathbb S^2$. Identify the Grassmannian $\mathcal G=G_2^+(\mathbb R^{n+1})$ with the unit simple bivectors $P=e_1\wedge e_2$, endowed with invariant probability measure $dP$ and chordal distance. Rotation in $P$ fixes $P^\perp$ pointwise. Its self-adjoint generator $J_P$ is $-i\partial_\phi$ in the coordinates
\[
 x=\sqrt{1-|z|^2}(e_1\cos\phi+e_2\sin\phi)+z,\qquad
 z=z_P(x)\in P^\perp,\quad |z|<1,\qquad d\sigma=d\phi\,dz .
\]
The metric factors $(1-|z|^2)^{-1}$ and $1-|z|^2$ cancel. Extend $J_B$ linearly to bivectors $B$. Set $D_P=\mathcal N-J_P$; its deficit on $J_P=m$ in $\mathcal H_k$ is $j=k-m$.

For $0\le j\le k$, the multiplicity of $m=k-j$ is $b_j=\binom{j+h-1}{h-1}$. The generators $x_1\pm i x_2$ and the $h$ transverse variables, modulo $|x|^2$, give the character
\[
 \frac{1-t^2}{(1-t u)(1-t u^{-1})(1-t)^h}
  =(1-t)^{-h}\sum_{m\in\mathbb Z} t^{|m|}u^m .
\]
In particular, $d_k=\dim\mathcal H_k=\binom{k+n}{n}-\binom{k+n-2}{n}\sim_n(1+k)^h$. For $N\ge1$ and $1\le W\le N$, set
\[
 L=\sqrt{NW},\qquad \ell=L^{-1},\qquad \tau=\sqrt{W/N},\qquad
 d\mu(P)=\tau^{-2h}\,dP.
\]
The parameter $L$ denotes the transverse frequency scale below. Choose a real smooth function $\chi$ supported in a fixed interval $[c,C]\subset (0,\infty)$, equal to one on the required range of $k/N$. Choose a real smooth function $\zeta$ equal to one near zero and supported in $(-c/2,c/2)\cap(-1/8,1/8)$. Define
\[
 S_W^\zeta=\sum_{j\ge0}b_j\zeta(j/W)^2\sim W^h,\qquad
 M_{P,W}=\chi(\mathcal N/N)
 \left(\frac{(W/N)^h d_{\mathcal N}}{S_W^\zeta}\right)^{1/2}\zeta(D_P/W).
\]
The degree factor is uniformly smooth in $k/N$ on the support. An invariant kernel on $\mathcal H_k$ is zonal in each variable and hence scalar by zonal uniqueness and transitivity. Taking traces gives
\begin{equation}\label{s4:25}
 \int_{\mathcal G} M_{P,W}^2\,d\mu(P)=\chi(\mathcal N/N)^2 .
\end{equation}
Each fixed enlarged projection $\Pi_P=\1_{\{k\sim N,\ D_P\le C_1W+C_2\}}$ likewise satisfies $\int\Pi_P\,d\mu(P)\lesssim I$. Its relative rank in each degree is $O((W/N)^h)$; when $W$ and $N$ are comparable, use the trivial bound one.

\medskip
Complete $e_1,e_2$ to an orthonormal basis. For the coordinate bivectors $B=e_i\wedge e_j$, $i<j$, we have
\[
 \mathcal L_P:=\sum_{B\ne P}J_B^2=-\Delta-J_P^2,\qquad
 k(k+h)-m^2\lesssim NW\quad(\Pi_P).
\]
Call the $J_B$ in this sum transverse generators. Conjugation by rotations in $P$ shows that they preserve $k$ and change $m$ by at most one. Coordinate multiplication $X$ changes $k$ by $\pm1$, by the decomposition of a coordinate times a harmonic polynomial into a harmonic polynomial and $|x|^2$ times a harmonic polynomial. It changes $m$ by at most one. For input block $(k,m)$ and output block $(k',m')$, write $j'=k'-m'$. The corresponding matrix blocks satisfy
$(k+k'+h)[D_P,X]=[\mathcal L_P,X]-(j+j'+h)[J_P,X].$
Since $[J_B,X]$ is multiplication by a linear function, expansion of $[\mathcal L_P,X]$ and the bound $\|J_B\Pi_P\|\lesssim L$ for $B\ne P$ give norm $O(L)$ on the enlarged cap. The second term costs $O(W)$ per block. The bounded number of adjacent blocks gives $\|[D_P,X]\Pi_P\|\lesssim\tau$. For a transverse coordinate $z_i$, the longitude frequency is unchanged and $|k'-k|=1$, so multiplication by $z_i$ itself costs $O(\tau)$ on the enlarged cap. Iterating, for any ordered product $\mathcal J$ of $a$ axial and $b$ transverse generators and integer $q\ge0$, we obtain
\begin{equation}\label{capmom}
 \|\mathcal J\Pi_P\|_{2\to2}\lesssim_{a,b}N^aL^b,\qquad
 \||z|^q\Pi_P\|_{2\to2}\lesssim_q\tau^q .
\end{equation}
Each multiplication by a coordinate or application of a generator enlarges the degree and deficit ranges by only a fixed amount. A fixed number of iterations preserves these estimates.

Set $C_i=(\operatorname{ad}_X)^i\Lambda$, where $\operatorname{ad}_X A=[X,A]$. On degrees comparable to $N$, $\|C_i\|\lesssim_i N^{1-i}$ for $i\ge1$. The case $i=1$ follows from the degree shifts. For $i\ge2$, use
\[
 \Lambda C_i+C_i\Lambda
 =(\operatorname{ad}_X)^i\Lambda^2-\sum_{s=1}^{i-1}\binom is C_s C_{i-s}.
\]
The first term is bounded for $i=2$ and vanishes for $i>2$. Each $C_s$ shifts degrees by at most $s$. Induction shows that the right side $R_i$ has norm $O_i(N^{2-i})$ on the relevant blocks. Integrating $e^{-t\Lambda}R_i e^{-t\Lambda}$ between these blocks from zero to infinity gives $C_i$ and an extra factor $O(N^{-1})$. Bounded $N$ follows directly from the finite degree shifts. Polarization gives the mixed estimates since coordinates commute. For $D_P$, commutators of order $i\ge2$ are the same, and $N^{1-i}/W\le\ell^i$. For first order use $\tau/W=\ell$. Iterate the identity
\[
 [X,e^{itD_P/W}]=\frac{it}{W}\int_0^1
 e^{i(1-s)tD_P/W}[X,D_P]e^{istD_P/W}\,ds
\]
and apply Fourier inversion to get $\|\operatorname{ad}_x^\beta M_{P,W}\|\lesssim_\beta \ell^{|\beta|}$ for any mixed coordinate commutator $\beta$. Commuting the degree factor costs $N^{-1}$ each time. To apply the cap estimates in the integral, first expand the commutator into coordinate products. The output vanishes for inputs outside the joint support obtained by enlarging the degree band by $|\beta|$ and the deficit range by $2|\beta|$. On this support the exponentials preserve both indices, while intermediate coordinate multiplications shift them only by bounded amounts. The averaged relative-rank bound therefore gives
\begin{equation}\label{s4:26}
 \int\|(\operatorname{ad}_x^\beta M_{P,W})g\|_2^2\,d\mu(P)
 \lesssim_\beta\ell^{2|\beta|}\|g\|_2^2 .
\end{equation}
Translation in the deficit Fourier transform gives a polynomial cost in $1+|u|$ for $e^{iuD_P/W}M_{P,W}$, also for fixed enlarged caps with uniformly bounded rescaled symbols.

Partition the sphere into cells $Q$ of diameter $O(\ell)$ whose centers $x_Q$ have bounded local multiplicity at scale $\ell$. We may use Voronoi cells of a maximal separated net or comparable coordinate cubes. Set $\omega_Q=(1+|x-x_Q|^2/\ell^2)^{10n}$. Then
\begin{equation}\label{s4:27}
 \int\|\omega_Q M_{P,W}g\|_2^2\,d\mu(P)\lesssim\|g\|_2^2
 \quad(\supp g\subset Q),\qquad \sup_x\sum_Q\omega_Q(x)^{-1}\lesssim1 .
\end{equation}
Commute the factors $(x-x_Q)/\ell$ to the right of $M_{P,W}$ and use \eqref{s4:26} for the first estimate. Packing gives the second. The first estimate holds with any fixed positive exponent in the weight. By duality, for each $a>0$,
\begin{equation}\label{locsyn}
 \left\|\1_Q\int M_{P,W} H_P\,d\mu(P)\right\|_2^2
 \lesssim_a\iint (1+\dist(x,Q)/\ell)^{-a}
                  |H_P(x)|^2\,d\sigma(x)\,d\mu(P).
\end{equation}
Both \eqref{s4:27} and \eqref{locsyn} also hold with $e^{iuD_P/W}M_{P,W}$, at polynomial cost in $1+|u|$.

\medskip
Let the joint spectrum of $U$ satisfy $0\le D_P\le W/4$. On any translated grid of spacing $W$, for every integer $K\ge1$,
\begin{equation}\label{s4:28}
 \|V_K^2(S_a U:a\in b+W\mathbb Z)\|_2
 \lesssim\sqrt{\log(2K)}\|U\|_2 .
\end{equation}
The difference $S_aU-\1_{\{J_P\le a\}}U$ has $a<k\le a+W/4$. Distinct endpoints give disjoint error bands and each endpoint is used at most twice. Bound the error by twice the square function, apply \eqref{circle} at fixed $z$, and integrate. Reversing the degree order has no effect.

\begin{prop}\label{list}
At each point, choose measurably a finite disjoint family of intervals $I_i(x)=(a_i(x),b_i(x)]$ in a fixed annulus of degrees comparable to $N$, with endpoints on the grid of \eqref{s4:28}. Write $P_{(a,b]}=S_b-S_a$. Suppose each $Q$ has a list of at most $K$ points containing every endpoint of the chosen nonempty intervals wherever the corresponding test $g_i$ is nonzero. Then
\begin{equation}\label{s4:24}
 \left\|\sum_{i,I}P_I(\1_{\{I_i=I\}}g_i)\right\|_2
 \lesssim (\log(2K))^{3/2}\left(\sum_i\|g_i\|_2^2\right)^{1/2}.
\end{equation}
\end{prop}
\begin{proof}
First fix at most $B$ disjoint blocks $I$ in each $Q$, with tests $g_{Q,I}$ supported in $Q$. Pair with $F$ in the frequency annulus and take $\chi=1$ on that annulus. By \eqref{s4:25}, the pairing is the integral over $P$ of $\sum_{Q,I}\langle M_{P,W}g_{Q,I},P_I M_{P,W}F\rangle$. Apply Cauchy--Schwarz with weights $\omega_Q,\omega_Q^{-1}$. By \eqref{s4:27}, the squared test factor is at most $C\sum_{Q,I}\|g_{Q,I}\|_2^2$. In the other factor take the common supremum over all such interval families, sum the reciprocal weights, and apply \eqref{s4:28} and \eqref{s4:25}. We obtain
\begin{equation}\label{capsingle}
 \left\|\sum_{Q,I}P_I g_{Q,I}\right\|_2^2
 \lesssim \log(2B)\sum_{Q,I}\|g_{Q,I}\|_2^2 .
\end{equation}
Discard cells with no nonempty choice. Order the remaining lists and repeat their last entries to make the number of gaps a power of two. Split each selected segment into maximal dyadic blocks of gap indices. At most two blocks per segment occur at each level, and each nonempty block carries at most one test at any point. Hence, after merging tests for the same block, the squared cost per level is at most $2\sum_i\|g_i\|_2^2$. Apply \eqref{capsingle} with $B\le2K$, then sum the norms over $O(\log(2K))$ levels.
\end{proof}

\medskip
\begin{lem}\label{comm}
Let $N$ be sufficiently large that the annuli used have $k\sim N$. Suppose $p_\nu$ is supported in a band of width $O(W)$ centered at $S_\nu$ in $\lambda\sim N$, and $|\partial^a p_\nu|\lesssim_a W^{-a}$. Write $T_\nu=p_\nu(\Lambda)$ and $A_{\nu,P}=T_\nu M_{P,W}$, taking the degree cutoff in \eqref{s4:25} equal to one on these bands. There exists a smooth joint cutoff $\Pi_{\nu,P}$ such that $A_{\nu,P}\Pi_{\nu,P}=A_{\nu,P}$ and, for each $a>0$,
\begin{align}
 \int|\Pi_{\nu,P}f(x)|^2\,d\mu(P)
 &\lesssim_a L^n\int(1+L\,d(x,y))^{-a}|f(y)|^2\,d\sigma(y),\label{s4:29}\\
 |A_{\nu,P}(x,y)|
 &\lesssim_a W L^h(1+W d_{\mathbb T}(\phi_x,\phi_y)
                      +L|z_x-z_y|)^{-a},\quad |z_x|\le1/2 .\label{s4:30}
\end{align}
Here $z_x=z_P(x)$ and $d_{\mathbb T}$ is circle distance. Moreover,
\begin{equation}\label{s4:31}
 \sup_{P}\|A_{\nu,P}\|_{p\to p}\lesssim1,\qquad
 \|T_\nu\|_{p\to p}\lesssim (N/W)^h,\qquad 1\le p\le\infty .
\end{equation}
\end{lem}
\begin{proof}
Take $\Pi_{\nu,P}$ as smooth cutoffs in $(\Lambda-S_\nu)/L$, $\mathcal N/N$ and $D_P/W$ with fixed enlarged supports. The longitude frequencies occupy an interval of length $O(R)$, where $R=W$ or $L$ for narrow or wide support. Demodulate by its center. For $|z|\le3/4$, the coordinate derivatives $\partial_{z_i}$ are bounded smooth combinations of transverse rotations, obtained by dividing the corresponding rotations by $\sqrt{1-|z|^2}$. By \eqref{capmom},
\[
 \|\partial_\phi^b\partial_z^\beta u\|_2\lesssim R^b L^{|\beta|}\|u\|_2
\]
for the demodulated function. Scaled Sobolev embedding on boxes with sides $c/R,c/L,\ldots,c/L$ bounds squared point evaluation by $CRL^h$ on $|z|\le1/2$.

For $|z|>1/2$, choose $|z_i|\ge 1/(2\sqrt h)$, multiply by $z_i^q$, apply \eqref{capmom}, and then use the addition formula on the enlarged degree band. The squared norm is $O_q(RN^h\tau^{2q})$. Since $N/L=1/\tau$, sufficiently large $q$ gives any further power of $\tau$. Fixed enlargements preserve the point evaluation estimate.

For the wide cutoff the commutators in \eqref{s4:26} cost $\ell$ per coordinate. For its kernel $K_P(x,y)$ set
\[
 v_P(y)=(1+L^2|x-y|^2)^b\overline{K_P(x,y)},\qquad
 \|v_P\|_2\lesssim_b L^{n/2},\quad \Pi_P v_P=v_P,
\]
where $\Pi_P$ is the enlarged cap. By \eqref{s4:25},
\[
 \int |\langle g,v_P\rangle|^2d\mu(P)
 \lesssim_b L^n\int\|\Pi_Pg\|_2^2d\mu(P)
 \lesssim_b L^n\|g\|_2^2.
\]
Taking $g(y)=(1+L^2|x-y|^2)^{-b}f(y)$, $4b\ge a$, gives \eqref{s4:29}.

For the narrow cutoff the coordinate costs in $P$ and $P^\perp$ are $W^{-1}$ and $\ell$, respectively: $[z_i,\Lambda]=[z_i,D_P]$ costs $\tau$ on the enlarged cap, and $N^{1-j}/W\le\ell^j$ for $j\ge2$. Put
$\rho_P(x,y)=W|x-y|+L|z_x-z_y|.$
The row and column $L^2$ norms of the kernel multiplied by $(1+\rho_P)^b$ are $O_b((WL^h)^{1/2})$, by point evaluation; the same holds for an enlarged cutoff $\widetilde A$. From $A_{\nu,P}=A_{\nu,P}\widetilde A$, the triangle inequality for $\rho_P$ and Cauchy--Schwarz,
\[
 |A_{\nu,P}(x,y)|\lesssim_b WL^h(1+\rho_P(x,y))^{-b}.
\]
For $|z_x|\le1/2$, chordal distance controls longitude when $|z_y|\le3/4$; otherwise $L|z_x-z_y|$ absorbs it. This gives \eqref{s4:30}, with integrable row norms in cylindrical coordinates. On $|z_x|>1/2$ the extra $\tau^q$ absorbs $WL^hW^{-n}=\tau^{-h}$ in the isotropic integral. Apply the same argument to the adjoint. Thus the first bound of \eqref{s4:31} holds, also for $T_\nu M_{P,W}^2$; its angular integral and \eqref{s4:25} give the second.
\end{proof}

\medskip
Fix a degree $k\ge1$ and planes $P,Q$. Put $\alpha=\langle P,Q\rangle$ and $A=k(1-\alpha)=k|P-Q|^2/2$. On $D_Q\le j$,
\[
 D_P-A=\alpha D_Q-J_{P-\alpha Q},\qquad
 \|(D_P-A)\1_{\{D_Q\le j\}}\|\le j+C|P-Q|\sqrt{k(j+1)} .
\]
As $P-\alpha Q$ has only transverse components relative to $Q$, the identity for $\mathcal L_Q$ in this degree gives the bound. Each application increases the $Q$-deficit by at most one. For $A\ge C_0(j+1)$ with $C_0$ sufficiently large, the bound is still $\le A/4$ after increasing $j$ by $\lfloor c_0 A\rfloor$ for sufficiently small $c_0$. Iteration and the spectral theorem give
\begin{equation}\label{sep}
 \|\1_{\{|D_P-A|\ge A/2\}}\1_{\{D_Q\le j\}}P_k\|_{2\to2}
 \lesssim e^{-c A}.
\end{equation}
This controls products of separated caps and the error of enlarging a cap about a nearby plane. In the latter case, if $A\le C_1W$ and $j\le C_1W$, iterate the preceding operator bound $\lfloor W\rfloor$ times, each factor costing $O_{C_1}(W)$. For sufficiently large $C_2$, the norm of $\1_{\{D_P>C_2W\}}\1_{\{D_Q\le j\}}P_k$ is thus $O(e^{-cW})$. For fixed $a>0$, if $A,j\le c_1 aW$ with sufficiently small $c_1$, choose $\lfloor c_1 aW\rfloor$ iterations to use output threshold $aW$. Indeed, if $c_1aW\ge1$, each factor costs at most $aW/4$, while on the output $|D_P-A|\ge aW/2$. For the remaining bounded $W$, use the trivial bound.

Graph coordinates from $P$ to $P^\perp$ give real dimension $2h$ for $\mathcal G$. A plane net of spacing $c\tau$ has $O((1+R)^{2h})$ points in each ball of radius $R\tau$. For the preceding fixed enlarged caps $\Pi_P$, the row and column sums of operator norms of $(\Pi_P\Pi_Q)_{P,Q}$ are uniformly bounded. For $|P-Q|\le C\tau$, use the trivial bound; for larger distances use \eqref{sep} to obtain $\exp(-cN|P-Q|^2)$ and sum dyadic shells. The matrix norm estimate gives $\sum_P\|\Pi_P f\|_2^2\lesssim\|f\|_2^2$.

Finally, choose $\psi_{k,P}(x)=c_{k,n}(x\cdot(e_1+i e_2))^k$ of $L^2$ norm one. This is a spherical harmonic of deficit $D_P=0$. Choose a basis measurably for each oriented plane; this affects only the phase. Set $\mathcal C f(k,P)=\sqrt{d_k}\langle P_k f,\psi_{k,P}\rangle$. With counting measure in degree and probability measure $dP$ in planes, the averaging argument of \eqref{s4:25} shows that $\mathcal C$ is an isometry. The next estimate allows changes in the exact deficit support. For $k\ge1$, $v\in\mathcal H_k$, any $Q$ and integer $p\ge1$,
\begin{equation}\label{coherent}
 \int_{\mathcal G}|P-Q|^{2p}|\mathcal C v(k,P)|^2\,dP
 \lesssim_p k^{-p}\|(1+D_Q)^{p/2}v\|_2^2.
\end{equation}
The quadratic form on the left is invariant under rotations in $Q$, so distinct $J_Q$ frequencies are orthogonal in the form. Fix a frequency of deficit $j$. On $k|P-Q|^2\lesssim j+1$, use the isometry. Outside this region, with the constant sufficiently large, apply \eqref{sep} to the pairing of $v$ and $\psi_{k,P}$. The remaining integral is at most
\[
 C d_k\|v\|_2^2\int_{\mathcal G}|P-Q|^{2p}
      e^{-ck|P-Q|^2}\,dP\lesssim_p k^{-p}\|v\|_2^2
\]
by the $2h$-dimensional volume growth and $d_k\lesssim k^h$. This treats the whole eigenspace of each longitude frequency.

Write $\Delta_S$ for the Laplacian on the unit sphere $\mathbb S^n$. We use the Euclidean estimate \eqref{ED}. For widths at least $N^{1/3}$, normal coordinates suffice. For thinner bands, first localize angular momentum at width $N^{1/3}$, then remove the principal quadratic metric error by phase and coordinate changes.

\begin{thm}\label{thin}
Let $1\le W\le N$, $\ell=(NW)^{-1/2}$ and $H=1+\log(N/W)$. Suppose the $\Lambda$-spectrum of $U$ lies in an interval of length at most $C_0W$ in the fixed annulus $\Lambda\sim N$. Assume $0<\eta\le1$ and
$|Y\cap B(x,\ell)|\le\eta\ell^n\qquad (x\in\mathbb S^n).$
Then
\begin{equation}\label{hd:thin}
 \|\1_Y U\|_2^2\lesssim H^C\eta^{1/(4n)}\|U\|_2^2 .
\end{equation}
The constant is independent of $N,W,Y$ and the location of the spectral interval.
\end{thm}

\begin{proof}

Let $\lambda\sim N$ be the interval center and $c=1/(2n)$. Suppose $E\subset\R^n$ has density at most $C\eta$ in balls of radius $\ell$. For $v\in C^\infty_c(\R^n)$ write
$\mathcal A(v)=\|v\|_2^2+(NW)^{-2}\|(\Delta_{\R^n}+\lambda^2)v\|_2^2 .$
We first prove
\begin{equation}\label{hd:quasi}
 \|\1_E v\|_2^2\lesssim \big(H^C\eta^c+(W/N)^2\big)\mathcal A(v).
\end{equation}
Inside $\lambda/2\le|\xi|\le2\lambda$, use bands $jW\le|\xi|-\lambda<(j+1)W$, $j\in\Z$, with corresponding projections $v_j$. Apply \eqref{ED} separately to these bands, then Cauchy--Schwarz to the sum of norms with weights $(1+|j|)^{-1}$. By Plancherel, $\sum_j(1+|j|)^2\|v_j\|_2^2\lesssim\mathcal A(v)$. Outside the annulus, $\big| |\xi|^2-\lambda^2\big|\gtrsim N^2$. This proves \eqref{hd:quasi}. In charts of uniformly bounded two-sided distortion, covering by comparable balls shows that the image of $Y$ satisfies the density condition on $E$.

We also have the elementary estimate for every $U$ in the theorem,
\begin{equation}\label{hd:bern}
 \|\1_Y U\|_2^2\lesssim \eta (N/W)^{n/2}\|U\|_2^2 .
\end{equation}
Take bounded-overlap balls $B$ of radius $N^{-1}$ with doubles of bounded overlap. For an integer $b>n/2$, local Sobolev embedding gives
\[
 \sum_B \sup_B|U|^2\lesssim N^n\sum_{j=0}^bN^{-2j}\|\nabla^j U\|_2^2\lesssim N^n\|U\|_2^2.
\]
Here rotations commute with $\Delta_S$, have norm $O(N)$ on the band, and generate coordinate derivatives in a finite atlas. Since $|B\cap Y|\lesssim\eta\ell^n$, we obtain \eqref{hd:bern}. If the spherical estimate has squared error $(W/N)^2\|U\|_2^2$, use
\[
 \min\big((W/N)^2,\eta(N/W)^{n/2}\big)\le\eta^{4/(n+4)}\le\eta^c .
\]
Bounded $N$ is covered directly by \eqref{hd:bern}.

\noindent Assume $W\ge N^{1/3}$.
Take normal coordinate charts of radius $c_0/W$ for a fixed small $c_0$, and a bounded-overlap family of smooth cutoffs $\chi_i$ such that $\sum_i\chi_i^2\sim1$ and derivatives of order $b$ are $O_b(W^b)$. Extend $v_i=\chi_i U$ in these coordinates by zero. The metric differs from the Euclidean metric by $O(W^{-2})$, and its first derivatives are $O(W^{-1})$. The product rule and the derivative bounds give
\[
 \begin{aligned}
 \left(\sum_i\|(\Delta_{\R^n}+\lambda^2)v_i\|_2^2\right)^{1/2}
 &\lesssim \|(\Delta_S+\lambda^2)U\|_2
     +(NW+W^2+N^2/W^2+N/W)\|U\|_2\\
 &\lesssim NW\|U\|_2 .
 \end{aligned}
\]
For the last inequality use $\Lambda^2=-\Delta_S+h^2/4$ and $N\le W^3$. Sum \eqref{hd:quasi} over $i$ and apply \eqref{hd:bern}. In this range the exponent obtained is $c$.

\noindent
Now let $W<W'=N^{1/3}$. Set $L'=\sqrt{NW'}=N^{2/3}$, $\tau'=L'/N=N^{-1/3}$ and $r_0=1/L'$. First prove
\begin{equation}\label{hd:capthin}
 \|\1_Y u\|_2^2\lesssim H^C\eta^c\|u\|_2^2
\end{equation}
where $u$ has the same radial restriction as $U$ and satisfies the deficit bound $D_P=\mathcal N-J_P\le C W'$ relative to some oriented two-plane $P$. The density condition remains at radius $\ell$ for the original width $W$. Use coordinates
\[
 x=(\sqrt{1-|z|^2}\cos s,\sqrt{1-|z|^2}\sin s,z),
 \qquad z\in\R^h,\quad |z|<1,\quad h=n-1 .
\]
The first two coordinates correspond to $P$ and $J_P=-i\partial_s$. Put $D=z\cdot\nabla_z$. The area element and Laplacian are
\[
 d\sigma=ds\,dz,\qquad
 \Delta_S=(1-|z|^2)^{-1}\partial_s^2+\Delta_z-D^2-hD.
\]
The inverse metric in $z$ is $I-zz^\top$, and its determinant cancels the longitude factor. By \eqref{capmom}, the norm on $|z|\ge1/2$ is at most $O_b((\tau')^b)\|u\|_2$ for any fixed $b$. Cover the remaining region by a fixed number of charts, allowing a different longitude origin in each. Take a smooth cutoff $\chi$ supported in $|s|<\pi/3$, $|z|<3/4$, and put $A=e^{-i\lambda s}\chi u$. Then
\begin{equation}\label{hd:der}
 \||z|^a\partial_z^\beta\partial_s^j A\|_2
 \lesssim_{a,\beta,j}(\tau')^a (L')^{|\beta|}(W')^j\|u\|_2 .
\end{equation}
Here $|J_P-\lambda|\lesssim W'$ on the cap. In the chart, $\partial_{z_i}$ is a smooth bounded combination of rotations in planes $(1,i+2)$ and $(2,i+2)$, with coefficients $\cos s/\sqrt{1-|z|^2}$ and $\sin s/\sqrt{1-|z|^2}$ under the corresponding sign conventions. By \eqref{capmom}, each such rotation costs $O(L')$, preserves degree and shifts the magnetic quantum number by at most one. Each multiplication by $z_i$ costs $O(\tau')$, changes degree by at most one and preserves that number. Expand by the product rule to obtain \eqref{hd:der}.

We have the identity
\[
 \begin{aligned}
 e^{-i\lambda s}(\Delta_S+\lambda^2)(\chi u)
 &= (2i\lambda\partial_s+\Delta_z-\lambda^2|z|^2)A\\
 &\quad+\frac{\partial_s^2 A+2i\lambda|z|^2\partial_s A-\lambda^2|z|^4A}
                  {1-|z|^2}-D^2 A-hDA .
 \end{aligned}
\]
The left side has norm $O(NW)\|u\|_2$, including the first-order commutator with $\chi$. By $\tau' L'=N(\tau')^2=W'$ and \eqref{hd:der}, each remainder has norm at most $C(W')^2\|u\|_2$, and $(W')^2\le NW$. Retaining the quadratic potential in the first line, use the lens transform
\[
 t=\tan s,\qquad a=\sec s,\qquad y=az,\qquad
 A(s,z)=a^{h/2}e^{-i\lambda t|z|^2/2}B(t,y).
\]
Differentiating, using $\partial_s t=a^2$ and $\partial_s a=at$, gives
\begin{equation*}
 (2i\lambda\partial_s+\Delta_z-\lambda^2|z|^2)A
 =a^{h/2+2}e^{-i\lambda t|z|^2/2}(2i\lambda\partial_t+\Delta_y)B .
\end{equation*}
At fixed $y$, differentiation in $t$ of a function of $(s,z)$ is $a^{-2}(\partial_s-tD)$. The first derivative of the phase in the inverse transform contributes a bounded multiple of $\lambda |z|^2$, and the second derivative produces at most two such factors. By \eqref{hd:der}, $\|\partial_t^2 B\|_2\lesssim(W')^2\|u\|_2$. Extend $v=e^{i\lambda t}B$ by zero. Both the coordinate change and the amplitude factors have uniformly bounded two-sided distortion, and
\[
 (\Delta_{\R^n}+\lambda^2)v
 =e^{i\lambda t}(2i\lambda\partial_t+\Delta_y+\partial_t^2)B,\qquad
 \mathcal A(v)\lesssim \|u\|_2^2 .
\]
Apply \eqref{hd:quasi} and sum over the fixed number of charts. Taking $b\ge3$ on the omitted region bounds the squared error by $C(W/N)^2\|u\|_2^2$. Now \eqref{hd:bern} gives \eqref{hd:capthin}.

\noindent
Use Voronoi cells $Q$ of spacing $r_0$, and let $Z$ be the union of cells with $|Y\cap Q|>\sqrt\eta\,|Q|$. Each ball of radius $r_0$ meets boundedly many cells; on $Y\setminus Z$ the wide-band estimate just proved applies at width $W'$ with density $O(\sqrt\eta)$. This gives the required bound there.

For $j\ge0$, let $Z_j$ be the $2^jr_0$-neighborhood of $Z$. In each ball of radius $\ell$,
$|Z_j\cap B(x,\ell)|\lesssim 2^{2jn}\sqrt\eta\,\ell^n .$
Indeed, each enlarged cell has measure at most $C2^{jn}|Q|$. Since $r_0\le\ell$, the contributing cells before enlargement lie in a ball of radius $C2^j\ell$. Cover this by $O(2^{jn})$ balls of radius $\ell$, and use the density condition on $Y$ and the definition of $Z$.

Use the frame of Section \ref{caps} at width $W'$, writing $u_P=M_{P,W'}U$ and $d\mu'(P)=(N/W')^h\,dP$. In particular, $U=\int M_{P,W'}u_P\,d\mu'(P)$ and $\int\|u_P\|_2^2\,d\mu'(P)=\|U\|_2^2$. Apply \eqref{locsyn} on each selected cell and use packing. For every $b>0$,
\begin{equation}\label{hd:syn}
 \|\1_Z U\|_2^2
 \lesssim_b \int\sum_{j\ge0}2^{-jb}\|\1_{Z_j}u_P\|_2^2\,d\mu'(P).
\end{equation}
Indeed, at each $x$ the sum of cell weights of decay order $b+n+1$ is at most $C_b(1+\dist(x,Z)/r_0)^{-b}$. Since $M_{P,W'}$ preserves the original radial band, apply \eqref{hd:capthin} termwise with density $C2^{2jn}\sqrt\eta$, using the trivial estimate if this exceeds one. Sum with $b>2nc$ to obtain \eqref{hd:thin}.
\end{proof}

\medskip
\begin{prop}\label{smooth}
Let $1\le W_0\le W\le N$, $H=1+\log(N/W_0)$, $\ell=(NW)^{-1/2}$ and $p(a)=\max(1,W_0a)$. Let $T_\nu=p_\nu(\Lambda)$, with smooth symbols supported in intervals of length $O(W)$ in a fixed annulus comparable to $N$, centers $S_\nu$ separated by at least $c_0 W$, and $|\partial^j p_\nu|\lesssim_j W^{-j}$. We allow boundedly many such families, so $\sup_t\#\{\nu:|S_\nu-t|\le W\}\le C$. Suppose $f\in L^2$ vanishes outside $E$. Assume the density of $Y$ is at most $\delta p(a)$ in every geodesic tube meeting $E$ with length $a\le2\pi$ and transverse width $\ell\le b\le\min(a,1)$, where $0<\delta\le1$. Then
\begin{equation}\label{s3:smooth}
 \sum_\nu\|\1_Y T_\nu f\|_2^2\lesssim H^C \delta^{1/(8n)}\|f\|_2^2 .
\end{equation}
\end{prop}
\begin{proof}
Assume $E$ is nonempty. For bounded $N$, cover the sphere by boundedly many tubes of width one whose central great circles pass through a point of $E$, and use the finite-dimensional projection bound. Take $B\ge2$ to be specified. Set $\tau=\sqrt{W/N}=W\ell$ and $E^+=\{x:\dist(x,E)<B\ell\}$. Use Voronoi cells at scale $\ell$. Let $Z$ be the union of cells $Q$ satisfying $|Y\cap Q|>\sqrt\delta\,|Q|$, and set $Z^+=\{x:\dist(x,Z)<B\ell\}$. By Theorem \ref{thin} and bounded spectral overlap,
\[
 \sum_\nu\|\1_{Y\setminus Z}T_\nu f\|_2^2
 \lesssim H^C\delta^{1/(8n)}\|f\|_2^2 .
\]
On $Z$, use \eqref{hd:syn} at the actual width $W$. Weight decay, the frame identity and bounded overlap give a cost $O_A(B^{-A})\|f\|_2^2$ for omitting the part outside $Z^+$, for arbitrary $A>0$. For each plane, \eqref{capmom} gives the same cost for omitting $|z|>B\tau$. It therefore suffices to estimate
\[
 \sum_\nu\int\|\1_{Z^+}\1_{\{|z_P|\le B\tau\}}
                  T_\nu M_{P,W}f\|_2^2\,d\mu(P).
\]

\noindent
Choose a fixed smooth function $\zeta_1$ supported in $(-\pi,\pi)$, equal to one on the normalized deficit range of $M_{P,W}$. Expand the smooth function $\zeta_1(u)p_\nu(\xi+h/2+Wu)$ periodically in $u$, with Fourier coefficients $b_{\nu,j}(\xi)$. The joint eigenvalues of $J_P$ and $D_P$ give the exact expansion
\[
 T_\nu M_{P,W} f=\sum_{j\in\Z} b_{\nu,j}(J_P)F_{j,P},\qquad
 F_{j,P}=e^{ijD_P/W} M_{P,W} f .
\]
The coefficients vanish when $|\xi-S_\nu|>C W$. Integration by parts gives $|\partial_\xi^a b_{\nu,j}|\lesssim_{a,D}W^{-a}(1+|j|)^{-D}$ for every $D>0$. Thus for each plane,
\begin{equation}\label{hd:lng}
 \sum_\nu\|b_{\nu,j}(J_P)g\|_2^2\lesssim_D (1+|j|)^{-2D}\|g\|_2^2 .
\end{equation}
Also $\int\|F_{j,P}\|_2^2\,d\mu(P)\lesssim\|f\|_2^2$ and
\begin{equation}\label{hd:exp}
 \int\|\1_{(E^+)^c}F_{j,P}\|_2^2\,d\mu(P)
 \lesssim_A B^{-A}(1+|j|)^{C_A}\|f\|_2^2.
\end{equation}
Decompose $f=\sum_Q\1_Q f$. In the proof of \eqref{locsyn}, the weighted cell estimate holds for $e^{ijD_P/W}M_{P,W}$ with only polynomial cost in $j$, since the deficit cutoff acquires the factor $e^{iju}$. Use Cauchy--Schwarz in the sum over $Q$ with weights $(1+\dist(x,Q)/\ell)^{\pm(n+1)}$; the negative powers sum to a bounded quantity. For each contributing cell, $1+\dist(x,Q)/\ell\gtrsim B$ on $(E^+)^c$. Use $A$ extra powers in the weight to obtain \eqref{hd:exp}. With \eqref{hd:lng}, replacing $F_{j,P}$ by $g_{j,P}=\1_{E^+}F_{j,P}$ has squared cost $O_A(B^{-A})\|f\|_2^2$, by Minkowski with $D>C_A/2+2$.

\noindent
Fix $P$ and $z$ with $|z|\le B\tau$, $|z|<1$. Write $x(s)=x(s,z)$ and $\Gamma=\{s:x(s)\in E^+\}$ on $\R/(2\pi\Z)$. Suppose an arc $I$ has parameter length between $1/W$ and $2/W$ and meets the $B/W$-neighborhood of $\Gamma$. We prove
\begin{equation}\label{hd:arc}
 |\{s\in I:x(s)\in Z^+\}|
 \lesssim B^{2n+3}\sqrt\delta\,|I|.
\end{equation}
Choose $s_0\in\Gamma$ at parameter distance $O(B/W)$ from $I$, and $y\in E$ within $B\ell$ of $x(s_0)$. All selected cells $Q$ within distance $B\ell$ of $x(I)$, together with $y$, fit in a geodesic tube of length $\lesssim B^2/W$ and width between $\ell$ and $CB^2\ell$, or in boundedly many such tubes all containing $y$. Indeed, rotate so that $s_0=0$. The transverse distance to the plane spanned by $x(0)$ and $(0,1,0)$ is at most
$|z|(1-\cos s)\lesssim B\tau\min(1,(B/W)^2)\lesssim B^2\ell .$
The last step uses $\tau=W\ell$. Enlarge further by $O(B\ell)$, using length $O(B/W+B^2\ell)$ or a full circle if necessary. If $B^2\ell$ is bounded below by a fixed positive constant, cover the sphere by a fixed number of tubes of width one through $y$, since $\ell\le1/W$. Their total measure is $\lesssim B^{2n}\ell^h/W$, and each satisfies $p(a)\lesssim B^2$. By the tube density condition and the definition of $Z$, the total measure of these cells is at most $CB^{2n+2}\sqrt\delta\,\ell^h/W$.

Each cell has measure comparable to $\ell^n$, and its $B\ell$-neighborhood meets $I$ in parameter length at most $CB\ell$. For $|z|\le1/2$, this follows directly from the latitude chordal-distance formula. For $|z|>1/2$, we have $B\tau\ge1/2$, hence $|I|\le2/W\le4B\ell$. Counting cells gives \eqref{hd:arc}.

Divide the parameter circle into arcs of the preceding lengths. On those meeting the $B/W$-neighborhood of $\Gamma$, write $v_\nu=b_{\nu,j}(J_P)g_{j,P}$. By \eqref{hd:arc},
\[
 \int_{I\cap x^{-1}(Z^+)}|v_\nu|^2\,ds
 \lesssim B^{2n+3}\sqrt{\delta}\,|I|\sup_I|v_\nu|^2.
\]
After integer modulation, each $v_\nu$ has longitude band width $O(W)$. On $|s|\le\pi$, use a reproducing kernel bounded by $CW(1+W|s|)^{-3}$ and Cauchy--Schwarz to obtain $\sum_I |I|\sup_I |v_\nu|^2\lesssim\int|v_\nu|^2\,ds$, since the sum of these kernel bounds over one center per arc is $O(W)$. Integrate in $z$, sum over $\nu$, and apply \eqref{hd:lng} to obtain
\[
 C_D B^{2n+3}\sqrt\delta\,(1+|j|)^{-2D}\|g_{j,P}\|_2^2 .
\]

On the remaining arcs, there is no input within longitude distance $B/W$ of any evaluation point. This term vanishes if $B/W\ge\pi$. Otherwise multiply the longitude convolution kernel by $1-\chi_0(Ws/B)$, where $\chi_0\in C^\infty_c((-1,1))$ equals one near zero. The new Fourier coefficients satisfy
\[
 |\widetilde b_{\nu,j}(m)|
 \lesssim_{A,D} B^{-A}(1+|j|)^{-D}
                (1+|m-S_\nu|/W)^{-2}.
\]
Demodulate the original kernel to low frequency by the integer nearest $S_\nu$. Finite differences bound its derivatives of orders $a=0,1,2$, for any $K$, by $C_{D,K}(1+|j|)^{-D}W^{1+a}(1+W|s|)^{-K}$. After truncation these derivatives have $L^1$ norms at most $C_{A,D}(1+|j|)^{-D}W^a B^{-A}$. Two integrations by parts prove the assertion. By separation of the $S_\nu$ and Plancherel, the sum of squared errors is at most $C_{A,D}B^{-2A}(1+|j|)^{-2D}\|g_{j,P}\|_2^2$. Integrate over $P$ and sum the norms over $j$. Combining the estimates gives
\[
 \sum_\nu\|\1_Y T_\nu f\|_2^2
 \lesssim_A\big(H^C\delta^{1/(8n)}+B^{2n+3}\sqrt\delta+B^{-A}\big)\|f\|_2^2 .
\]
Choose $B=2\delta^{-1/(32(n+1))}$ and $A=16$ to obtain \eqref{s3:smooth}.
\end{proof}

Following \cite{Torus}, split only the second input into spectral bands.
\begin{prop}\label{twoset}
Use $T_\nu,W_0,W,N,H$ from Proposition~\ref{smooth}. Suppose $|f|\le\1_E$, $|g_\nu|\le\1_{F_\nu}$, with pairwise disjoint sets $F_\nu$ and $F=\bigcup_\nu F_\nu$. If $|E||F|>0$, there are constants $c>0$ and $C<\infty$, independent of the scales and sets, such that
\begin{equation}\label{s4:32}
 \Big|\Big\langle f,\sum_\nu T_\nu g_\nu\Big\rangle\Big|
 \lesssim H^C (|E| |F|)^{1/2}
       \min\{|E|/|F|,|F|/|E|\}^{c}.
\end{equation}
\end{prop}
\begin{proof}
Set $G=\sum_\nu T_\nu g_\nu$ and $\mathfrak M=\widetilde M_{N,W_0}$. Bounded spectral overlap gives $\|G\|_2^2\lesssim\sum_\nu\|g_\nu\|_2^2\le |F|$. Put $L=\sqrt{NW}$, $\ell=1/L$ and $\tau_0=W\ell=\sqrt{W/N}$.

First suppose $\alpha=|F|/|E|\le1$. Put $\epsilon=\alpha^{1/(2n)}$ and $Z=\{\mathfrak M\1_F>\epsilon\}$. Lemma~\ref{rect} gives $|Z|\lesssim H^C\epsilon^{-n}|F|$. Every tube as in Proposition~\ref{smooth} which meets $Z^c$ has $F$-density at most $\epsilon p(a)$. For $u$ supported in $Z^c$, apply \eqref{s3:smooth} to $T_\nu^*u$ with $Y=F$ and use Cauchy--Schwarz:
\[
 |\langle u,G\rangle|
 \le |F|^{1/2}\Big(\sum_\nu\|\1_F T_\nu^*u\|_2^2\Big)^{1/2}
 \lesssim H^C\epsilon^{1/(16n)}|F|^{1/2}\|u\|_2 .
\]
Take $u=\1_{Z^c}f$; control the remaining pairing by $|Z|^{1/2}\|G\|_2$. The respective gains are $\alpha^{1/(32n^2)}$ and $\alpha^{1/4}$.

Now suppose $\beta=|E|/|F|<1$. By \eqref{s4:31} and H\"older over $O(N/W)$ indices, $\|G\|_4\lesssim (N/W)^{h+3/4}|F|^{1/4}$ (bounded $N$ follows by finite dimensionality). If $N/W\le\beta^{-1/(100n)}$, pairing with $f$ in $L^{4/3}$ gives the factor $\beta^{1/4-(h+3/4)/(100n)}$. Otherwise $\tau_0<\beta^{1/(200n)}$. Set
\[
 D=100(n+1),\qquad \varepsilon_n=\frac{1}{10^4 n^2},\qquad
 \delta=\beta^{\varepsilon_n},\qquad B=\delta^{-1/(10D)} .
\]
By the global $L^2$ estimate we may take $\beta$ sufficiently small. In particular $B\tau_0<1/100$ and $N$ is sufficiently large for the cutoffs in Lemma~\ref{comm}.

For an oriented plane $P$, use the coordinates $(\phi_x,z_x)$ from Section~\ref{caps}, where $z_x=z_P(x)\in P^\perp$. On $\T\times P^\perp$ define
\[
 K_P(x,y)=WL^h(1+W d_{\T}(\phi_x,\phi_y)+L|z_x-z_y|)^{-D},
 \qquad w_{\nu,P}=K_P*\1_{F_\nu}.
\]
Here $*$ is convolution in $d\phi\,dz$, extending the spherical functions by zero. Uniform integrability of the kernels gives $\sum_\nu w_{\nu,P}\lesssim1$. For $u\ge0$ on the sphere,
\begin{equation}\label{hd:tubecomp}
 \begin{aligned}
 (K_P*u)(x)&\lesssim B^{n+1}\mathfrak M u(x)
                   &&(|z_x|\le 6B\tau_0),\\
 \int_{|z_x|\le 2B\tau_0} K_P(x,y)u(x)\,d\sigma(x)
       &\lesssim B^{n+1}\mathfrak M u(y) &&(y\in\mathbb S^n,\ |z_y|<1).
 \end{aligned}
\end{equation}
Consider sublevel sets of $W d_{\T}+L|z_x-z_y|$ of dyadic radius $R\ge1$ about the evaluation point. In the second estimate retain only the indicated belt. A nonempty set requires the transverse coordinate $z_0$ of the evaluation point to satisfy $|z_0|\le6B\tau_0+R\ell$. If $R\le W$, all relevant points are in the central coordinate region. On the parallel circle at $z_0$, the point after a longitude displacement $s$ is at distance $O(|z_0|(1-\cos s))$ from the great circle tangent at the starting point. This follows by projecting onto the orthogonal complement of the plane spanned by the starting point and its longitude tangent. For $|s|\le R/W$ the distance is therefore
$O\big((B\tau_0+R\ell)(R/W)^2\big)=O(BR\ell).$
Changing $z$ contributes only $O(R\ell)$. Thus a tube of length $O(BR/W)$ and width between $\ell$ and $CBR\ell$ covers the set (increase the length to at least its width if needed). If $R\ge W$, use the entire great circle in $P$ and width $O(B\tau_0+R\ell)\lesssim BR\ell$. When the required width is bounded below by a positive constant, cover the sphere by finitely many unit-width tubes through the evaluation point. Such a cover follows by taking a finite net of great circles through a fixed point and rotating it. In that case $BR/W\gtrsim1$. The covering tubes have total volume $O(B^n R^n\ell^h/W)$, and $p(a)\lesssim BR$. Multiply by $WL^h R^{-D}$ and sum to obtain \eqref{hd:tubecomp}.

We also use comparison at scale $\ell$. For $|z_x|\le1/2$, $b\ge1$, $d(y,y')\le b\ell$, the ratio of $K_P(x,y)$ and $K_P(x,y')$, in either order, is at most $C(1+b)^D$. If $b\ell\ge1/16$, use the weighted diameter $O(L)=O(b)$. Otherwise the cylinder coordinates are uniformly smooth when both transverse coordinates have modulus at most $3/4$. If one exceeds $3/4$, then both distances from $z_x$ are bounded below, absorbing the longitude term. For the first variable at central points the triangle inequality gives the analogous comparison.

Set $M_P=M_{P,W}$, $A_{\nu,P}=T_\nu M_P$ and $U_{\nu,P}=A_{\nu,P}g_\nu$. By \eqref{s4:25}, $\sum_\nu\int\|U_{\nu,P}\|_2^2\,d\mu(P)\lesssim|F|$. Put $n'=n/(n-1)$. We have
\begin{equation}\label{s4:33}
 G_2(x)=\sum_\nu\int\1_{\{|z_x|\le2B\tau_0\}}|U_{\nu,P}(x)|^2\,d\mu(P),
 \qquad \|G_2\|_{n'}\lesssim H^C B^{n+1}|F|^{1/n'}.
\end{equation}
On the belt use $A_{\nu,P}\Pi_{\nu,P}=A_{\nu,P}$, \eqref{s4:30} and Cauchy--Schwarz to get $|U_{\nu,P}|^2\lesssim K_P*|\Pi_{\nu,P}g_\nu|^2$. Test against $u\ge0$ in $L^n$ and apply the second estimate of \eqref{hd:tubecomp}, \eqref{s4:29} and $\sum_\nu|g_\nu|^2\le\1_F$. With $R_L(x,y)=L^n(1+L d(x,y))^{-2n}$,
\[
 \langle G_2,u\rangle\lesssim B^{n+1}\langle R_L\1_F,\mathfrak M u\rangle
 \lesssim H^C B^{n+1}|F|^{1/n'}\|u\|_n
\]
The last inequality follows from the bounded row and column integrals of $R_L$ and Lemma~\ref{rect}.

For $0<s\le1$ we also have
\begin{equation}\label{s4:34}
 \sum_\nu\int\!\!\int_{\{|z_x|\le1/2,\ w_{\nu,P}(x)\le s\}}
 |U_{\nu,P}(x)|^2\,d\sigma(x)\,d\mu(P)\lesssim H^C s^{1/(8n)}|F|.
\end{equation}
Take Voronoi cells $Q$ of a maximal $\ell$-separated net with centers $x_Q$. Each cell has volume comparable to $\ell^n$ and lies in the ball of radius $\ell$ about $x_Q$. Fix $\nu$ and let $Z_\nu$ be the union of cells with $|F_\nu\cap Q|>\sqrt{s}\,|Q|$. Every ball of radius $\ell$ meets boundedly many cells, so the density of $F_\nu\setminus Z_\nu$ in such a ball is $O(\sqrt s)$. By \eqref{s4:25} and the dual estimate of \eqref{hd:thin},
\[
 \int\|A_{\nu,P}(\1_{Z_\nu^c}g_\nu)\|_2^2\,d\mu(P)
 =\|T_\nu(\1_{Z_\nu^c}g_\nu)\|_2^2\lesssim H^C s^{1/(8n)}|F_\nu|.
\]
If the density bound exceeds one, use the trivial estimate. For the remaining input set $v=\1_{Z_\nu}g_\nu$ and $v_P=\Pi_{\nu,P}v$. Take $b=s^{-1/(4(D+n))}$ and let $Z_\nu^+$ be the $b\ell$-neighborhood of $Z_\nu$. Each selected cell has corresponding neighborhood of volume at most $Cb^n|Q|$. Compare the kernel on the neighborhood with its values on $Q\cap F_\nu$ and sum the cells. In the integration region of \eqref{s4:34},
$(K_P*\1_{Z_\nu^+})(x)\lesssim b^{D+n}s^{-1/2}w_{\nu,P}(x)\le s^{1/4}.$
By \eqref{s4:30} and Cauchy--Schwarz, there $|A_{\nu,P}(\1_{Z_\nu^+}v_P)|^2\lesssim s^{1/4}(K_P*|v_P|^2)$. Integrate in $x,P$ and use \eqref{s4:29} to bound this by $Cs^{1/4}|F_\nu|$. Since $v$ is supported in $Z_\nu$, integrating \eqref{s4:29} off $Z_\nu^+$ gives $\int\|\1_{(Z_\nu^+)^c}v_P\|_2^2\,d\mu(P)\lesssim_A b^{-A}|F_\nu|$ for every $A>0$. The identity $A_{\nu,P}v=A_{\nu,P}v_P$ and the uniform $L^2$ bound in \eqref{s4:31} prove \eqref{s4:34} after summing in $\nu$.

Take a fixed nonnegative smooth compactly supported function, radial in the transverse variable. Dilate it to radii $1/W$ in longitude and $\ell$ in $P^\perp$, periodize in longitude and normalize, giving a smooth probability kernel $\psi_P$ on the cylinder. Let $0\le\chi_0\le1$ be a smooth radial cutoff equal to one on the unit ball and supported in the ball of radius two. Put
\[
 c_{\nu,P}=\chi_0(z/(B\tau_0))\big(\psi_P*\1_{\{w_{\nu,P}>\delta\}}\big),
 \qquad V_\nu=\int M_P(c_{\nu,P}U_{\nu,P})\,d\mu(P),\qquad
 V=\sum_\nu V_\nu .
\]
The triangle inequality makes $w_{\nu,P}$ comparable on each translate of the support of $\psi_P$. Thus $0\le c_{\nu,P}\le1$ and $c_{\nu,P}\ne0$ implies $w_{\nu,P}\gtrsim\delta$, so $\sum_\nu c_{\nu,P}^2\lesssim\delta^{-1}$. For small $\delta$, $c_{\nu,P}=1$ on $|z|\le B\tau_0$, $w_{\nu,P}>\sqrt\delta$. Off this belt \eqref{capmom} gives integral of $|U_{\nu,P}|^2$ at most $C_A B^{-A}\|U_{\nu,P}\|_2^2$ for any $A>0$. Inside apply \eqref{s4:34} with $s=\sqrt\delta$:
\[
 \sum_\nu\int\|(1-c_{\nu,P})U_{\nu,P}\|_2^2\,d\mu(P)
       \lesssim H^C\delta^{1/(16n)}|F|.
\]
For an ordered product $\mathcal J$ of $a$ axial and $b$ transverse generators, $\|\mathcal J c_{\nu,P}\|_\infty\lesssim_{a,b}W^a L^b$. Commutators of axial with transverse generators are linear combinations of transverse generators, allowing all axial factors to be moved to the right. The axial derivative is the longitude derivative, and transverse fields have smooth bounded coefficients on the belt. Use the scaled derivatives of $\psi_P$ and $(B\tau_0)^{-1}\le L$. By \eqref{capmom} the corresponding $L^2$ derivative cost for $U_{\nu,P}$ is $O_{a,b}(N^a L^b)$. For $b_{\nu,P}=c_{\nu,P}$ or $1-c_{\nu,P}$ we have
\[
 \|(\Lambda^2-S_\nu^2)^j(b_{\nu,P}U_{\nu,P})\|_2
       \lesssim_j (NW)^j\|U_{\nu,P}\|_2,\qquad j=0,1,\ldots .
\]
Indeed expand $-\Delta=\sum J_B^2$ over coordinate bivectors by the product rule. Two derivatives on the cutoff cost at most $L^2$, and mixed terms cost $WN$ or $L^2$. On the other factor $\Lambda^2-S_\nu^2$ commutes with all rotations and costs $O(NW)$ on the band. Iterate. Since $S_\nu\sim N$, this controls all moments of $D'_\nu=1+|\Lambda-S_\nu|/W$.

By \eqref{s4:25}, set $R_\nu=T_\nu g_\nu-V_\nu=\int M_P((1-c_{\nu,P})U_{\nu,P})\,d\mu(P)$. The same identity by duality gives $\|\int M_P H_P\,d\mu(P)\|_2^2\lesssim\int\|H_P\|_2^2\,d\mu(P)$. As $M_P$ commutes with $D'_\nu$,
\begin{equation}\label{hd:trmom}
 \sum_\nu\big(\|(D'_\nu)^j V_\nu\|_2^2+\|(D'_\nu)^j R_\nu\|_2^2\big)
       \lesssim_j |F|,\qquad
 \sum_\nu\|R_\nu\|_2^2\lesssim H^C\delta^{1/(16n)}|F|.
\end{equation}
By separation of the centers, $\sum_\nu(1+|\lambda-S_\nu|/W)^{-4}\lesssim1$. Cauchy--Schwarz on individual eigenspaces gives $\|\sum_\nu u_\nu\|_2^2\lesssim\sum_\nu\|(D'_\nu)^2u_\nu\|_2^2$. Interpolate the error estimates at $j=0,4$ to obtain
\begin{equation}\label{s4:35}
 \|G-V\|_2^2\lesssim H^C\delta^{1/(32n)}|F|,
 \qquad \|V\|_2^2\lesssim |F|.
\end{equation}
On each cell put
\[
 \begin{aligned}
 \mathcal N_Q&=\{\nu:\exists P,\ |z_P(x_Q)|\le4B\tau_0,\ w_{\nu,P}(x_Q)>\delta^2\},\\
 V_{\rm loc}|_Q&=\sum_{\nu\in\mathcal N_Q} V_\nu|_Q .
 \end{aligned}
\]
For $\nu\in\mathcal N_Q$, its plane satisfies $|z_P(x)|\le5B\tau_0$ throughout $Q$, since $\ell\le\tau_0$. The comparison at scale $\ell$ yields $w_{\nu,P}(x)\gtrsim\delta^2$ there. Thus \eqref{hd:tubecomp} gives $\mathfrak M\1_{F_\nu}\gtrsim B^{-(n+1)}\delta^2$. Apply Lemma~\ref{rect} and Chebyshev's inequality for each $\nu$ and sum:
\begin{equation}\label{s4:36}
 \sum_Q|Q|\#\mathcal N_Q\lesssim H^C B^{n(n+1)}\delta^{-2n}|F|.
\end{equation}
Write $r_Q(x)=d(x,x_Q)/\ell$ and $\rho_{Q,a}=(1+r_Q)^{-a}$. For any index set $I$, apply \eqref{locsyn} to $H_P=\sum_{\nu\in I}c_{\nu,P}U_{\nu,P}$. The square sum of the cutoffs is $O(\delta^{-1})$ and all vanish off the belt in \eqref{s4:33}. Cauchy--Schwarz gives
\begin{equation}\label{s4:37}
 \int_Q\Big|\sum_{\nu\in I} V_\nu\Big|^2\,d\sigma
       \lesssim_a\delta^{-1}\int\rho_{Q,a}G_2\,d\sigma .
\end{equation}
If $I\subset\mathcal N_Q^c$, then $H_P=0$ on $r_Q\le B$. Indeed if $c_{\nu,P}(x)\ne0$ there, then $|z_P(x_Q)|\le3B\tau_0$ and comparison in the first variable gives
\[
 w_{\nu,P}(x_Q)\gtrsim (1+B)^{-D} w_{\nu,P}(x)
     \gtrsim \delta^{11/10}>\delta^2
\]
for sufficiently small $\delta$, which forces $\nu\in\mathcal N_Q$. On $r_Q>B$, take $a=30D+n+1$ to get $\delta^{-1}\rho_{Q,a}\le\delta^2\rho_{Q,n+1}$. Separation gives $\sum_Q\rho_{Q,n+1}\lesssim1$. Sum the resulting bounds for $I=\mathcal N_Q^c$:
$\|V-V_{\rm loc}\|_2^2\lesssim\delta^2\|G_2\|_1\lesssim\delta^2|F|.$
Take $M=\beta^{-1/(100n)}$ and $\eta=\beta^{1/4}$. Let $Z_M,Y_\eta$ be the unions of cells on which $\#\mathcal N_Q>M$ and $|E\cap Q|>\eta|Q|$, respectively. For any union $Z$ of cells, $\sum_{Q\subset Z}\rho_{Q,n+1}$ is pointwise bounded and has integral $O(|Z|)$; its $L^n$ norm is $O(|Z|^{1/n})$. By \eqref{s4:37}, H\"older and \eqref{s4:33},
\[
 \int_Z|V_{\rm loc}|^2\,d\sigma
 \lesssim H^C B^{n+1}\delta^{-1}|Z|^{1/n}|F|^{1/n'} .
\]
Using \eqref{s4:36} and $|Y_\eta|\le |E|/\eta$, we get
\[
 \begin{aligned}
 \int_{Z_M}|V_{\rm loc}|^2\,d\sigma
   &\lesssim H^C B^{2n+2}\delta^{-3}M^{-1/n}|F|,\\
 \int_{Y_\eta}|V_{\rm loc}|^2\,d\sigma
   &\lesssim H^C B^{n+1}\delta^{-1}(\beta/\eta)^{1/n}|F| .
 \end{aligned}
\]
Finally $E^-=E\setminus Y_\eta$ has density $O(\eta)$ in every ball of radius $\ell$. For $j\in\Z$, let $V_{\nu,j}$ be the part of $V_\nu$ on $jW\le\Lambda-S_\nu<(j+1)W$. The outermost multiplier $M_P$ keeps its spectrum in a fixed comparable annulus at $N$. Thus \eqref{hd:thin} applies with width $W$ to each $V_{\nu,j}$. Cauchy--Schwarz with weights $(1+|j|)^{-1}$ and \eqref{hd:trmom} give
\[
 \begin{aligned}
 \sum_\nu \|\1_{E^-}V_\nu\|_2^2
 &\lesssim \sum_{\nu,j}(1+|j|)^2\|\1_{E^-}V_{\nu,j}\|_2^2\\
 &\lesssim H^C\eta^{1/(4n)}\sum_\nu\|D'_\nu V_\nu\|_2^2
 \lesssim H^C\eta^{1/(4n)}|F| .
 \end{aligned}
\]
Off $Z_M$ each cell has at most $M$ contributing indices. Hence
\[
 \|\1_{E^-\setminus Z_M}V_{\rm loc}\|_2^2
      \lesssim H^C M\eta^{1/(4n)}|F|.
\]
Since $B^{2n+2}=\delta^{-1/500}$, the powers of $\beta$ in the three bounds for $V_{\rm loc}$ are at least $1/(100n^2)-4\varepsilon_n$, $3/(4n)-2\varepsilon_n$ and $1/(16n)-1/(100n)$, all positive. Combining with \eqref{s4:35} and the bound for $V-V_{\rm loc}$ gives $\|\1_E G\|_2\lesssim H^C\beta^{\varepsilon_n/(64n)}|F|^{1/2}$. Pair with $f$ to obtain \eqref{s4:32}.
\end{proof}

Use $d\mu=d\sigma/\sigma(\mathbb S^n)$ for the following dyadic-radius estimates.
We have
\begin{align}
 \|V^r(S_{2^j}f:j\ge0)\|_2&\lesssim\delta_r^{-1/2}\|f\|_2\quad(r>2),\label{hd:dyadic}\\
 \|V^2(S_{2^j}f:j\ge0)\|_2^2&\lesssim\sum_{k\ge0} L_2(k)\|P_kf\|_2^2,\label{hd:dyadic2}\\
 \|\mathcal V_2f\|_2^2&\lesssim\sum_{k\ge0}L_1(k)^2\|P_kf\|_2^2.\label{hd:RM}
\end{align}
The operators $A_t=\sum_{k\ge0}e^{-tk}P_k$ form a symmetric Markov semigroup with kernel
$\frac{1-\rho^2}{(1-2\rho x\cdot y+\rho^2)^{(n+1)/2}},\qquad \rho=e^{-t}.$
Fix $J$, let $\varepsilon=2^{-J-1}$, and take a stationary reversible Markov chain $(X_i)_{0\le i\le2^J}$ with transition $A_\varepsilon$. Put $b_j=2^{J-j}$ for $0\le j\le J$. Then
\[
 \begin{aligned}
 M_b&=\mathbb E[f(X_0)\mid X_b,\ldots,X_{2^J}]=A_{b\varepsilon}f(X_b),\\
 \mathbb E[M_{b_j}\mid X_0]&=A_{2^{-j}}f(X_0).
 \end{aligned}
\]
$(M_{b_j})$ is a martingale in increasing $j$. We use Lépingle's martingale variation inequality \cite{Lepingle} in its quantitative form \cite[Theorem 1.1]{ZK}. Apply conditional Jensen and the latter estimate to its real and imaginary parts; the error is controlled by
\[
 \sup_{k\ge0}\sum_{j\ge0}|\1_{\{k\le2^j\}}-e^{-k2^{-j}}|^2\lesssim1,\qquad
 V^r(e_j:j)\le2\Big(\sum_j|e_j|^2\Big)^{1/2}\quad(r\ge2).
\]
The first inequality follows by splitting at $2^j=k$. Orthogonality and monotone convergence prove \eqref{hd:dyadic}. Since $V_K^2\le K^{\delta_r}V^r$, with $r=2+1/L_1(K)$ we also obtain
\[
 \|V_K^2(S_{2^j}f:j\ge0)\|_2\lesssim L_1(K)^{1/2}\|f\|_2.
\]

For orthogonal functions $(u_a)_{a\ge1}$, the dyadic argument underlying the Rademacher--Menshov inequality \cite{Rademacher,KashinSaakyan} also bounds the squared variation norm of partial sums starting at zero by $C\sum_a L_1(a)^2\|u_a\|_2^2$. To see this, group indices by $2^s\le a<2^{s+1}$. On each group decompose every chosen increment into maximal dyadic blocks. At each length any increment uses at most two blocks, and every nonempty block is used at most once at a point. Orthogonality controls the contribution of each length, and summation over the $1+s$ lengths gives the within-group bound. Split an increment across groups into at most two incomplete groups and a consecutive family of complete ones. The incomplete pieces are summed in square. For complete groups use
\[
 \left(\sum_s\left|\sum_{2^s\le a<2^{s+1}}u_a\right|\right)^2
 \lesssim\sum_s (1+s)^2\left|\sum_{2^s\le a<2^{s+1}}u_a\right|^2.
\]
Integration with $u_{k+1}=P_k f$ gives \eqref{hd:RM}.

Now set $u_{j+1}=(S_{2^{j+1}}-S_{2^j})f$. A group with $2^s$ terms has at most $2^s$ disjoint increments; the preceding finite-$K$ dyadic-radius bound applied to its restricted input gives squared cost $C(1+s)$. For complete groups apply the orthogonal-sum estimate to their sums, whose squared weight is at most $CL_1(s+1)^2\lesssim1+s$. Thus the squared weight on $u_{j+1}$ is $O(L_1(j+1))$, comparable with $L_2(k)$ for $2^j<k\le2^{j+1}$. This proves \eqref{hd:dyadic2}.

Let $F_J=(S_{2^{J+1}}-S_{2^J})f$, $N=2^J$, and $U_{J,r}=V^r(S_RF_J:N\le R\le2N)$. By splitting the increments at their first and last dyadic radii, for $r\ge2$,
\begin{equation}\label{hd:longshort}
 \mathcal V_r f\lesssim |P_0 f|+|P_1 f|+V^r(S_{2^j}f:j\ge0)
       +\Big(\sum_{J\ge0}U_{J,r}^2\Big)^{1/2}.
\end{equation}
Dyadic middle pieces and annular endpoint pieces are disjoint; the same bound holds with the $r$th sum.

\section{Variation estimates}\label{coarse}
Let $N=2^J$, $0\le J_0\le J$, $W_0=N2^{-J_0}$ and $H=1+J_0$. For now use degree offsets from $N$ and write
\[
 P(u)=S_{N+u}-S_N,\quad P_{(a,b]}=P(b)-P(a),\quad
 w_s=N2^{-s},\quad\ell_s=(Nw_s)^{-1/2},\quad\cD_s=[0,N]\cap w_s\Z .
\]
Choose $C_*$ at least as large as the powers of $H$ in \eqref{hd:thin}, \eqref{s3:smooth} and in the $n$-th power of the maximal estimate in Lemma~\ref{rect}. Fix sufficiently large integers $D_a,D_b$, depending only on the dimension and these powers, so that
\[
 H^{C_*-D_a/(4n)}\le H^{-4},\qquad H^{C_*-D_a/(8n)}\le H^{-20},
 \qquad D_b>(n+5)D_a+100+C_* .
\]
At scale $\ell_s$ take the cells $\cQ_s$ of Proposition~\ref{list}. By center separation, each cell in $\cQ_m$ meets $O(1)$ cells at any fixed level $s\ge m$. Write $\|h\|_{2,2}^2=\sum_i\|h_i\|_2^2$. All selections are measurable. For variable intervals $(I_i(x))$, the adjoint sum means $\sum_{i,I}P_I(\1_{\{I_i=I\}}h_i)$: restrict the tests before projecting.

At each point choose at most $K$ disjoint intervals $(a_i,b_i]$, assigning each a depth $j_i\le J_0$ so that its endpoints belong to a fixed list on $\cQ_{j_i}(x)$ containing at most $CH^{D_a+2}K$ points of $\cD_{j_i}$. We prove
\begin{equation}\label{s5:38}
 \Big\|\Big(\sum_i|P_{(a_i,b_i]}F|^2\Big)^{1/2}\Big\|_{2,\infty}
 \lesssim \log(2H)(\log(2HK))^{3/2}\|F\|_2 .
\end{equation}
Use orthogonality for bounded $H$; otherwise bisect the ordered depths to singletons. Given a test set $E$, call the families separated after depth $m$ left and right. For all half-open dyadic cells $I\subset[0,N)$ at depths $0,\dots,m$, put
$Y_I=\{x\in E:\text{some right-family interval has an endpoint in }I\}.$
At each depth $\sum_I|Y_I|\le2K|E|$. Mark $I$ in a cell of $\cQ_m$ if a geodesic tube meeting it, with width $b\ge\ell_m$ and length $a$, has $Y_I$-density $>\delta p(a)$, $\delta=H^{-D_a}$, $p(a)=\max(1,W_0a)$. Enlarging its sides by $O(\ell_m)$ covers the cell by the uniform Lipschitz bounds for the cylindrical coordinates; use a full circle in longitude if needed, or the global term for bounded widths. Both volume and $p(a)$ change by bounded factors. Hence the marked cell lies in $\{\widetilde M_{N,W_0}\1_{Y_I}>c\delta\}$. Lemma~\ref{rect} yields
\[
\int\#\{\cQ_m(x)\text{ marks}\}\,d\sigma(x)\lesssim H^{C_*}\delta^{-n}\sum_I |Y_I|\lesssim KH^{D_b-8}|E| .
\]
Delete points of $E$ where at any split the number of marks exceeds $C_0KH^{D_b}$. There are fewer than $H$ splits, so for sufficiently large $C_0$ the remaining set $E'$ has $|E'|\ge|E|/2$, independently of the tests.

In each level-$m$ cell keep $0,N$ and the marked endpoints. Trim each left interval to its first and last kept points (empty if fewer than two); the discarded portions have endpoints in $\cD_m$ and no marked dyadic cell. Round both right endpoints down to $\cD_m$. Both families remain disjoint. Denote the original/new adjoint sums by $A,A'$ and $B,B_0$ for tests $f,g$ supported in $E'$. The list lengths for $A'$ and $B_0$ are $O(KH^{D_b})$ and $O(KH^{D_a+3})$, respectively, using bounded cell intersection. By Proposition~\ref{list},
\begin{equation}\label{s5:39}
 \|A'\|_2\le\mathcal L\|f\|_{2,2},\qquad \|B_0\|_2\le\mathcal L\|g\|_{2,2},
 \qquad\mathcal L=C\sum_{d=0}^{\lceil\log_2(CKH^{D_b+2})\rceil}\sqrt{\log(2^{d+1})}.
\end{equation}
These estimates use \eqref{circle}, so $1\le\mathcal L\lesssim(\log(2HK))^{3/2}$.

For a right endpoint $u<N$ put $u_s=w_s\lfloor u/w_s\rfloor$, $a=u_m$ and $C=[a,a+w_m)$. Take real smooth $\Phi=0$ on $(-\infty,0]$ and $\Phi=1$ on $[1/4,\infty)$. Put $t=\mathcal N-N$. For $m\le s\le J_0$ set
\[
 d_s=a+w_s/2,\qquad z_s=\max(u_s,d_s),\qquad
 H_{s,z}(t)=\Phi((z-t)/w_s),\qquad b_s=H_{s,z_s}-H_{s,d_s}.
\]
Then $b_m=0$ and
\[
 b_s-b_{s-1}=(H_{s,z_s}-H_{s-1,z_{s-1}})+(H_{s-1,d_{s-1}}-H_{s,d_s}).
\]
Both terms are supported strictly inside $C$, have width $O(w_s)$, and derivatives of order $l$ bounded by $C_l w_s^{-l}$. Their indices are $u_s$ and $a$, respectively. Adding $N+(n-1)/2$ to both index families gives separated centers in the $\Lambda$ variable, with support radius a fixed multiple of $w_s$. At $s=J_0$ write $w=W_0$. If $u>a$, then $u\ge a+w$, and $\1_{\{a<t\le u\}}-b_{J_0}$ consists of two bounded errors depending only on $a$ and $u$, supported in $(a,a+w/2]$ and $[u-w/4,u]$. If $u=a$ or $u=N$, no error is needed.

Subtract the expansions at the two endpoints, combining equal indices in each family. Denote the resulting real smooth multipliers by $T_{s,\nu}$ and the containing coarse cells by $C_{s,\nu}$. We have
\begin{equation}\label{s5:40}
 B=B_0+G+e,\qquad G=\sum_{s=m+1}^{J_0}\sum_\nu T_{s,\nu}g_{s,\nu},
 \quad \sum_\nu\|g_{s,\nu}\|_2^2\le8\|g\|_{2,2}^2,\quad
 \|e\|_2\lesssim\|g\|_{2,2}.
\end{equation}
In the first family the two endpoints cancel within the same $s$-cell, and in the second family within the same $m$-cell. At most two disjoint intervals have exactly one endpoint in a given cell, crossing its two boundaries. Each original test appears at most four times per level. For the error at $a$ use the open cell $(a,a+w_m)$ for this count. A fixed $u$ also carries at most two tests. Since $w_m\ge2w$, the combined error bands are disjoint and orthogonality gives the last bound.

Decompose every deleted left portion into maximal dyadic blocks $I$ of depths at most $m$, identifying $[a,b)$ with the spectral interval $(a,b]$. Denote by $f_I$ the sum of tests restricted to points using $I$. At most one test occurs per point, and $\sum_{I\text{ at depth }k}\|f_I\|_2^2\le4\|f\|_{2,2}^2$, because there are at most two deleted portions and each uses at most two blocks per level. The support of $f_I$ lies in cells where $I$ is unmarked. By the strict interior support in \eqref{s5:40},
\[
 \langle A-A',G\rangle
 =\sum_{s=m+1}^{J_0}\sum_I\sum_{\nu:C_{s,\nu}\subset I}
          \langle T_{s,\nu}f_I,g_{s,\nu}\rangle .
\]
For these $\nu$, $g_{s,\nu}=0$ outside $Y_I$. A geodesic tube of width at least $\ell_s\ge\ell_m$ which meets the support of $f_I$ has the required density bound. Proposition~\ref{smooth} yields
\[
 \sum_{\nu:C_{s,\nu}\subset I}\|\1_{Y_I} T_{s,\nu} f_I\|_2^2
 \lesssim H^{C_*}\delta^{1/(8n)}\|f_I\|_2^2\lesssim H^{-18}\|f_I\|_2^2 .
\]
At fixed block depth, each $\nu$ occurs at most once. Cauchy--Schwarz and summation over at most $H^2$ pairs of depths give $|\langle A-A',G\rangle|\lesssim H^{-7}\|f\|_{2,2}\|g\|_{2,2}$. Pair $A'$ with $B$ and $A-A'$ with $B_0+e$. By \eqref{s5:39}--\eqref{s5:40},
\begin{equation}\label{s5:41}
 |\langle A,B\rangle|\lesssim\mathcal L(\|A\|_2\|g\|_{2,2}+\|B\|_2\|f\|_{2,2})
                  +\mathcal L^2\|f\|_{2,2}\|g\|_{2,2}.
\end{equation}
For $h$ supported in $E'$, let $X_d^2=\sum_V\|A_V\|_2^2$ be the squared sum of actual adjoints at tree level $d$, keeping early leaves through the last level. The node tests partition all $(x,i)$. Sum \eqref{s5:41} and use Cauchy--Schwarz:
\[
 X_d^2\le X_{d+1}^2+C\mathcal L X_{d+1}\|h\|_{2,2}
 +C\mathcal L^2\|h\|_{2,2}^2\le (X_{d+1}+C'\mathcal L\|h\|_{2,2})^2.
\]
At the leaves apply \eqref{s4:24}. The tree height is at most $\lceil\log_2 H\rceil$, so $X_0\lesssim\mathcal L\log(2H)\|h\|_{2,2}$. In \eqref{s5:38} take $E$ to be the level set above $\lambda>0$ and choose the pointwise unit test on $E'$ in the direction of the increment vector. Since $\lambda |E'|\le X_0\|F\|_2$, we obtain \eqref{s5:38}.

We remove the endpoint lists. Given arbitrary intervals on $\cD_{J_0}$, split each at the midpoint of the smallest dyadic cell containing it. Each half runs inward from a child boundary. Treat a whole dyadic cell separately, choosing the endpoint on the parent grid as the starting point. The entire interval $[0,N]$ gives a bounded operator. After dividing by $N$ and reflecting when necessary, every piece has the form
$(c,u],\qquad c=2^{-d}\lfloor 2^d u\rfloor<u<1 .$
For a proper half, $d$ is the child depth. For a whole cell of length $2^{-k}$, $k\ge1$, take $d=k-1$. Number the halves separately even if their orientations agree. For now interpret the block projections in the original orientation.

Decompose each half into maximal dyadic blocks of decreasing lengths. At depth $s$ there are at most $2K$ distinct blocks per point. On $Q\in\cQ_s$ list blocks used on a proportion $\ge H^{-D_a}$; the list has length $\le2KH^{D_a}$. Keep each half through its last listed block (otherwise discard it) of depth $j$. The retained endpoints belong to the listed endpoints and the $O(H)$ original ancestor boundaries. Their total list length is $O(KH^{D_a+1})$, so \eqref{s5:38} applies. In oriented coordinates, the new endpoint still rounds down to $c$ at depth $d<j$.

By bounded intersection, the set $Z_B$ using an omitted block $B$ has density $O(H^{-D_a})$ in every ball of radius $\ell_s$. Theorem~\ref{thin} and orthogonality give a squared cost at this level at most
\[
 2\sum_B\|\1_{Z_B}P_B F\|_2^2\lesssim H^{C_*}(H^{-D_a})^{1/(4n)}\|F\|_2^2\lesssim H^{-4}\|F\|_2^2 .
\]
Sum the norms in $s$ to get $O(\|F\|_2)$. Thus \eqref{s5:38} holds for arbitrary selections on the last grid. Since the grid is finite the maxima are measurable and attained. Omitting the density gains, the same decomposition gives the elementary strong bound $CH$ for square variation without an interval count restriction.

Fix $TF=(P_{(a_i,b_i]}F)_i$, $\mathbb K=2HK$, and tests with $\beta\le|h|_{\ell^2}\le\mathbb K^D\beta$ on $E$. Increase the threshold to $C_0\mathbb K^{D_b+4+2D}$. Then
\[
 |E\setminus E'|\lesssim H^{-4}\mathbb K^{-2D}|E|,
 \qquad \|\1_{E\setminus E'}h\|_{2,2}\lesssim H^{-2}\|h\|_{2,2}.
\]
Each test is copied at most twice; use the original support and norm, not a lower bound on the copies. Restore discarded tests by the $O(H)$ estimate. The constant in $\mathcal L$ changes but not its powers. Thus
\begin{equation}\label{s5:42}
 \|T^*h\|_2\lesssim_D \log(2H)(\log\mathbb K)^{3/2}\|h\|_{2,2}
 \qquad(\beta\le |h|_{\ell^2}\le \mathbb K^D\beta\text{ on } E).
\end{equation}
Bounded $N$ is immediate, so let $N>10(n+1)$. Following \cite[Proposition 3.5]{CFL}, smooth the step at $u$ by $\Phi((u+W_0/2-t)/W_0)$ and insert a cutoff in $\Lambda/N$, equal to one on $[1,5/2]$ and supported in $(1/2,3)$. Denote the new operator by $\widetilde T$. The cutoff is one for $N\le k\le2N$ and the two steps cancel for $k\le N$. The endpoint error bands $(u,u+W_0/2)$ are disjoint, with at most two tests per endpoint. Hence
$\|(T-\widetilde T)^*h\|_2\lesssim\|h\|_{2,2}.$
For $|f|\le\1_E$, $|h|_{\ell^2}\le\1_F$,
\begin{equation}\label{s5:43}
 |\langle\widetilde T f,h\rangle|\lesssim\mathbb K^C
 (|E||F|)^{1/2}\min\{|E|/|F|,|F|/|E|\}^c.
\end{equation}
Indeed, telescope $\Phi((u_s+W_0/2-t)/w_s)$ over $0\le s\le J_0$ with the same cutoff. The differences have width $O(w_s)$, separated centers indexed by $u_s$ and uniform scaled derivatives; the initial level has boundedly many terms. For fixed component, endpoint sign and depth, the grouped tests indexed by $u_s$ have disjoint supports. Apply Proposition~\ref{twoset} at width $w_s$, with $1+\log(N/w_s)\lesssim H$, and sum over at most $2KH$ groups. Choose $c$ no larger than the exponent there. Taking $0<c<1/2$, replacing $F$ by a subset only decreases the right side.

Normalize $\|f\|_2=\|h\|_{2,2}=1$. For $E_j=\{2^j\le|f|<2^{j+1}\}$ and $F_i=\{2^i\le|h|_{\ell^2}<2^{i+1}\}$ put $a_j=2^j|E_j|^{1/2}$ and $b_i=2^i|F_i|^{1/2}$. If $j>i$, the pairing is at most
$C\mathbb K^C 2^{-2c(j-i)}a_j^{1+2c}b_i^{1-2c}.$
For $i>j$ interchange the roles. Since $\sum a_j^2+\sum b_i^2\le2$, H\"older on each diagonal and a sufficiently large fixed $D_0$ show that all pairings at separation greater than $D_0\log\mathbb K$ have total $O(1)$. Divide the indices into consecutive groups of length $\lceil D_0\log\mathbb K\rceil$. For equal or adjacent groups apply \eqref{s5:42} to the entire group tests, add the bounded smoothing error and use Cauchy--Schwarz over group indices. Nonadjacent groups have already been controlled. Pass from finitely many amplitude levels using the elementary bound and restore $T$. By duality,
\begin{equation}\label{s5:44}
 \|V_K^2(S_R F:R\in N+\cD_{J_0})\|_2
 \lesssim \log(2H)(\log(2HK))^{3/2}\|F\|_2,\qquad K\ge1 .
\end{equation}
Any improvement of \eqref{s5:42} whose right side is at least a constant times $\|h\|_{2,2}$ gives a strong bound by the same argument. Increasing the polynomial threshold allows lists of length $(2HK)^{O(1)}$.

In normalized coordinates, we assume $H=1+J_0$ sufficiently large, $J_0\le J$, and write
\[
 \begin{gathered}
 L=1+\log H,\qquad \Lambda_0=\log(2L),\qquad w_s=2^{-s},\quad W_s=Nw_s,\\
 q_s=2^{s/2},\qquad \ell_s=q_s/N,\qquad\tau_s=1/q_s,\qquad
 \cD_s=[0,1]\cap w_s\Z .
 \end{gathered}
\]
Here $W_0=W_{J_0}$. First assume $W_{J_0}\ge(1+J)^{10000}$. Use $t_k=(k-N-1/2)/N$ or $1-t_k$, both avoiding grid points. The corresponding cutoff centers in $\Lambda$ are
$N+Nv+n/2\quad\text{and}\quad 2N-Nv+n/2.$
In forward coordinates $P_{(a,b]}=S_{N+Nb}-S_{N+Na}$. Reflection reverses the slopes of the smooth steps, preserving supports, derivative bounds and endpoint counts. For fixed $A>0$ our claim is
\begin{equation}\label{grid}
 \|V_K^2(S_R F:R\in N+N\cD_{J_0})\|_2
 \lesssim_A L^2\Lambda_0^{3/4}\|F\|_2,\qquad K\le H^A.
\end{equation}
By the proof of \eqref{s5:42}--\eqref{s5:44}, it suffices for fixed $D_1$ to take tests $h^0$ on $E_0$ with $\beta\le|h^0|_{\ell^2}\le H^{D_1}\beta$. A common exceptional set of area $\lesssim H^{-2D_1-6}|E_0|$ can be restored by the elementary $O(H)$ bound. Polynomial bounds below mean $H^{O(1)}$, with powers allowed to depend on $A,D_1$.

Partition the tests among finitely many small caps buffered inside caps of radius $<1/10$. In the chart $y=x/(x\cdot p)-p$, distance and volume are comparable to Euclidean ones. Extend tests by zero and take nested cubes $\cQ_s$ of side $2^{\lfloor s/2\rfloor}/N$. Comparable diameters and bounded intersection give the earlier cell estimates. Decompose one-sided intervals with threshold $H^{-D_a}$ and squared deleted cost $O(H^{-4})$ per level. The remaining right-endpoint lists are polynomial and each retained interval satisfies $j>d$, $c=\lfloor u\rfloor_d<u<1$. Treat both orientations separately; reflection preserves disjointness.

We repeatedly use the normalized single-level estimate of \eqref{capsingle}. If every $Q\in\cQ_s$ has at most $B$ mutually disjoint $\cD_s$ frequency intervals $I$, then
\begin{equation}\label{basic}
 \Big\|\sum_{Q,I}P_I h_{Q,I}\Big\|_2^2
 \lesssim\log(2B)\sum_{Q,I}\|h_{Q,I}\|_2^2,\qquad
 \supp h_{Q,I}\subset Q.
\end{equation}
For polynomial $B$ this has squared cost $O(L)$. Binary decomposition of the ordered lists, as in Proposition~\ref{list}, gives squared cost $O(L^3)$ for arbitrary disjoint selections from polynomial lists. Both estimates survive reflection. We estimate the squared sum of changes at all nodes of the depth tree by the actual test mass using those changes.

To see which factor must be saved, let $G_V$ denote the change of the adjoint sum in passing from a node $V$ to its children. Estimate \eqref{many:rec} below costs a factor $\sqrt L$ in front of $(\sum_V\|G_V\|_2^2)^{1/2}$. Separate applications of the list estimate would cost $L^3$ per generation, hence $L^4$ in all. We will show
\[
 \sum_V\|G_V\|_2^2\lesssim L^3\Lambda_0^{3/2}\|h^0\|_{2,2}^2.
\]
These estimates give the factor $L^2$ in \eqref{grid}.

We count selected intervals and conditional proportions on pairs $(x,i)$; tube densities are computed on the sphere. All retained lower endpoints are at least the original $c$. We use the depth tree of Chen, Fan and Lin \cite{Torus}. Below all frequency variables are normalized. Thus
\[
 \cD_j=2^{-j}\mathbb Z\cap[0,1],\quad
 \mathfrak d_j=2^{\lfloor j/2\rfloor},\quad 1\le j\le J_0,
\]
and $\cQ_j$ are the nested cubes of side $\mathfrak d_j$ in a buffered chart with the spatial variables multiplied by $N$. Write $\lfloor\cdot\rfloor_j,\lceil\cdot\rceil_j$ for rounding to $\cD_j$. We work with one amplitude block, denoted by $h^0=(h_i^0)$ on $E_0$, with
$\beta\le |h^0|_{\ell^2}\le H^{D_1}\beta.$
At each point there are at most $H^{O(1)}$ disjoint one-sided intervals
\[
 (c,u],\quad u\in\cD_j,\quad
 c=\lfloor u\rfloor_d<u<1,\qquad 0\le d<j\le J_0.
\]
All these quantities may depend on $(x,i)$. If $c<y\le u$ and $y\in\cD_s$, then $d\le s$ and $c=\lfloor y\rfloor_d\in\cD_s$. At depth $j$ the upper endpoints have $H^{O(1)}$ possible values on each $\cQ_j$. The exponents in $H^{O(1)}$ may depend on the original list bound and $D_1$.

Bisect the depth interval $[1,J_0]\cap\mathbb Z$. If $V=[l+1,r]$ splits at $m$, write $V_{L}= [l+1,m]$, $V_{R}=[m+1,r]$. For each dyadic cell $I$ of depth at most $m$ put
$Y_I=\{x\in E_0:\text{some selected upper endpoint }u\in I\}.$
At every frequency depth $\sum_I|Y_I|\le H^{O(1)}|E_0|$. Mark $I$ on $Q\in\cQ_m$ if a geodesic tube meeting $Q$, with transverse width at least $\mathfrak d_m$, has $Y_I$-density greater than $\delta p(a)$, where $\delta=H^{-D_a}$, $p(a)=\max(1,2^{-J_0}a)$ and $a$ is its length. Lemma \ref{rect} and the enlargement argument in the preceding depth proof give
\[
 \int \#\{\text{marks on }Q_m(x)\}\,d\sigma(x)
 \le H^{O(1)}|E_0|.
\]
Erase the marks on cubes where their number exceeds a sufficiently large power of $H$. Let $L_m^0$ be the surviving endpoints, including $0,1$, and put
\[
 \begin{gathered}
 L_m=\bigcup_{m\le k<J_0}\ 
          \bigcup_{0\le e\le m}\{\lceil z\rceil_e:z\in L_k^0\},\qquad
 \pi_m(v)=\max\{z\in L_m:z\le v\},\\
 p_m=\pi_m(u),\qquad L_{J_0}=\{0\}.
 \end{gathered}
\]
Each $1\le m<J_0$ is a unique splitting point. These polynomial-size lists are constant on $\cQ_m$ and closed under upward rounding to coarser grids. If $j\le m\le r$, then
$p_r,p_m\in\cD_j,\qquad p_r\le p_m.$
Indeed, upward rounding to $\cD_j$ does not exceed $u$, and $L_r\cap\cD_m\subset L_m$.

For the second marking use
$Y_{m,I}=\{x:(L_m(x)\setminus\{0,1\})\cap I\ne\varnothing\}$
and allow transverse widths at least one. Inheritance and rounding give
$\sum_{m,I}|Y_{m,I}|\le H^{O(1)}|E_0|$. The sets are unions of cubes in $\cQ_m$. If $T$ is a geodesic tube meeting $Q_m$, enlarge its length and width by $O(\mathfrak d_m)$ to obtain a tube $T'$ containing $Q_m$. For a union $Y$ of cubes $Q_m$ in the enlarged chart,
\[
 \1_Y(y)\le \mathfrak d_m^{-n}\int_{[-\mathfrak d_m,\mathfrak d_m]^n}\1_Y(y+z)\,dz .
\]
Use scaled lengths and $d\sigma_N=N^n d\sigma$ in this tube comparison only. The density ratio is unchanged. On the sphere, the above pointwise bound is dominated by a fixed multiple of the average over a ball of radius $C\mathfrak d_m$. A tube of length $a$ and width $a'$ intersects such a ball in volume at most
$C\min(a,\mathfrak d_m)\min(a',\mathfrak d_m)^{n-1}.$
Indeed, on a geodesic tube the longitudinal and transverse coordinates are uniformly Lipschitz, their volume is comparable with product volume, and longitude is interpreted on the circle. Integrating the pointwise bound over $T$ and changing the order of integration gives
\[
 \frac{|Y\cap T|}{|T|}\lesssim
 \frac{|Y\cap T'|}{(a+\mathfrak d_m)(a'+\mathfrak d_m)^{n-1}}
 \lesssim \frac{|Y\cap T'|}{|T'|}.
\]
If the enlarged width is a fixed fraction of the sphere's radius, use the global average instead. Since $2^{-J_0}\mathfrak d_m\le1$, the enlargement changes $p$ only by a constant. The integrated count of second marks is therefore polynomially bounded. Apply the polynomial threshold, adjoin the surviving endpoints and repeat the inheritance operation; denote the lists and predecessors by $L_m^+,p_m^+$. Together with the geometric deletion specified below, the deleted set has measure at most $CH^{-2D_1-6}|E_0|$. The elementary $O(H)$ variation bound restores its tests at cost $O(H^{-2}\|h^0\|_{2,2})$, where $\|h\|_{2,2}^2=\int\sum_i|h_i|^2\,d\sigma$.

Let $F'$ be the retained set and $h_i$ the resulting tests after splitting. On the set $E'$ of active pairs use
\[
 \mu(B)=\int\sum_{i:(x,i)\in B}|h_i(x)|^2\,d\sigma(x),
 \qquad E_V=\{(x,i)\in E':j(x,i)\in V\}.
\]
Intersection with $Q$ restricts $x$. Write $\mathcal P((a,b],B)$ for the adjoint sum with the tests in $B$, grouped by their actual endpoints. Reversed intervals are empty.

Put $u_e=\lfloor u\rfloor_e$ and $A_V=\max(u_l,p_r)$. Choose nondecreasing lower endpoints $c_V\in\cD_j$ along each chain, with $c_{\rm root}=c$ and $\max(c,A_V)\le c_V\le u$. Write
$R_V=\mathcal P((c_V,u],E_V),\qquad G_V=R_V-R_{V_{L}}-R_{V_{R}},$
taking both children as zero at a leaf. Then
\begin{equation}\label{many:rec}
 \|R_{\rm root}\|_2\lesssim L\mu(E')^{1/2}
       +\sqrt L\Big(\sum_V\|G_V\|_2^2\Big)^{1/2}.
\end{equation}
At a split,
\[
 c_{V_L}\ge p_m,\quad j\le m,
 \qquad u_m\le c_{V_R}\le u<u_m+2^{-m}.
\]
Hence no dyadic cell of depth $\le m$ in $[c_{V_L},u)$ is marked initially, and both right endpoints round to $u_m$ ($B_0=0$ in \eqref{s5:40}). The coarse cell is the original endpoint cell, so its test lies in $Y_I$. In the smooth expansion subtract endpoint terms before grouping equal symbols. Intervals interior to a fine cell cancel; at most two disjoint intervals cross its boundary. The same bounded multiplicity holds for coarse terms and terminal errors. Each left maximal block is used once per point, at most two per depth per interval. By \eqref{s3:smooth},
\[
 |\langle R_{V_{L}},R_{V_{R}}\rangle|
 \lesssim \|R_{V_{L}}\|_2\mu(E_{V_{R}})^{1/2}
       +H^{-7}\mu(E_{V_{L}})^{1/2}\mu(E_{V_{R}})^{1/2}.
\]
The first term is the terminal error. If $X_q^2=\sum_{V\text{ in generation }q}\|R_V\|_2^2$ and likewise $Z_q$ uses $G_V$, disjointness of the pair sets gives
$X_q\le Z_q+X_{q+1}+C\mu(E')^{1/2}$. Summing over $O(L)$ generations proves \eqref{many:rec}.

We record the following weighted list estimate. On each $Q\in\cQ_m$, group intervals with a common left endpoint and ordered upper endpoints $y$, with disjoint interiors of the convex hulls of the groups. There are polynomially many candidates. Give the endpoints weights $w_y\ge H^{-O(1)}$ with $\sum_yw_y\le1$ in each group. For disjoint actual increments on $B$,
\begin{equation}\label{many:code}
 \|T^*h\|_2^2\lesssim L^2\int_B(1+\log(1/w_y))\,d\mu.
\end{equation}
Place the adjacent intervals of lengths $w_y$ in order in $[0,1)$. In each choose a dyadic interval of length at least $w_y/4$ and form their ancestor tree. The prefix to $y$ consists of the bypassed left subtrees and its leaf. At most two blocks occur at a level and $O(1+\log(1/w_y))$ blocks are used in all. Apply the single-level estimate \eqref{basic} at each of the $O(L)$ levels and Cauchy--Schwarz. The usual unweighted list bound costs $CL^3\mu(B)$ in squared norm.

For a nonempty ordinary right step with $c_V=A_V\ge c$, put $a=u_l$, $y=u_m$. Then $p_r<y$, $p_r=\pi_r(y)\in\cD_m$. On $Q_m$ group by $a,p_r$; the increments $(\max(a,p_r),y]$ have disjoint group hulls. Use
\[
 q_V(y)=\frac{\mu(E_{V_{R}}\cap Q_m\cap\{u_m=y\})}
                   {\mu(E_{V_{R}}\cap Q_m\cap\{u_l=a\})},
 \qquad w_y=(q_V(y)+H^{-C})/2.
\]
The candidate count is polynomial because each $Q_j$, $j>m$, containing $Q_m$ supplies only a polynomial list. Take $C$ sufficiently large.

Write $\mathcal H(B,v\mid\cQ_e)$ for unnormalized conditional entropy, and $\mathcal H_V=\mathcal H(E_V,u_l\mid\cQ_l)$. Since $u_l$ is a function of $u_m$,
\[
 \int_{E_{V_{R}}}\log(1/q_V(u_m))\,d\mu
 =\mathcal H_{V_{R}}-\mathcal H(E_{V_{R}},u_l\mid\cQ_m)
 \le\mathcal H_{V_{R}}+\mathcal H_{V_{L}}-\mathcal H_V+\mu(E_V)\log2.
\]
Here refine the spatial partition in the second entropy and combine the two children. At a leaf the list on $\cQ_{j-1}$ is still polynomial. Hence
\begin{equation}\label{many:right}
 \sum_V\int_{E_{V_{R}}}\log(1/q_V(u_m))\,d\mu\lesssim L\mu(E').
\end{equation}
The squared cost of the ordinary right steps is $O(L^3\mu(E'))$ by \eqref{many:code}. Restrictions use the original proportions.

Set
\[
 \begin{gathered}
 \Lambda_0=\log(2L),\quad \lambda=\Lambda_0^{3/2},\quad
 b=2^{\lfloor\log_2(L/\lambda)\rfloor},\quad N_H=\lceil1000\log_2H\rceil,\\
 b_V=\max\big(\{1\le k\le b:|V|>2^{k+6}N_H\}\cup\{0\}\big).
 \end{gathered}
\]
Proceed from the root. At an uncovered left step $V\to U=V_{L}$ with $b_V>0$, let $W=[a_W+1,r_W]$ be the descendant $b_V$ generations below $U$ containing $j$. If $p_m>u_{a_W}$, prescribe
$c_Z=\max(c,p_m^+,p_{r_W})$
for every $Z$ from $U$ through $W$, and resume at the step out of $W$. At every other uncovered step $V\to Z$ use $c_Z=\max(c_V,A_Z)$, and at a leaf take the final increment to $u$. The $A_Z$ increase down each chain. Within a prescribed stretch, $u_{l_Z}\le u_{a_W}<p_m$, $p_{r_Z}\le p_{r_W}$. An old predecessor $p_k^+$ with $k\ge m$ also satisfies $p_k^+\le p_m^+$. Thus the required monotonicity holds. There are $O(L/b)$ full stretches and at most one shortened stretch per chain, since $0<b_V<b$ implies $|W|\le 2^6N_H$.

At a stretch entrance $V$ split its increment at $\max(c,p_m^+)$. For the first portion both endpoints belong to polynomial lists on $\cQ_m$: if nonempty its upper endpoint is $p_m^+$, the old $u_l=\lfloor p_m^+\rfloor_l$, and the inherited $c$ is determined by the relevant ancestor grid. Other old predecessors are unchanged by rounding to $\cD_m$ when below the upper endpoint. For the second portion let $S$ be the pairs beginning the stretch; we have
\begin{equation}\label{many:jump}
 \left\|\sum_W \mathcal P((\max(c,p_m^+),p_{r_W}],S\cap E_W)\right\|_2
 \lesssim (L^{3/2}+b_V)\mu(S)^{1/2}.
\end{equation}
On each $W$ the list on $\cQ_{r_W}$ costs $CL^{3/2}\mu(S\cap E_W)^{1/2}$. At an intervening split $s$, the left endpoints are on $\cD_j\subset\cD_s$ and any dyadic cell contained in the corresponding half-open interval is unmarked in the second round (otherwise its right endpoint exceeds $p_m^+$ and is at most $u$). On the right
\[
 u_s\le u_{a_W}<p_m\le\max(c,p_m^+)<p_{r_W}\le u<u_s+2^{-s}.
\]
Thus a dyadic cell $I$ containing this coarse cell contains $p_m$, and the test point belongs to $Y_{m,I}$. Apply the residual pairing argument using the second-round tubes, which permit smaller widths. Each test is assigned by its actual upper endpoint, so overlaps between the sets $Y_{m,I}$ do not introduce extra multiplicity. Summing the recurrence over the $b_V$ generations gives \eqref{many:jump}.

A nonempty ordinary update with $c_V>A_V$ passes the original $c$ or a predecessor left by the last stretch. This happens at most once initially and once per stretch. Its new endpoint is $p_m$ or $u_m$; both endpoints belong to polynomial lists on $\cQ_m$ by upward rounding. Use the unweighted list bound on the disjoint increments. The same applies at leaves. Left steps with $b_V=0$ occur in only $O(1+\log L)$ generations. Together with \eqref{many:right}--\eqref{many:jump}, the sum of squared costs so far is
\begin{equation}\label{many:paid}
 C[L^3(1+\log L)+L^4/b]\mu(E')\lesssim L^3\lambda\mu(E').
\end{equation}

At an ordinary left entrance with $b_V\ge1$ where no stretch starts, put
$c_0=\max(u_l,p_r)=c_V\ge c$, $z=p_m$, so $c_0<z\le u_{a_W}$.
Follow the path from $U$ to $W$. At every right turn at $P=[a+1,r_P]$ with split $s$ take
\begin{equation}\label{many:step}
 (\max(c_0,\lfloor z\rfloor_a),v],\qquad v=\lfloor z\rfloor_s.
\end{equation}
Initially $\lfloor z\rfloor_l=u_l$. The nonempty intervals concatenate to $(c_0,z]$, since $z=\pi_m(u_{a_W})\in\cD_{a_W}$. For each nonempty interval,
\[
 \lfloor z\rfloor_a=u_a,\qquad
 v=\min(z,u_s)\in\{u_s,\pi_m(u_s)\},\qquad p_r\in\cD_s.
\]
Indeed if $z<u_a$, upward closure in $\cD_a$ forces $z\in\cD_a$ and the interval is empty. At depth $s$ use the same argument. Also $p_r<v$ implies $p_r$ is unchanged by upward rounding to $\cD_s$. Within $Q_s$ the groups indexed by $u_a,p_r$ have common left endpoints and disjoint hulls. Even as $P$ varies, the possible endpoints in $M=Q_m$ form polynomial lists.

Let $q_P(y)$ be the conditional proportion with $u_s=y$, given $u_a$ on $E_{P_{R}}\cap Q_s$, as above. On the set $B_{V,P}$ of pairs for which \eqref{many:step} is nonempty use the proportion
\[
 p_{V,P}=
 \begin{cases}
 q_P(u_s),& z\ge u_s,\\
 \displaystyle\frac{\sum_{y:\pi_m(y)=\pi_m(u_s)}q_P(y)}
 {\sum_{y:\pi_r(y)=\pi_r(u_s)}q_P(y)},&z<u_s.
 \end{cases}
\]
Omit zero-mass groups. For fixed $V,P,Q_s,u_a,p_r$ and either case, the weights of distinct endpoints sum to at most one. In the second case use $\pi_r(\pi_m(y))=\pi_r(y)$, by the inheritance and $y\in\cD_s$. We have
\begin{equation}\label{many:budget}
 \sum_{V,P}\int_{B_{V,P}}(1+\log(1/p_{V,P}))\,d\mu
 \lesssim L\mu(E').
\end{equation}
For a fixed pair and $P$ the first case occurs for at most one $V$, since $u_s$ belongs to its actual left increment and these increments are disjoint along the chain. For fixed $V$ the second case occurs at most once (the step has reached $z$). For fixed $P$, the containing left entrances satisfy $r_1\ge m_1\ge r_2\ge m_2\ge\cdots\ge s$; the conditioning events are successively refined. Therefore their logarithms in the second case sum pointwise to at most $\log(1/q_P(u_s))$. Apply \eqref{many:right}; the step count is bounded by the tree height.

If $p_{V,P}<e^{-b}$ at any step of an entrance, estimate the entire interval $(c_0,z]$ for that pair by the unweighted list bound on $M$. By \eqref{many:budget} the sum of squared costs is at most $CL^4b^{-1}\mu(E')$, absorbed in \eqref{many:paid}. For the other steps $1+\log(1/p_{V,P})\le1+b$. It remains to bound their adjoint sums within each entrance, in squared sum over entrances, by $CL^3\Lambda_0^{3/2}\mu(E')$.

Put $\xi=(x,i)$, $\mathfrak m=\mu(E')$. For a function of the remaining nonempty original steps $(V,P,\xi)$ let $\langle\cdot\rangle_*$ mean integration in $\mu$ and summation over the steps in \eqref{many:budget}. All indices use the same marks and distributions; each increment lies within its original selected interval.

Fix the entrance $V=[l+1,r]$ at $m$, $U=V_{L}$, and $M\in\cQ_m$. Partition the frequency axis into half-open gaps $A$ between successive points of $(L_r\cap\cD_m)\cup\{0,1\}$. Take $A$ containing $z$, so $\inf A=p_r$. Let $B_t(z)$ be its dyadic frequency cell at depth $t$, and write $n(B)=\#(L_m(M)\cap B)$. Bisect the original time window $P_{L}$ until no later than generation $b_V$ below $U$. At a visited node $D=[a_D+1,s_D]$ of depth $d_D$ relative to $U$ put
\[
 C_D=B_{a_D}(z),\quad v_D=\lfloor z\rfloor_{s_D},\quad
 I_D=(\max(c_0,\lfloor z\rfloor_{a_D}),v_D].
\]
Each bisection preserves the interval sum. When $I_D$ is nonempty, $v_D,z\in C_D\cap A$ and $\inf I_D=\inf(C_D\cap A)$. By upward rounding and $p_r<v_D\le u$, $p_r\in\cD_{s_D}$.

For fixed $V,D,Q_{s_D},C_D,A$, form the probability $q_D$ on $C_D\cap\cD_{s_D}$. At an original left step $D=P_L$, form $\nu_D$ from proportions of distinct upper values in the two cases of \eqref{many:budget}: each collection has mass $\le1$, so use half of each and put the remainder at $\inf C_D$. At $U$ begin with the point mass at its left endpoint. At every node set $q_D$ equal to the mean of the incoming distribution and $\nu_D$ (or the incoming distribution alone if $\nu_D$ is absent). For a split at $t$, the two incoming child measures are
\[
 (\lfloor\cdot\rfloor_t)_\#q_D,\qquad
 q_D|_{B_t(z)}/q_D(B_t(z)),
\]
using the left-endpoint point mass if the denominator vanishes. Nested spatial and frequency cells fix all ancestor parameters. Thus $q_D$ is shared by the tests. At an original nonempty step $u_{a_D}=\inf C_D$. The second-case denominator
$\sum_{y:\pi_r(y)=\inf A}q_P(y)$ is independent of the upper value. Count repeated endpoints once per case, do not renormalize after restrictions, and keep $A$ at descendants even when $I_D$ is empty; $q_D$ need not be supported in $A$.

If $D$ splits at $t$, write $C^+=B_t(z)$. The actual values satisfy
$v_D\in C^+$, $v_{D_{L}}=\lfloor v_D\rfloor_t$, $v_{D_{R}}=v_D$, and
\[
 q_{D_{L}}(v_{D_{L}})\ge\tfrac12 q_D(C^+),\qquad
 q_{D_{R}}(v_{D_{R}})=q_D(v_D)/q_D(C^+).
\]
The right child cannot simultaneously be an original left step. Since $q_{P_{L}}(v)\ge p_{V,P}/4$, denominators do not vanish on the actual path. Put $e_D=1+\log(1/q_D(v_D))$. Then
\[
 e_{P_{L}}\le1+\log(4/p_{V,P}),\qquad
 e_{D_{L}}+e_{D_{R}}\le e_D+1+\log2.
\]
Let $E_D$ be the minimum of $e$ along the path from $P_{L}$ to $D$, rounded down to a power of two. It is nonincreasing, $1\le E_D\lesssim b$. Stop at $E_D<16$ or at $d_D=b_V$; otherwise stop when $d_D$ has prescribed residue $\sigma_E$ modulo $h_E=E/16$, $E=E_D$. At other nodes visit both children, including empty intervals. On entering a level $E$, $e_D<2E$ and each child has $e$ at most the parent plus $\log2$. Until dropping the level or stopping there are at most $h_E$ successive generations. Hence
\begin{equation}\label{comb:levels}
 \begin{aligned}
 \#\{d_D:E_D=E,\ D\text{ terminal at this entrance}\}&\lesssim b/E,\\
 \#\{v_D:V,D,Q_{s_D},C_D,A,E\text{ fixed}\}&\le e^{CE}.
 \end{aligned}
\end{equation}
The latter follows from the distinct masses in the common $q_D$.

Choose the residues in decreasing $E$. Once the higher levels are fixed, start from the first nodes entering $E\ge16$ on unstopped paths. List the nodes below them at the same $E$, within the next $h_E$ generations and the cap $b_V$. A candidate of residue $\sigma_E$ is visited and terminal: none of its strict ancestors since entering the level has that residue. Conversely every visited node is listed. Choose the residue maximizing the integrated number of listed nodes of that residue. Writing $I_E,Z_E$ for internal and terminal counts, this gives
$\langle I_E+Z_E\rangle_*\le h_E\langle Z_E\rangle_*$.
At smaller levels there are no internal nodes. If $I$ counts all internal nodes and $\cD$ all terminals, the entropy splitter inequality telescopes to
\[
 16\langle I\rangle_*\le\Big\langle\sum_{D\in\cD}E_D\Big\rangle_*
 \le\langle e_{P_{L}}+(1+\log2)I\rangle_* .
\]
As the number of visited nodes is $2I+1$, \eqref{many:budget} gives
\begin{equation}\label{comb:mass}
 \Big\langle2I+1+\sum_{D\in\cD}E_D\Big\rangle_*\lesssim L\mathfrak m.
\end{equation}

If a nonempty terminal window has $p_r>\inf C_D$, set it aside as interior. In this case $c_0=p_r$ and
\[
 I_D=(p_r,v_D],\qquad a_D<\kappa(p_r)\le s_D,
 \quad \kappa(y)=\min\{t:y\in\cD_t\}.
\]
It is the first nonempty window of this entrance, since preceding upper endpoints are at most $\lfloor z\rfloor_{a_D}$. Otherwise call it exterior; then $p_r=\pi_r(\inf C_D)$ and the condition on $A$ in the second bound of \eqref{comb:levels} is redundant.

For each generation $d_D$ split windows by parity of their positions. The gap between successive same-parity windows, their lengths $s_D-a_D$, and $m-s_D$ are at least $N_H$: at the bottom generation every window length is at least $32N_H$, and $D\subset P_{L}$ leaves room for $P_{R}$ on its right. Preselect both endpoint depths of all windows of a prescribed generation and parity. None lies in the interior of a window used.

Starting at $U$, follow right children through nodes $[a_j+1,m]$ splitting at $t_j$ with left children $L^{(j)}$. Every window is in some $L^{(j)}$. In each nonempty $L^{(j)}$ take the least admissible $s_D$ as common angular depth $z_j$, before grouping. The minimum is over every possible generation, parity, class and spatial cell in that subtree. Because $z_j-a_j\ge N_H$ and $2s_D\le2t_j\le m+a_j+1$,
\[
 z_j\le s_D,\qquad H^{20}W_{s_D}^{-1}2^{-z_j/2}
             \lesssim H^{-480}\ell_m .
\]
Successive common depths exceed the preceding group's largest depth by at least $N_H$. These separations permit the angular and spatial localizations below.

For each pair $\xi$ and contributing entrance include every right turn between the first and last nonempty original steps, putting a dummy window of level one on each intervening empty turn. Use the same $z$. Replace nonempty original steps by their terminal windows. These windows concatenate in time. The depth ranges spanned by distinct entrances meet only at endpoints: if $P,P'$ are the previous last step and the next first step then $u_{a_P}<z$ and $u_{s_{P'}}>c'_0\ge z$. Thus $P'$ cannot strictly precede $P$. Their total spans and dummy counts are $O(L)$.

Traverse each left refinement tree before its right turn and return, counting the edge from the parent to its root. Each such traversal uses twice its number of nodes. By \eqref{comb:mass} the integrated sum of walk lengths and window levels is $O(L\mathfrak m)$. Discard empty windows before the first nonempty window. If that window is interior, remove it and force a break after it. Break among the remaining windows at each occurrence of
$n(B_{s_D}(z)\cap A)<\tfrac12 n(C_D\cap A)$
and at the end, testing also the empty and dummy windows. These are the batches. Consecutive windows after the first have $a_{D'}=s_D$, $\inf(C_{D'}\cap A)=v_D$; the first starts at $c_0$ or the endpoint of the removed interior window. Empty and dummy windows thus have upper endpoint equal to their starting point. No endpoint proportion is required for them.

For a batch of $r_*$ windows let $C_*$ be the intersection of its first parent cell with $A$ and $D$ its final window. Then
$n(C_*)\le2^{r_*-1}n(C_D\cap A)$. Let $\Delta$ be the undirected tree distance from the previous final or removed interior window to $D$. For a batch beginning at the first nonempty window $D_1$ of this entrance, belonging to $P_1$, put instead
$\Delta=\rho(P_1;c_0)+d_{D_1}-d_{P_1}+\dist_U(D_1,D),$
where $\rho(P;c_0)$ is the distance from $P$ to the path from $U$ to the leaf containing $\kappa(c_0)$ (the path is just $U$ if the index is outside it). For successive first steps $P_j$ and lower endpoints $c_j$ along the pair,
\[
 u_{a_{P_{j-1}}}<c_j\le u,\qquad
 a_{P_{j-1}}<\kappa(c_j)\le s_{P_j}\le r_{P_{j-1}}.
\]
The previous step lies on the reference path if it is inside the present $U$, and otherwise contains $U$. Thus $\rho(P_j;c_j)$ is at most the difference of their depths in the full tree, and the sum of these $\rho$ terms is $O(L)$. The other distances are bounded by disjoint portions of the walk.

At a batch end choose the power of two $F$ with
$F\le E_D+\Delta<2F$. Then $E_D\le F\lesssim b$. If $\mathcal F_V$ denotes the integrated sum of these weights $F$ over the batches at entrance $V$, the traversal bound gives
\begin{equation}\label{comb:batchmass}
 \sum_V \mathcal F_V\lesssim L\mathfrak m.
\end{equation}

For every label $\zeta\in L_m(M)\cap[0,1)$ take its gap $A$ and $c(\zeta)=\max(\inf A,\lfloor\zeta\rfloor_l)$. A window is a root for this label if the halving rule holds for $\zeta$ or
$\lfloor\zeta\rfloor_{a_D}\le c(\zeta)<\lfloor\zeta\rfloor_{s_D}.$
At a fixed generation time windows have disjoint interiors; along a label the counts decrease. Hence there are $O(L)$ halvings and at most one crossing per generation, so $O(bL)$ roots for each label. Allow it to mark both endpoint depths of nodes at distance at most $2F$ from a root or its reference path, within $U$. The allowed depth count is $O(L^2 2^{2F})$.

All labels in $C_D\cap A$ are allowed at $a_D,s_D$ for the actual final window of a batch. For the initial batch use the definition of $\Delta$ and common $c(\zeta)=c_0$. Otherwise the preceding halving or interior window is a root for these labels: since its right depth is at most $a_D$, their two roundings there agree with $z$, so they meet its halving or crossing condition.

For a nonempty final window put
\[
 \iota=\left\lfloor\frac{\log n(C_D\cap A)}{\lambda F}\right\rfloor,
 \qquad w=\exp((\iota-1)\lambda F).
\]
Fix $M,A,F,\iota$. Mark both endpoints of $B\cap A$ for every depth-$t$ cell $B$ with at least $w$ labels allowed at $t$; include the endpoints of $A$. Let $G=(g_-,g_+)$ be a successive gap and $y_D$ the last mark in $[\inf(C_D\cap A),v_D]$ ($y_D=v_D$ for empty final windows). Both endpoints of $C_D\cap A$ are marked at $a_D$. If $y_D>\inf(C_D\cap A)$, take a witness at $a_D<t\le s_D$: a deeper witness is replaced by its depth-$s_D$ ancestor, whose labels in $A$ are allowed there. If $y_D<v_D$, maximality forces the ancestor's right boundary in $A$ to equal $y_D$; at $y_D=v_D$ the assertion is immediate. Thus $y_D\in\cD_{s_D}$.

For a nonempty residual $(y_D,v_D]$, $y_D=g_-$ and $v_D\in G\subset C_D\cap A$. Every depth-$s_D$ cell whose interior meets $G$ has fewer than $w$ labels in its intersection with $A$; otherwise it would put a marked boundary in the gap (which contains the depth-$s_D$ grid point $v_D$). With a fixed nondyadic $\zeta_G\in G$ put
\begin{equation}\label{comb:gap}
 a_D<t_G:=\min\{t:n(B_t(\zeta_G)\cap A)<w\}\le s_D.
\end{equation}
Thus candidate windows of a gap lie on a common time chain; in the interior case replace $t_G$ by $\kappa(p_r)$. If $w\le1$, $v_D$ is already marked by the cell containing $z$. Hence nonempty residuals have $F\lesssim L/\lambda$ and $O(L/(\lambda F))$ possible $\iota$.

Combine each batch before the final residual into $(\inf C_*,y_D]$. Use one common weight table on $M$. Each label $\zeta$ contributes
\[
 1\text{ at }c(\zeta)\text{ and at }\inf(B_{s_D}(\zeta)\cap A)\text{ for its roots},
 \qquad 2^{-4F}\text{ at both endpoints of }B_t(\zeta)\cap A
\]
for every dyadic $F\lesssim b$ and allowed $t$ in the second contribution. Total weight per label is $O(L^2)$; weights strictly inside $C_*$ come from its labels. The endpoint weights obey
\[
 w_{\rm left}\ge n(C_*),\qquad
 w_{\rm right}\ge 2^{-4F}
 \begin{cases}\max(1,w),&y_D\text{ interior to }C_D\cap A,\\
 n(C_D\cap A),&\text{otherwise}.
 \end{cases}
\]
The first holds by the common initial lower endpoint or preceding halving/interior crossing. Since $n(C_D\cap A)<e^{2\lambda F}w$ at nonempty final windows, the ratio of internal weight to the smaller endpoint weight is at most
$CL^2 2^{r_*+4F} e^{2\lambda F}.$
The same ratio holds for empty final windows (upper endpoint equals starting point). Order the table intervals by frequency; choose dyadic-grid points near the interior edges of the endpoint intervals, strictly inside them, with mesh between $1/8$ and $1/4$ of the smaller weight. Maximal binary blocks between these points map to the required middle interval (discard empty images). Their count and number of lengths are
$O(\Lambda_0+r_*+\lambda F),\qquad O(L),$
since the least weight is $2^{-O(b)}$ and total weight is polynomial in $H$. At each length, disjoint images allow combination of tests with addition of squared norms. By traversal and \eqref{comb:batchmass}, the integrated block count is $O(L\lambda\mathfrak m)$. Apply \eqref{basic} and Cauchy--Schwarz over lengths. For the middle adjoint sum $B_V$ this yields
\begin{equation}\label{comb:result}
 \sum_V\|B_V\|_2^2\lesssim L^3\lambda\mathfrak m,\qquad
 \sum_V(\mathcal F_V+\mathcal E_V^{\rm in})\lesssim L\mathfrak m,\qquad
 \mathcal E_V^{\rm in}=\sum_E E\mu^{\rm in}_{V,E}.
\end{equation}
Here $\mu^{\rm in}_{V,E}$ is the mass of actual interior intervals. The only intervals still to estimate are the interior $(p_r,v_D]$ and exterior residual $(g_-,v_D]$. Within one such gap or predecessor interval they have a common left endpoint; at most one is used at each point, also across test indices. Equal right endpoints may therefore be combined on a common spatial cell at no increase in the test energy.

We consider terminal windows $D=[a+1,s]$ with $s-a,m-s\ge N_H$, $m$ the entrance split, and $M\in\cQ_m$. Lengths are now actual spherical lengths, so the cube $\cQ_s$ has side comparable to $\ell_s$. Put $B_*=L^{100}$.

Write $\mathcal N=\Lambda-h/2$ and $D_v=\mathcal N-J_v$. On a maximal $\epsilon\tau_s$-separated net in the oriented Grassmannian $\mathcal G$ take the Voronoi cells $\theta$ with centers $v_\theta$, for small fixed $\epsilon$. In \eqref{s4:25} use $M_{s,v}$ with support $0\le D_v\le\epsilon^2 W_s/100$ and the radial factor giving the identity on a fixed enlargement of the annulus. Define
\[
 d\mu_s(v)=(N/W_s)^{n-1}\,d v,\qquad
 \chi_{s\theta}=\int_\theta M_{s,v}^2\,d\mu_s(v),\qquad
 \sum_\theta\chi_{s\theta}=1
\]
on that region. Each cell has bounded $\mu_s$-measure. All multipliers commute with $\mathcal N$, but not in general with one another. Thus $\chi_{s\theta}\chi_{z\omega}$, $z\le s$, acts first by the coarser operator.

By \eqref{sep} and the neighboring-plane estimate, the cutoff may be enlarged smoothly at its center with error $O(e^{-cW_s})$. Indeed, on $\theta$ the quantity $k|v-v_\theta|^2\lesssim\epsilon^2W_s$; fix the enlargement constants first and take $\epsilon$ small. The same exponential bound controls products of separated caps, with separation measured at the coarser radius. Since $W_{J_0}\ge(1+J)^{10000}$, all fixed polynomial sums in $N$ of such errors are $O_B(N^{-B})$. The bounds persist after a fixed enlargement of the deficit. Insert $\sum_{\theta,\omega}\chi_{s\theta}\chi_{z\omega}=1$ before omitting unrelated pairs, keeping the order of the operators. The comparable-frequency identity interval is enlarged to include the allowed translations.

For $Q\in\cQ_s$ put $\omega_Q=(1+|x-x_Q|^2/\ell_s^2)^{10n}$. The higher commutator estimates \eqref{s4:26}--\eqref{s4:27} give
\begin{equation*}
 \sum_\theta\int\omega_Q^2|\chi_{s\theta}h|^2\,d\sigma\lesssim\|h\|_2^2
 \quad(\operatorname{supp}h\subset Q),\qquad
 \sum_Q\omega_Q^{-1}\lesssim1.
\end{equation*}
For $\ell\ge\ell_s$, $y\in\mathbb S^n$ and $\Omega=(1+|x-y|^2/\ell^2)^{10n}$ we also have
\begin{equation}\label{a:weights}
 \sum_\theta\|\Omega^{p/2}A_\theta f\|_2^2\lesssim\|\Omega^{p/2}f\|_2^2,
 \qquad p=1,2,
\end{equation}
where $A_\theta$ is an integrated cap or a smooth enlarged cutoff about a separated net point, with a fixed smooth radial restriction to comparable frequencies. Indeed, for every mixed coordinate commutator,
\[
 \sum_\theta\|(\ad_x^\nu A_\theta)f\|_2^2
 \lesssim_\nu\ell_s^{2|\nu|}\|f\|_2^2 .
\]
For integrated caps this is Cauchy--Schwarz on each axis cell followed by the angular average of the enlarged input support. In the discrete case let $\Pi_\theta$ denote the enlarged input projection. The nearby products have bounded multiplicity, and all other products have norm $O_\nu(e^{-cW_s})$. Schur's test on the matrix $(\Pi_\theta\Pi_{\theta'})$ gives the same bound. Move coordinate powers $(x-y)^\nu$ past $A_\theta$ and expand the polynomial weight. Every commutator factor $\ell_s$ is absorbed by $\ell^{-1}$. This proves \eqref{a:weights}. For $\chi_{s\theta}\chi_{z\omega}$ sum first in $\theta$ for fixed $\omega$, then in $\omega$, since $\ell_z\le\ell_s$.

On a cap of deficit at most $W_s/4$, the square-variation estimate \eqref{s4:28} has cost $O(\sqrt{\log(2K)})$ for $K$ disjoint intervals on a common translated $W_s$-grid. Define, in normalized frequency coordinates,
\[
 m_{s,I}=\int_0^{1/8}P_{I+w_s u}\varphi(u)\,d u,qquad
 \varphi\in C_c^\infty((0,1/8)),\quad\varphi\ge0,\quad\int\varphi=1 .
\]
Minkowski gives the same square estimate for $m_{s,I}$. In the opposite orientation the sign of translation changes. The dual input may be restricted to the radial parent cell enlarged by $w_s/4$ on each side, with bounded overlap at fixed depth.

Let $G$ be an exterior gap or a predecessor interval in the interior case. The gaps in a fixed $M$ have disjoint interiors. Their common angular depths $z=z(G)$ may differ. On $Q\in\cQ_z$, $Q\subset M$, combine tests $h_{Q,I}$ before choosing the axis; for a fixed $G$ at most one nonempty interval occurs at a point, by its common left endpoint. For each $M,G,\omega$ take internally disjoint intervals $J'\subset G$ on $\cD_m$, independent of $Q$, and on each $Q$ permit a partial one-to-one matching of $I$ to $J'$. If the number of relevant entries for each $M$ and each fine $m$-axis is polynomial, then
\begin{equation}\label{pairtable}
 \left\|\sum_{M,G,\omega,J'}P_{J'}\chi_{z\omega}
                  \sum_{Q,I:I\leftrightarrow J'}h_{Q,I}\right\|_2^2
       \lesssim L\sum_{M,G,Q,I}\|h_{Q,I}\|_2^2 .
\end{equation}
Put $U_{M,G,\omega,J'}=\sum_{Q,I:I\leftrightarrow J'}\chi_{z\omega}h_{Q,I}$. Insert the level-$m$ resolution on the dual side, omit unrelated pairs, and insert an enlarged cutoff $\widetilde\chi_{m\gamma}$ on the tests. The exponential errors are negligible. By \eqref{a:weights} and Cauchy--Schwarz in $Q$,
\[
 \sum_{M,G,\omega,J',\gamma}\|\omega_M^{1/2}\widetilde\chi_{m\gamma}U_{M,G,\omega,J'}\|_2^2
 \lesssim\sum_{M,G,\omega,Q,I}\|\omega_Q\chi_{z\omega}h_{Q,I}\|_2^2
 \lesssim\sum_{M,G,Q,I}\|h_{Q,I}\|_2^2.
\]
We used $\sum_{Q\subset M}\omega_Q^{-1}\lesssim1$, $\omega_M\lesssim\omega_Q$, and the partial matching. Enlarging the nonnegative sum in $\gamma$ requires that a whole $U$ be retained or discarded; its matching is independent of $\gamma$. On the dual side, for fixed $M,\gamma$, there are only boundedly many relevant coarse caps for each $G$. Enumerate them separately. For each enumeration the $J'$ across different gaps are disjoint. The one-cap square estimate and $\sum_M\omega_M^{-1}\lesssim1$ give dual squared factor $CL\|f\|_2^2$. This proves \eqref{pairtable}. The same proof, with \eqref{a:weights} applied twice, works for $\chi_{s\theta}\chi_{z\omega}$ and $Q_s$ in place of $\chi_{z\omega}$ and $Q_z$.

Use the common angular depths $z_j$ of the subtrees $L^{(j)}$ above. Color common caps by finitely many colors, with the separation constant chosen so that for each color a fine cap meets at most one relevant common cap at each depth. Let $\Theta_\omega$ be the fixed enlargement of a common cap. If two windows have successive distinct common depths and are related to the same level-$m$ axis, the later enlarged common cap is contained in the earlier one: that axis lies a fixed fraction of the larger radius inside it, whereas the ratio of diameters is $O(2^{-N_H/2})$. At the same depth, common caps of the same color coincide when relevant.

Write $\pi(x)=x/(x\cdot p)-p$ in the buffered chart and $R_v$ for the positively oriented right-angle rotation in $v$, zero on $v^\perp$. Restrict all direction sets to $|R_vp|\ge1/2$; the restriction preserves nesting. The chart radius is small and the common depth at least $N_H$, so every axis meeting the chart with $|z_v(x)|\le H^{20}\tau_s$, and every needed neighbor, belongs to this range. The direction $e_v=R_vp/|R_vp|$ is Lipschitz there. We have
$\operatorname{proj}_{v^\perp}(\pi(x)+p)=z_v(x)/(x\cdot p).$
On $p^\perp\cap e_v^\perp$ the projection on the left has smallest singular value $|R_vp|$, as is seen in the plane generated by the projections of $p$ onto $v$ and $v^\perp$. Rotation through $u$ in $v$ fixes $z_v$, so the transverse displacement in the chart is $O(|z_v(x)||u|)$ and the longitudinal speed is comparable to one. For the $m$-level plane and $|u|\lesssim H^{20}/W_t$, $m-t\ge N_H$, this error is $O(H^{40}W_m\ell_m/W_t)=o(\ell_m)$. The same argument applies at level $s$ to propagation of length $W_a^{-1}$. All such lengths fit in the chart buffer. Off the latitude belt use \eqref{capmom},
\[
 \| |z_v|^d\1_{\{D_v\lesssim W_s,\ cN\le\mathcal N\le CN\}}\|_{2\to2}\lesssim_d\tau_s^d ,
\]
then square sum over caps. Latitude restrictions commute with longitudinal projections. For radial-to-longitude endpoint errors first use the moment on the corresponding deficit outputs, then sum the boundedly overlapping degree supports.

Fix an entrance $V$, terminal generation and positional parity. Let $\mathcal S$ be the set of all endpoint depths of its possible windows, and $\mathcal C_*$ all frequency cells at these depths. Set $D_*=\ell_m$ and $n_C(M)=\#(L_m(M)\cap C)$. For a direction set $\Theta$ let $A^{(j)}_{\Theta,p'}$ be the supremum of averages over tubes centered in $\pi(M)$ with direction from $\Theta$, half-length $2^{p'}d$ and half-width $2^{p'}D_*$, where
$\max(D_*,H^{20}/W_j)\le d\le H^{30}/W_m .$
An empty supremum is zero. Define
\[
 N_*(M,\Theta;G)
  =C\sum_{\substack{C'\in\mathcal C_*\\ C'\subset G}}
       \sum_{p'\ge0}2^{-p'}
       [A^{(j(C'))}_{\Theta,p'}(n_{C'}^{1/n};M)]^n .
\]
Write $N_*^{[3]}$ for the sum over a cell and its two adjacent cells (zero outside the annulus). The masses are monotone, superadditive on disjoint frequency sets, and monotone in direction sets. Enlarge the tubes by fixed factors to contain their center cube and apply \eqref{NK} in $L^n$ after dyadic rounding of $d$, for each $p'$. The marking bounds imply
$\int\sum_{C'\in\mathcal C_*}n_{C'}^\circ\lesssim H^{O(1)}|E_0|$ when the constant labels $0,1$ are omitted; those constant labels contribute a polynomially bounded amount directly. There are $O(H)$ length scales, the eccentricity is at most $H^{30}2^{m/2}$, and the $p'$ weights are summable. By deleting one exceptional set over the polynomially many prescribed families we have $N_*(M,\mathcal G;[0,1))\le H^{A_*}$ on the retained set. This deletion precedes the test proportions.

Set $X_0=C_0\Lambda_0$, $\tau=L^{-40000n^2}$, $B_*=L^{100}$, $K_*=400n$, with $C_0>10^6n^2$. For $X_0\le X\le L/2$, the parent $C$ of $D=[a+1,s]$ has mass and grade
\[
 n^*=N_*^{[3]}(M,\Theta_\omega;C),\qquad k=\lfloor\log n^*/X\rfloor
 \quad(n^*\ge H^{-K_*}).
\]
Below threshold it is ungraded. Otherwise mark heavy the level-$s$ cells in $3C$ with mass at least $\tau e^{kX}$ and their two neighbors on each side. There are at most $5e^X/\tau$ such cells, and the union over directions is polynomial since every witnessing cell has mass at least $H^{-K_*-2}$ for the full direction set. Thus for a light $B\subset C$, all level-$s$ cells in $5B$ have mass less than $\tau e^{kX}$.

In the ungraded case the $2D_*$-neighborhood of the union of $M$ carrying a local label in $C$ occupies proportion $O(H^{-180})$ of each relevant longitude arc of length $W_a^{-1}$. If $D_*\ge H^{20}/W_a$, one inscribed ball rules out the ungraded case. Otherwise take $d=H^{20}/W_a$, center the tube at a witness, enlarge to contain the inscribed balls of the other cells on the arc, and integrate arc parameters. A point in these balls is counted for length $O(D_*)$, giving proportion $CH^{20}H^{-K_*/n}$. The longitudinal dual band of width $O(W_a)$ gives the corresponding squared estimate by one-dimensional reproduction and the maximal theorem. The reciprocal cell weights summed over the indicated cells are $O(H^{-100})$ outside their neighborhood.

Fix the entrance, generation, parity, common cap color, $X$ and grade $k$. Split the windows into two adjacent groups. Let $j$ be the least left depth in the later group, $B_0$ a fixed radial level-$j$ cell and $\gamma$ a level-$m$ axis. In the earlier group retain the light cells $B$ with $\dist(B,B_0)\le w_s/3$ and $\dist(v_\theta,v_\gamma)\le C\epsilon\tau_s$. Let $\mathcal X$ be the union of the actual test cubes $Q_s$ using them. For a later window of right depth $t$, let $\mathcal Y_t^0$ be the union of $M'$ admitting a related axis and a parent cell $C'$ with $\dist(C',B_0)\le3w_j$, $n^*\ge e^{kX}$. Admit only later caps related to $\gamma$ with the specified common color, and compute their grade with that common cap. Enlarge the sets by $C_{\rm loc}B_*D_*$, giving $\mathcal X^+$ and $\mathcal Y_t$. We claim for $x\in\mathcal X^+$, $|z_{v_\gamma}(x)|\le H^{20}\tau_m$,
\begin{equation}\label{line}
 \frac1{2r}\int_{-r}^r
   \1_{\bigcup_{t:r\le c'H^{20}/W_t}\mathcal Y_t}
          (\operatorname{Rot}_{v_\gamma}(h)x)\,d h
       \lesssim L^{-2000}.
\end{equation}
Here $c'>0$ is small and fixed. Work with the corresponding lines in the chart (with fixed margins for the transverse error). Fix an earlier witness $B$. Then $3C'\subset5B$, the direction sets are nested and
$r\operatorname{diam}(\Theta_{\omega'}\cup\{v_\gamma\})\ll D_*$. Write $a_k=e^{kX}$.

For later tubes with $2^{p'}d\ge r$, move the center to the earlier witness; longitudinal displacement is $O(r+B_*D_*)$, transverse displacement $O(B_*D_*)$. Increasing $p'$ by $p_0$ with $2^{p_0}\sim B_*$ covers the tube with loss in the $n$th power of the average $O(B_*^{n^2})$ and weight loss $O(B_*)$. Every counted later cell has depth at least $a'>s$, and belongs to one of the level-$s$ cells in $5B$. By lightness the total contribution is at most $CB_*^{n^2+1}\tau a_k$.

For shorter tubes $2^{p'}d<r\le c'H^{20}/W_t$, the length restriction and the absence of selected depths inside $(a',t)$ leave only the three parent cells in $3C'$, each inside one of at most five level-$s$ cells in $5B$. For one such cell $B_1$ define, with $y_0$ the earlier witness in chart coordinates,
\[
 g_{p'}(u)=\frac{\1_{\{|u|\le CB_*r\}}}{(2^{p'}D_*)^{n-1}}
       \int_{\substack{z\perp e_{v_\gamma}\\ |z|\le CB_*2^{p'}D_*}}
                 n_{B_1}(y_0+ue_{v_\gamma}+z)^{1/n}\,d z .
\]
The short-tube average is bounded by $CB_*\mathcal M g_{p'}(u)$, where $\mathcal M$ is the one-dimensional maximal function. For every admissible $p'$,
\[
 \max(D_*,H^{20}/W_s)\le\max(D_*,H^{20}/W_{a'})
      \le r/2^{p'}\le H^{30}/W_m.
\]
Use this length and increase $p'$ by $p_0$ as above. Then
$\frac1{2r}\int g_{p'}\lesssim B_*^nA^{(s)}_{\Theta,p'+p_0}(n_{B_1}^{1/n};M)$.
The indices $p'>CL$ have negligible contributions by the polynomial list bound and $a_k\ge H^{-K_*-1}$. Thus for $G_0=(\sum 2^{-p'}g_{p'}^n)^{1/n}$ the mean is at most
$CB_*^n L^{1-1/n}(B_*\tau a_k)^{1/n}$. If the short-tube mass reaches $a_k/2$, some $B_1$ has
$\mathcal M G_0\gtrsim B_*^{-1}L^{-1/n}a_k^{1/n}$.
Weak type $(1,1)$ gives proportion $O(B_*^{n+1+1/n}L\tau^{1/n})$. The functions and admissible $p'$ depend only on $B_1$, the earlier witness and the fixed arc (take their union for all later windows). There is no number-of-windows factor. This proves \eqref{line}.

Within one $M$, actual intervals of distinct windows of the fixed generation and parity remain disjoint after enlargement by $w_s/4,w_t/4$. Otherwise a light cell $B$ of the earlier interval would have $3C'\subset5B$, since $|C'|\le H^{-1000}w_s$. For the same common color and related fine axis, direction nesting gives
\[
 a_k\le N_*^{[3]}(M,\Theta_{\omega'};C')
     \le\sum_{\substack{B_1\subset5B\\ |B_1|=w_s}}
                  N_*(M,\Theta_\omega;B_1)<5\tau a_k,
\]
a contradiction. Here each counted later frequency cell lies in an individual $B_1$; superadditivity alone would not imply the upper inequality.

\medskip
We establish the following estimates, retaining the order of the angular multipliers. Use degree coordinate $\kappa=N(1+t)+1/2$ (or $\kappa=N(2-t)+1/2$ under reflection). Let $K_d=\ell_d^{-1}=\sqrt{NW_d}$ and $\tau_d=K_d/N$. For a radial level-$r$ cell $B$, $r\le d$, with degree center $\kappa_B$, let $m_{r,B}$ be its smooth cell projection (support extended by at most $w_r/8$ on each side). Put
\[
 P_{\theta B}=\chi_{d\theta}m_{r,B},
 \quad\text{or}\quad P_{\theta B}=\chi_{d\theta}\chi_{z\omega}m_{d,B}
 \quad(r=d,\ z\le d).
\]
In the two-cap case $\omega$ is unique for each $\theta$ and fixed color. With $v=v_\theta$, set $\rho=\min(W_r,K_d)$, $U_v x=(\rho x,K_d z_v(x))\in\R^{2n+2}$.
Multiply its kernel by $\psi(U_v(x-y)/T)$, $T\ge1$, with a fixed real even $\psi\in C_c^\infty(\R^{2n+2})$ equal to one near zero, obtaining $P^0_{\theta B}$; write $R_{\theta B}=P_{\theta B}-P^0_{\theta B}$. Define the coherent analysis
\[
 \mathcal C f(\kappa,u)=\sqrt{d_\kappa}\langle P_\kappa f,\psi_{\kappa,u}\rangle,
 \qquad Z_{\theta B}=1+|\kappa-\kappa_B|/W_r+\dist(u,v)/\tau_d .
\]
The analysis measure is counting measure in degree and probability measure on the oriented planes; distance is chord distance of the oriented bivectors. By \eqref{coherent}, $\mathcal C$ is isometric. For all fixed $p,A>0$,
\begin{equation}\label{st:weighted}
 \|Z_{\theta B}^A\mathcal C R_{\theta B}^*g\|_2
        \lesssim_{A,p}T^{-p}\|g\|_2,\qquad
 \|R_{\theta B}f\|_2\lesssim_{A,p}T^{-p}\|Z_{\theta B}^{-A}\mathcal C f\|_2 .
\end{equation}
The same estimates without $T^{-p}$ hold for $P_{\theta B},P^0_{\theta B}$.

We give the moment proof. Write $X=\xi\cdot U_vx$ and first assume $|\xi|\le1$. For $b=(\ad_X^kP_{\theta B}^*)g$, $\|g\|_2=1$, the degrees satisfy $|\kappa-\kappa_B|\lesssim_k W_r$. For a rotation word with $a$ axial factors $J_v$ and $p$ transverse factors,
\begin{equation}\label{st:word}
 \|J_{\rm word}b\|_2\lesssim_{k,a,p}N^aK_d^p,\qquad
 \|D_v^p b\|_2\lesssim_{k,p}K_d^p .
\end{equation}
For one cap, the exponential angular comparison restricts the output to $D_v\lesssim W_d$ up to $N^{O_k(1)}e^{-cW_d}$. Use \eqref{capmom} for ordered rotation products on that cap, and $D_v=O(W_d)\lesssim K_d$. To bound the commutator, distribute it over the product $m_{r,B}\chi_{d\theta}$ in this order. For an integrated direction $u$ with $\dist(u,v)\lesssim\epsilon\tau_d$, the radial factors act on a fixed enlarged deficit cap about $u$. On it the commutator of $\Lambda$ with any unit linear transverse coordinate $a\cdot z_u(x)$ has norm $O(\tau_d)$. Replacing $z_u$ by $z_v$ costs $O(|u-v|)$ in the commutator, by the difference of the orthogonal projections. Therefore
\[
 \|[X,\mathcal N]/W_r\|\lesssim(\rho+K_d\tau_d)/W_r\lesssim1,
 \qquad K_d^lN^{1-l}/W_r=(W_d/W_r)\tau_d^{l-2}\le1\quad(l\ge2).
\]
Fourier inversion and iterated Duhamel, using the higher radial coordinate commutators in \eqref{s4:26}, give uniformly bounded normalized commutators. Degree and deficit shift only boundedly at fixed order. This proves \eqref{st:word} for one cap.

If there is a coarse angular factor, place it on the left in the adjoint, since all radial factors commute. For $B_\nu=\operatorname{ad}_X^\nu\chi_{z\omega}$ and arbitrary unit bivectors,
\[
 \|\operatorname{ad}_{J_{e_1}}\cdots\operatorname{ad}_{J_{e_i}}B_\nu\|\lesssim_{\nu,i}K_d^i .
\]
Use Duhamel on each plane in the angular integral. Pure coordinate commutators of $D_u/W_z$ obey \eqref{s4:26} since $K_d\le K_z$. For rotation commutators the first uses $[J_e,J_u]$ transverse to $u$; the costs are
\[
 CK_z/W_z=Cq_z\le CK_d,\qquad
 C_iN/W_z\le C_iK_d^i\ (i\ge2).
\]
A mixed term with one coordinate costs $C_iK_d/W_z$. For more coordinates use Jacobi, $[J_e,X]$ a coordinate multiplication of size $O(K_d)$, to move rotations inside the coordinate commutators of $\Lambda$. With a rotation the first-coordinate cost $K_d/W_z$ is absorbed by its budget; for pure coordinate terms $\|[X,D_u]\|\lesssim K_d\tau_z$. Higher coordinate commutators vanish on the rotation generator. Each occurrence shifts degree and deficit by only a fixed number. For $B$ shifting degree by at most $\nu$, its diagonals are Fourier coefficients of $e^{it\mathcal N}Be^{-it\mathcal N}$; hence
\[
 \|\operatorname{ad}_{\mathcal N}^p B\|\le (2\nu+1)(1+\nu)^p\|B\|.
\]
This also applies to the rotation commutators and permits moving $D_v$ past the coarse cap at cost $O(K_d)$ per step. Thus \eqref{st:word} holds without imposing an exact fine deficit support on the coarse operator.

Allow a second phase vector $\xi'$ with $|\xi'|\le|\xi|$ for $b'=e^{iX}b$ (retaining $\xi$ in the commutator); all bounds gain at most a fixed power of $1+|\xi|$. Derivatives of the phase use size $\rho$ for axial and $K_d$ for transverse rotations, since $J_v z_v(x)=0$. For $C=\Lambda^2$, $c_B=\kappa_B+h/2$, we have
\begin{equation}\label{st:rad}
 \|(C-c_B^2)^p b'\|_2\lesssim_{k,p}(1+|\xi|)^{C_{k,p}}(NW_r)^p .
\end{equation}
The estimate on $b$ follows from degree support, also after rotation words. For a product $ab_1$,
\[
 (C-c_B^2)(ab_1)
 =a(C-c_B^2)b_1+(-\Delta a)b_1-2\sum_e(J_ea)(J_eb_1)
\]
with the sign of the cross term determined by the rotation convention. Nonzero derivatives of $K_dz_v(x)$ involve a transverse rotation; axial derivatives cost $\rho$. Since $[C,J_e]=0$, each iteration costs $C_p(\rho^2+N\rho+K_d^2)\lesssim_p NW_r$. Together with $|(\kappa+h/2)^2-c_B^2|\gtrsim N|\kappa-\kappa_B|$ this proves the degree moment bound.

For the angular moments choose $c_1>0$ below one quarter of the lower relative degree bound. By the second part of \eqref{st:word}, $b$ on $J_v<2c_1 N$ has arbitrarily small polynomial tail in $\tau_d$. For $|\xi|K_d\le c_2N$, expand the exponential to order $\lfloor c_1 N/2\rfloor$ with exponential remainder. Each coordinate shifts magnetic index by at most one, so the same tail holds for $b'$ on $J_v<c_1N$ (the polynomial acts with norm at most $1+O(e^{-cN})$ by its uniform remainder). For larger $\xi$ use $\tau_d^{-1}\lesssim1+|\xi|$ and the trivial angular bound. On the remaining space $\kappa\ge c_1N$ and the magnetic eigenvalue $l$ is positive. Apply \eqref{coherent} on each degree and use
\[
 C_p\left(\frac{\kappa-l+1}{\kappa}\right)^p
 \lesssim_p N^{-2p}\big(\kappa(\kappa+h)-l^2\big)^p .
\]
The projection $J_v\ge c_1N$ commutes with $-\Delta-J_v^2$. For even $p$, expand its $p/2$ power into ordered transverse rotations and apply \eqref{st:word} to $b'$. The angular weighted square integral is bounded by $C_pN^{-2p}K_d^{2p}(1+|\xi|)^{C_{k,p}}$. Since $K_d/N=\tau_d$, taking a sufficiently large even integer yields any required angular weight. Together with \eqref{st:rad} this bounds $\|Z_{\theta B}^A\mathcal C b'\|_2$ by a fixed polynomial in $1+|\xi|$.

Finally express the kernel truncation of the adjoint by Fourier inversion as the average of $e^{iX/T}P_{\theta B}^*e^{-iX/T}$ against $\widehat\psi(\xi)$. The zeroth moment is one, all higher moments vanish. Expand through order $k-1$; the remainder has $T^{-k}$ and left phase $u\xi/T$, $0\le u\le1$, while the right phase changes only the unit input. Taking $k\ge p$ and using the rapid decay of $\widehat\psi$ proves the first estimate in \eqref{st:weighted}; duality gives the second. The untruncated form uses $k=0$, and the truncated one follows by subtraction.

Degree centers are $W_r$-separated and angular centers $c\tau_d$-separated. For each $(\kappa,u)$ at most $O((1+R)^{2h+1})$ indices satisfy $Z_{\theta B}\le R$. By \eqref{st:weighted} and dyadic summation,
\begin{align}
 \sum_{\theta,B}\|P_{\theta B}^0f\|_2^2&\lesssim\|f\|_2^2,\notag\\
 \sum_{\theta,B}\|R_{\theta B}\mathcal C^*(\1_{Z_{\theta B}>R}\mathcal C f)\|_2^2
       &\lesssim_p T^{-p}R^{-p}\|f\|_2^2.\label{st:outer}
\end{align}
For the second inequality use \eqref{st:weighted} by duality for every analysis input $b$:
$\|R_{\theta B}\mathcal C^*b\|_2\lesssim T^{-p}\|Z_{\theta B}^{-A}b\|_2$.
The cutoff in analysis space may be replaced by any multiplier of modulus at most one if $R^{-p}$ is omitted. In particular no identity $\mathcal C\mathcal C^*=1$ is assumed.

Take $d=r=s$ and write $G$ for a level-$s$ frequency cell. For each $Q\in\cQ_s$ fix tests $h_{Q,I}$ supported there. To each $\theta,Q,I$ assign an interval $J_{\theta,Q,I}$ of consecutive cells, possibly empty; for fixed $\theta,Q$ the nonempty intervals have disjoint interiors and polynomial count. Put
\[
 h_{\theta,G}=\sum_{Q,I:G\subset J_{\theta,Q,I}}h_{Q,I},
 \qquad A_0^2=\sum_{Q,I}\|h_{Q,I}\|_2^2 .
\]
Then
\begin{equation}\label{st:inner}
 \sum_{\theta,G}\|P_{\theta G}h_{\theta,G}\|_2^2\lesssim LA_0^2,
 \qquad
 \sum_{\theta,G}\|R_{\theta G}h_{\theta,G}\|_2^2\lesssim_p T^{-p}LA_0^2 .
\end{equation}
Restrict first to a fixed enlarged degree annulus. Partition the planes by a separated net into cells $\alpha$ of diameter at most $c'\tau_s$. Let $G[k]$ denote the $k$th translate of $G$ on the full level-$s$ grid (opposite sign in the reflected coordinates). For $R\ge1$,
\begin{equation}\label{st:shift}
 \sum_{\substack{\theta,\alpha:\dist(\alpha,v_\theta)\le R\tau_s}}\sum_G
       \|\1_\alpha\1_{G[k]}\mathcal C h_{\theta,G}\|_2^2
 \lesssim (1+R)^{2h} LA_0^2 .
\end{equation}
To prove this use independent dual inputs $b_G$ supported in $G[k]\times\alpha$ and the enlarged annulus. For each $\theta,\alpha$ put $F_{\theta\alpha}=\mathcal C^*\sum_G b_G$. Since $\mathcal C^*$ acts degreewise and the grid was translated before the annular restriction,
$P_{J[k]}F_{\theta\alpha}=\mathcal C^*\sum_{G\subset J}b_G$.
As $\sqrt{d_\kappa}\lesssim N^{h/2}$ on the annulus, Cauchy--Schwarz in each $\alpha$ and the exponential cap comparison following \eqref{sep} give
\[
 \|\1_{D_{v_\alpha}>W_s/8} F_{\theta\alpha}\|_2
      \lesssim N^{h/2}e^{-cW_s}(\sum_G\|b_G\|_2^2)^{1/2}.
\]
The errors are relative to the analysis inputs, and no lower bound for $\mathcal C^*$ is used. Also $\sum_{\theta,\alpha}\|F_{\theta\alpha}\|_2^2\le\sum_{\theta,\alpha,G}\|b_G\|_2^2$ by degree orthogonality and the contraction $\mathcal C^*$. Insert an enlarged smooth cap at $v_\alpha$ on the test side. Weighted Cauchy with $\omega_Q$ and its reciprocal gives on the dual side $CL$ times the squared input energy by \eqref{s4:28}. On the test side use
\[
 \sum_{\alpha,Q,I}\int\omega_Q
             |\widetilde\chi_{s\alpha}h_{Q,I}|^2\,d\sigma\lesssim A_0^2
\]
by \eqref{a:weights}, and note each $\alpha$ has at most $O((1+R)^{2h})$ neighbors $\theta$. The smooth cutoff is a fixed enlarged deficit cutoff at the center; near annulus ends cover by a bounded number of comparable annuli and choose a smaller $c'$. This proves \eqref{st:shift}.

Group angular distances in dyadic ranges $R$ and degrees in the cells $G[k]$. There $Z_{\theta G}\gtrsim1+|k|+R$. By \eqref{st:weighted}, \eqref{st:shift} and summation of $(1+R)^{2h}/(1+|k|+R)^{2A}$ ($A>h+1$) we obtain \eqref{st:inner} on the enlarged annulus. Outside it $Z\gtrsim N/W_s$, and the crude estimate $\sum_{\theta,G}\|h_{\theta,G}\|_2^2\lesssim(N/W_s)^{h+1} A_0^2$ is absorbed by the tail.

In the successive insertion of points below, decompose the prefix in the original ordered list of $y$ in a direction-independent manner. For a preimage block $(a',b']$ the difference of the two successive monotone maps is
$\1_{(\sigma_i(a'),\sigma_i(b')]}-\1_{(\sigma_{i-1}(a'),\sigma_{i-1}(b')]} .$
At a fixed rank length each family has disjoint interiors. Apply \eqref{st:inner} separately to both. The sum for a cell $G$ is exactly $\1_{\{G\subset(\sigma_{i-1}(y),\sigma_i(y)]\}}$, since the maps fix the left endpoint. Directional choices do not change the tests combined in advance. There are $O(E)$ preimage lengths. For a window $D'$ with test mass $A_{D'}^2$, combine the actual tests for each $(\theta,G)$ and let $f_{D'\theta G}$ and $f^0_{D'\theta G}$ be the original and truncated outputs. Minkowski gives for every $p$,
\begin{equation}\label{st:actual}
 \sum_{\theta,G}\big(\|f_{D'\theta G}\|_2^2+
           T^p\|f_{D'\theta G}-f^0_{D'\theta G}\|_2^2\big)
       \lesssim_p E^2L A_{D'}^2.
\end{equation}
The truncated operator is linear for each cell and cap. Its spatial support is computed from the actual cells using that frequency cell, after combining the difference of maps.

Write $F=\sum_a f_a$ for the earlier group, $a=(D',\theta,G)$, and $A_U^2=\sum_{D'}A_{D'}^2$. In the inner kernels use $T=H^5$. In the outer kernels use $d=m,r=j$, $\Pi_{\gamma B}=\chi_{m\gamma}m_{j,B}$, $T_*=L^{100}$, with the entire extended level-$j$ grid meeting the enlarged comparable annulus and one extra cell at each end. Their cell multipliers, averaged over a common translation, resolve the identity on the spectrum of the earlier group. Assume $j-s,m-s\ge1000\log_2H$ for every earlier window. Put
\[
 \begin{gathered}
 \mathcal I_{\gamma B}=\{a:\dist(v_\gamma,v_\theta)\le C_2\epsilon\tau_s,\ 
                              \dist(G,B)\le w_s/3\},\\
 F^{\gamma B}=\sum_{a\in\mathcal I_{\gamma B}}f_a,\qquad
 g_{\gamma B}=\Pi_{\gamma B}F,\qquad
 g^0_{\gamma B}=\Pi^0_{\gamma B}\sum_{a\in\mathcal I_{\gamma B}}f_a^0 .
 \end{gathered}
\]
The fixed enlargement constant $C_2$ is chosen to cover all significant angular products. The number of retained terms for each $(\gamma,B)$ is $O(H)$, because the windows have distinct splitting depths. We have
\begin{equation}\label{st:group}
 \sum_{\gamma,B}\|g_{\gamma B}-g^0_{\gamma B}\|_2^2
      \lesssim L^{-1000}(\|F\|_2^2+A_U^2).
\end{equation}
On the analysis region $Z_{\gamma B}\le H^{10}$, the deviations are
$|\kappa-\kappa_B|\le H^{10}W_j\ll W_s$ and $\dist(u,v_\gamma)\le H^{10}\tau_m\ll\tau_s$. Thus $\mathcal C F$ there may be replaced by $\mathcal C F^{\gamma B}$, within $O_p(N^{-p}A_U)$ errors even after polynomial summations. Radially incompatible terms vanish, and angularly incompatible terms are exponentially small by the outermost fine cutoff and coherent projection. The same comparison holds for $\Pi_{\gamma B}(F-F^{\gamma B})$.

It remains to bound $(\Pi_{\gamma B}-\Pi^0_{\gamma B})F^{\gamma B}$ and $\Pi^0_{\gamma B}\sum_{a\in\mathcal I_{\gamma B}}(f_a-f_a^0)$. In the first insert $\mathcal C^*\mathcal C$ and split $Z$ at $H^{10}$. On the near part return to $F$ and use \eqref{st:outer} without spatial tail, at squared cost $O_p(T_*^{-p}\|F\|_2^2)$. For the far part Cauchy over the $O(H)$ terms, then \eqref{st:outer} on each $f_a$, gives $C_p H T_*^{-p}H^{-10p}\sum_a\|f_a\|_2^2$. The second expression costs at most $CH\sum_a\|f_a-f_a^0\|_2^2$ by the first Bessel bound. Apply \eqref{st:actual}, with $E\lesssim L$, to obtain \eqref{st:group}.

Finally let $X$ be the union of actual test cells in $\mathcal I_{\gamma B}$. Inner support gives $|x-y|\lesssim H^5/W_s$, $|z_{v_\gamma}(x-y)|\lesssim H^5(\ell_s+\tau_s/W_s)\lesssim H^5\ell_s$; the outer bounds are $CT_*\max(W_j^{-1},\ell_m)$ and $CT_*\ell_m$. The inner contributions are negligible by the depth gaps. In the central belt $|z_{v_\gamma}(x)|\le1/2$ the support of $g^0_{\gamma B}$ is therefore contained in
\[
 \{x:\dist(\operatorname{Rot}_{v_\gamma}(u)x,X)\le CT_*\ell_m
                                  \text{ for some } |u|\le CT_*/W_j\}.
\]
Outside the central belt we may set $g^0_{\gamma B}=0$: use \eqref{st:group} and the enlarged cap moment of $g_{\gamma B}$, then $\sum\|g_{\gamma B}\|_2^2\lesssim\|F\|_2^2$. This remains an admissible error in \eqref{st:group}.

In the interior case write $G=A$ and use its left endpoint $p_r$ in place of $g_-$. Keep $\mathfrak m=\mu(E')$, $Y_E=E+\Lambda_0$. The mass of a group is the sum of integrals of $|h_i|^2$ for actual uses, counting selections but not angular copies.

For an exterior gap and fixed $F,\iota$, only windows with $E\le F$ contribute. Their number is at most
\begin{equation}\label{bf}
 B_F=\min(b,\lceil C(1+\lambda F^2)\rceil).
\end{equation}
By \eqref{comb:gap} the windows lie on one chain. Put $\nu(t)=n(B_t(\zeta_G)\cap A)$ for nondyadic $\zeta_G\in G$; $\log\nu(a_D)$ lies in an interval of length $\lambda F$. There are $O(1+F)$ candidates within $2F$ of the reference path for $c_0$: $p_r$ is unchanged by rounding to $\cD_{a_D}$, so $\kappa(c_0)\le a_D$ and the chain containing $t_G$ has left that path. A batch after an interior window is included since that window contains $\kappa(c_0)$. Every other candidate is preceded by a halving window within $2F$. If the depths of $D_1,D_2$ differ by more than $2F$, the second preceding halving window $D_2'$ lies inside $D_1$. Thus
\[
 \nu(a_{D_2})\le\nu(s_{D_2'})<\tfrac12\nu(a_{D_2'})
                         \le\tfrac12\nu(a_{D_1}).
\]
Select the shallowest remaining candidate and skip the next $2F$ generations. There are at most $1+\lambda F/\log2$ selections, proving \eqref{bf}. In the interior case use $b$. Put $Y_{E,F}=E+1+\log(1+B_F)$ in the exterior case.

Remove the final cell $(y,v_D]$ of length $w_s$, $y\ge g_-$. Fix $(M,G,\omega)$ and collect heavy-cell right endpoints at $X_0$ across candidate windows, plus $g_-$. Round up at each candidate depth and restrict to $G\cup\{g_-\}$; denote the list by $\mathcal P_0$ and predecessor by $\sigma_0$. The table is common to all $E$ and subcells of $M$; each window uses its own generation and parity mass. Upper roundings compose to the coarsest, giving
\[
 \#\mathcal P_0\lesssim(1+b)^2(1+e^{X_0}/\tau),\qquad
 \zeta=\sigma_0(y)\in\cD_s.
\]
The latter follows since upward rounding $\zeta$ at depth $s$ stays below $y$ and belongs to the list.

On $Q_{z_j}$ the direction-independent list of $y$ has at most $B_F e^{CE}$ points, or $be^{CE}$ in the interior case, by \eqref{comb:levels}. The union over directions and subcells of $M$ is polynomial by the directional mass threshold and lower roundings of the original list. Fix $E,F,\iota$ and let $\mu_0$ be the mass. Decompose the prefixes in the rank order of $y$ on $Q_{z_j}$, combining the tests before applying $\sigma_0$ to both endpoints. Decompose their images into binary blocks of the common directional list. The two decompositions have $O(Y_{E,F})$ and $O(X_0)$ lengths. Fix lengths and left/right positions; the monotone map preserves disjointness and yields the partial matching of \eqref{pairtable}. The squared cost of $(g_-,\sigma_0(y)]$ is
$CL\Lambda_0^2Y_{E,F}^2\mu_0$.

In the following translation averages $u$ denotes only the integration parameter. Take the same rightward translation $uw_s$, $0<u<1/8$, for the nonempty interval $(\zeta,y]$, where $\zeta=\sigma_0(y)<y$ and $\zeta^+$ is the next table point or $g_+$. Its sharp projection minus the translated one is the difference of the endpoint intervals $(\zeta,\zeta+uw_s]$ and $(y,y+uw_s]$. In these two errors round $uw_s$ down to multiples of $w_m$. For each spectral point, the averaged rounding error at endpoint $\eta$ is a symbol of size $O(w_m/w_s)$ supported within $w_s/4$ to its right. At fixed window and direction the preimage of $\zeta$ is $\zeta<y<\zeta^+$ (next point of the list), and that of $y$ is a singleton. Decompose these ranges into $O(E)$ block lengths, fixing the left/right positions, and combine tests on $Q_s$ before directional selection. If $R_{\eta,s}$ denotes the averaged error, then
\[
 \sum_{\eta\in\cD_s}\|R_{\eta,s}f\|_2^2\lesssim(w_m/w_s)^2\|f\|_2^2 .
\]
The errors depend only on $\eta,s$, not on $M$ or the angular choice. Apply \eqref{a:weights} on tests; on the dual side first insert the angular cutoff, enlarge the endpoint sum, and use the reciprocal weights. Different gaps at the same $s$ share the estimate by disjointness. Each window costs at most $CE(w_m/w_s)$ times the square root of the mass. As $m-s\ge N_H$ and there are at most $2^{b+1}=H^{o(1)}$ windows, these errors are absorbed.

For each $\zeta$ order the candidate lengths by increasing $w_s$, clipping at $\zeta^+$ and keeping equal or zero ranks. The actual length satisfies
$w_m\lfloor uw_s/w_m\rfloor\le w_s\le y-\zeta<\zeta^+-\zeta .$
Error intervals for distinct $\zeta$ are disjoint. Decompose nested length prefixes into $O(\log(2b))$ rank lengths (fixed by $s$ before directional selection), and the ranges $\zeta<y<\zeta^+$ into $O(Y_{E,F})$ rank lengths. Fix lengths and child positions. A preimage lies in only one such range and each block gives one difference, hence the partial matching of \eqref{pairtable} and the same squared cost as for the first interval. For removed last cells and upper errors fix candidate rank in the chain over all $E\le F$. One window per gap gives disjoint last cells after merging repeats; the upper error stays inside the cell. The single-level cost per rank is $CL$ times mass.

Apply Cauchy--Schwarz with mass weight $F$, using $\#\{\iota\}\lesssim L/(\lambda F)$. In the exterior case the squared bound for these terms is
\begin{equation}\label{edgebound}
 \frac{CL^2}{\lambda}
 \left(\Lambda_0^2\sum_{E\le F\lesssim b}\frac{Y_{E,F}^2}{F^2}
                    +\sum_{F\lesssim b}\frac{B_F}{F^2}\right)\mathcal F_V
 \lesssim L^2\lambda \mathcal F_V .
\end{equation}
All $E,F$ here are dyadic. By \eqref{bf} the second sum is at most $C\lambda\Lambda_0$. In the first put $F=2^j$ and use $1+\log(1+B_F)\lesssim1+\log(2\lambda)+j$; the sum is $O(\Lambda_0)$ since $\Lambda_0+\sum_j(1+j)4^{-j}(1+\log(2\lambda)+j)^2\lesssim\Lambda_0$. Recall $\lambda^2=\Lambda_0^3$. In the interior case, with no $F,\iota$, weight by $E$ to obtain
\[
 CL\left(\Lambda_0^2\sum_{E\lesssim b}Y_E^2/E+b\right)
             \mathcal E_V^{\rm in}\lesssim L^2\lambda \mathcal E_V^{\rm in}.
\]

Put $X_i=2^iX_0$. In the exterior case stop at the first $I$ with $X_I\ge E$; in the interior case stop at the last $I$ with $X_I\le L/2$. In each window separately adjoin to $\mathcal P_{i-1}$ the right endpoints of its heavy cells at $X_i$; write $\sigma_i$ for the predecessor, and set $\sigma_{I+1}(y)=y$. All maps take actual values in $\cD_s$. Thus
\[
 (\sigma_0(y),y]=\bigsqcup_{i=1}^{I+1}J_i(y),\qquad
 J_i(y)=(\sigma_{i-1}(y),\sigma_i(y)].
\]
Use a common translation for the pieces of each $y$. For the sharp interval first insert the common $z_j$-cap identity, then perform the translation and endpoint errors, and insert the depth-$s$ identity only on the smoothed output. The resulting multiplier is $m_{s,J_i(y)}\chi_{s\theta}\chi_{z_j\omega}$, without reversing the angular order.

At a graded increment all level-$s$ cells in $J_i(y)$ are light at level $i-1$; otherwise their right endpoint already belongs to $\mathcal P_{i-1}$. An ungraded window adds no new points and only its final increment can be nonempty. For fixed $M,D,F$ in the exterior case, $C_D$ determines $p_r=\pi_r(\inf C_D)$ and thus $A,\iota$; the value $v_D$ determines the gap. Conversely $G,D$ determine $C_D$ by $G\subset C_D\cap A$. In the interior case $A,D$ determine $C_D$.

Fix entrance $V$, $E$ and (in the exterior case) $F$, taking all $\iota$ together, and fix generation, parity and color. Write $A_D^2$ for window mass. At increment level $i$ and preceding grade $k$ denote its adjoint output by $P_{D,i,k}$. Put $Z_i=X_i$ for $i\le I$, and $Z_{I+1}=E$ for exterior or $L$ for interior, so $Z_i\le4X_{i-1}$. Then
\begin{equation}\label{diag}
 \sum_k\|P_{D,i,k}\|_2^2\lesssim E^2 Z_i A_D^2 .
\end{equation}
For fixed $Q_s,C,G$, first decompose prefixes in the original list of $y$. A block $(a',b']$ produces the difference of the two images under $\sigma_i,\sigma_{i-1}$; the families at each length are disjoint. Delete identical images. If $i\le I$ each remaining gap contains a point newly added by this window. There are at most $e^{CX_i}$ such gaps and each list has at most $e^{CX_i}$ points; in the interior case the count in $3C$ covers all $A$, in the exterior case $C$ determines $p_r,\iota$. For the last increment use \eqref{comb:levels} (exterior) or the polynomial bound (interior). Thus each family has at most $e^{CZ_i}$ disjoint images.

Choose independent dual inputs $f_k$. Insert enlarged depth-$s$ cap cutoffs, with negligible exponential errors, and restrict the dual input to $f_{k,\theta,C}=P_{C^+}\widetilde\chi_{s\theta} f_k$, $C^+$ the quarter-cell enlargement. At fixed rank length, sign and translation parameter the squared dual factor is
\[
 \sum_{k,\theta,C,Q_s}\int\omega_{Q_s}^{-1}
      \sum_{J'\in\mathcal J(Q_s,C,\theta,k)}|P_{J'+w_su}f_{k,\theta,C}|^2
 \lesssim Z_i\sum_{k,\theta,C}\|f_{k,\theta,C}\|_2^2
 \lesssim Z_i\sum_k\|f_k\|_2^2.
\]
Use the one-cap finite variation and reciprocal weights; then overlap of $C^+$ and angular Bessel. On tests first combine by blocks, retaining equal/empty ranks. For $Q_s,C,\theta$ and color there is at most one $\omega$ and one grade. By \eqref{a:weights} the squared test factor is $O(A_D^2)$, without grade multiplicity. Integrating $u$ and summing two signs and $O(E)$ lengths proves \eqref{diag}.

For ungraded windows only the last increment remains. Fix $C,\theta$ and let $Z$ be the union of $M$ containing actual test cubes; these have $n_C(M)\ge1$. Let $Z^+$ be its $2\ell_m$-neighborhood. Write $V$ for the square-variation supremum of polynomially many disjoint translated intervals on the dual band $C^+$ with input $f_{\theta,C}$. Then
\[
 \int\sum_{Q_s\subset Z}\omega_{Q_s}^{-1}V^2
      \lesssim(H^{-180}+H^{-100})L\|f_{\theta,C}\|_2^2.
\]
Outside $Z^+$ use the reciprocal-weight tail. On $Z^+$ the enlarged cap gives a longitude band of width $O(W_a)$, unchanged by any increment. Modulate into this low-frequency band, apply smooth reproduction at scale $W_a$, Minkowski in the vector norm and the supremum. On every arc of length $W_a^{-1}$ the supremum of $V$ is bounded by a constant times the infimum of its one-dimensional maximal function. Apply the ungraded density estimate and the maximal theorem; outside the latitude strip use arbitrary transverse moments on longitude projections and on each endpoint error. Thus the ungraded norm is at most $CH^{-50}E\sqrt L A_D$, absorbed even by the triangle inequality over at most $H$ windows.

Fix $i,k$ and two adjacent groups $U,V$ in time order, with sums $F_{\mathcal U},F_{\mathcal V}$ and masses $A_U^2=\sum_{D\in U}A_D^2$, similarly $A_V$. We prove
\begin{equation}\label{crossfinal}
 |\langle F_{\mathcal U},F_{\mathcal V}\rangle|\lesssim L^{-15}(\|F_{\mathcal U}\|_2+A_U)A_V.
\end{equation}
For the earlier group put $\bar g_{\gamma B}=\Pi_{\gamma B}F_{\mathcal U}$ as in \eqref{st:group}. The extended radial grid and angular resolution give $F_{\mathcal U}=\sum_{\gamma,B}\bar g_{\gamma B}$. Use
$g_{\gamma B}=\1_{\{D_{v_\gamma}\le W_m/8\}}\bar g_{\gamma B}$ and $e_{\gamma B}=g_{\gamma B}-g^0_{\gamma B}$.
Then by angular enlargement
$\sum\|\bar g-g\|_2^2=O_p(N^{-p})\|F_{\mathcal U}\|_2^2$. Discard unrelated pairings for the original $\bar g$ before replacing it by $g$: it is the original cap products that are exponentially small. Restrict $g^0$ further to $|z_{v_\gamma}(x)|\le H^{20}\tau_m$, with negligible latitude-moment error. By \eqref{st:group},
\[
 \sum_{\gamma,B}\|g\|_2^2\lesssim\|F_{\mathcal U}\|_2^2,\qquad
 \sum_{\gamma,B}\|e\|_2^2\lesssim L^{-1000}(\|F_{\mathcal U}\|_2^2+A_U^2).
\]
Fix $\gamma,B$ for the moment. Let $\mathcal A g$ be the supremum of the square sum of at most $K'=H^{O(1)}$ terms $\1_{\mathcal Y_t}m_{t,J'}g$; the intervals $J'$ have endpoints in $\cD_t$, are disjoint at fixed $t$, and across distinct depths are disjoint after enlargement by $w_t/4$ on both ends. We need
\begin{equation}\label{sel}
 \|\mathcal A g\|_2\lesssim \sqrt L(L^{-100}\|g\|_2+\|e\|_2).
\end{equation}
First replace degree by longitude about $v_\gamma$ on its exact deficit cap. The smoothed prefix difference at an endpoint has symbol bounded by $CW_m/W_t$ and supported in an $O(W_t)$ band there. Endpoint bands have bounded overlap, each endpoint used at most twice; summing all endpoints and then $t$ costs $\sum_t2^{t-m}\|g\|_2\lesssim H^{-100}\|g\|_2$. In longitude, fixing the common translation parameter preserves disjointness at each depth and, by the enlarged-interval condition, across depths. This is also true under reflection. Minkowski bounds the unrestricted square sum by circle $V_{K'}^2$, of norm $O(\sqrt L)$ by \eqref{circle}; use this also on $e,g^0$ without imposing their degree deficits.

On each latitude circle, $\operatorname{supp}g^0$ is within distance $a_*=CB_*/W_j$ of $\mathcal X^+$. Enlarge to $2a_*$ and partition into arcs $I$ of length $\sim W_j^{-1}$ meeting it. By \eqref{line} at radius $r\sim B_*/W_j$,
\[
 |I\cap\bigcup_{t\ge j}\mathcal Y_t|
 \lesssim B_*L^{-2000}|I|\qquad (B_*\ll H^{20}).
\]
The longitude band of $g$ has width $O(W_j)$ by the enlarged radial cell and deficit $W_m/8$. Modulate components into a common band and reproduce, using Minkowski before the supremum. Then $\sup_I V_{K'}^2 g\lesssim\inf_I\mathcal M(V_{K'}^2g)$. Integration and \eqref{circle} give squared cost $CB_*L^{-2000}L\|g\|_2^2$; outside the latitude strip use $e$.

For the remaining part take the Whitney arcs $I'$ of the complement of the support of $g^0$, maximal dyadic arcs whose triple dilates miss the support. Arcs meeting the far part have length $d\gtrsim a_*$ and distance at most $Cd$ from $\mathcal X^+$, since $\operatorname{supp}g^0$ lies in its $a_*$ neighborhood. Omit circles on which $g^0$ vanishes. For later $t$ with $H^{10}/W_t\ge d$, use \eqref{line} at radius $Cd$; their union has density $O(L^{-2000})$ on $I'$. Put $B=g^0$ on the latitude circle. The needed pointwise bound away from support is
\[
 \sup_{I'}V_{K'}^2B\lesssim\inf_{I'}\mathcal M(V_{K'}^2B),
 \qquad B|_{3I'}=0 .
\]
For intervals of frequency length at most $d^{-1}$ modulate components into a common band and apply reproduction. For longer disjoint intervals the two endpoint families have spacing $\gtrsim d^{-1}$. Choose a smooth rescaled function supported in $|h|<d/2$, equal to one at zero, with Fourier coefficients $a_l$; then
$\sum_l a_l=1$, $\sum_l|a_l|(1+d|l|)^2\lesssim1$, with arbitrary higher powers as well. Subtract the average of the common frequency translates by $l$; its kernel is supported in $|h|<d/2$ and vanishes on $I'$. Only endpoint differences remain. For each translate, divide the endpoint intervals into $O(1+d|l|)$ disjoint families; reproducing the band of length $|l|$ costs $O(1+d|l|)$ on the arc, by the periodized Schwartz kernel. The extra square root of the family count is summable against $|a_l|$. This proves the bound.

For the other $t$, put $R_t=H^{10}/W_t<d$. At a fixed depth all endpoints have the same fractional part in degree coordinates. Thus the common translation average multiplies the longitude interval kernel by
$\psi_t(h)=\sum_l b_l e^{ilh}$, where $b_l$ is the probability of integer shift $l$. Finite differences of the integrals of the smooth $\varphi$ over consecutive intervals of length $1/W_t$ give
\[
 |\partial^p\psi_t(h)|\lesssim_{p,k}W_t^p(1+W_t|h|)^{-k},\qquad |h|\le\pi .
\]
On $I'$ the kernel can be multiplied by $1-\eta(h/R_t)$ with a smooth cutoff $\eta$, supported in the unit interval and equal to one near zero. Its resulting smooth factor has Fourier coefficient $\ell^1$ norm $O_A(H^{-A})$: use its $L^1$ bound for $|l|\le W_t$ and second derivative $L^1$ bound for $|l|>W_t$. Each mode is a common frequency translation, preserving disjointness. Therefore these windows contribute pointwise at most $C_AH^{1-A}V_{K'}^2g^0$. For the remaining windows, using their union density and the away-from-support estimate,
\[
 \sum_{I'}\int_{I'\cap\bigcup_{t:H^{10}/W_t\ge d}\mathcal Y_t}(V_{K'}^2g^0)^2
 \lesssim L^{-2000}\sum_{I'}|I'|\inf_{I'}|\mathcal M(V_{K'}^2g^0)|^2
 \lesssim L^{-2000}\|V_{K'}^2g^0\|_{L^2(\mathbb T)}^2 .
\]
The area element in the latitude coordinates is exactly $d\phi\,dz_{v_\gamma}$, with $z_{v_\gamma}\in B^{n-1}$. Integrate in $z_{v_\gamma}$ using $\|g^0\|_2\le\|g\|_2+\|e\|_2$ and the unrestricted variation for $e$. The near part and replacement errors give \eqref{sel}.

Fix $(M',t,\theta)$. Decompose the actual intervals $J_i(y)$ into maximal binary endpoint-rank blocks, with dummy positions; fix length and child position ($O(L)$ choices). A nonempty $J'=(l',r']\subset C'$ and its gap occur exactly when
$\sigma_{i-1}(y)\le l',\quad r'\le\sigma_i(y),$
and, for a left/right child, $\sigma_i(y)$ is below the parent's right endpoint or $\sigma_{i-1}(y)$ above its left endpoint, respectively (automatic for dummy positions). Thus its preimage on $Q_t$ is consecutive. Decompose it into blocks of the list of $y$ before directional selection ($O(E)$ lengths). With both lengths and positions fixed, the preimages are disjoint and each $y$ belongs to at most one block: the matching is partial one-to-one.

The lists are fixed by $M',t,\theta$; the color fixes the relevant common cap. Perform both decompositions before selecting by $\gamma,B$. Retain a whole frequency block if $\dist(C',B)\le3w_j$ (the other radial supports are disjoint) and the axes are related; do not further select individual $Q_t$. A fixed $C'$ meets at most boundedly many $B$. Let $b_{M',t,\theta,J'}$ be the sum over $Q_t\subset M'$ of the preimage block tests, independent of $\gamma,B$. The squared test factor satisfies
\[
 \sum_{M',t,\theta,J',\gamma}\int\omega_{M'}
 |\widetilde\chi_{m\gamma}\chi_{t\theta}\chi_{z\omega}b_{M',t,\theta,J'}|^2
 \lesssim A_V^2.
\]
First enlarge the sum to all $\gamma$ and apply \eqref{a:weights}, then separate the $Q_t$ by $\omega_{M'}\lesssim\omega_{Q_t}$ and $\sum_{Q_t\subset M'}\omega_{Q_t}^{-1}\lesssim1$. Apply \eqref{a:weights} twice using weight $\omega_{Q_t}^2$, first summing $\theta$ then $\omega$ because $\ell_z\le \ell_t$. The preimages were merged before selecting axes; each original block is assigned at most once for fixed $\theta$. This order avoids weighting the fine $m$-operator at the smaller cell.

Enumerate related $\theta$ separately for each $(\gamma,t)$, with boundedly many positions. For each position the squared dual factor is
\[
 \lesssim\sum_{\gamma,B,M'}\int\omega_{M'}^{-1}
                       \sum_{t,J'}|m_{t,J'}g_{\gamma B}|^2.
\]
At a fixed $t$ the matched blocks of a length have disjoint interiors. For $t_1<t_2$, any intersection after the two quarter-grid enlargements would put the triple later parent cell inside the fivefold dilate of an earlier light cell; this contradicts the same-$M'$ exclusion following \eqref{line}. Thus the list satisfies \eqref{sel}. Within distance $C_{\rm loc}B_*\ell_m$ of $M'$ insert $\1_{\mathcal Y_t}$; otherwise use the reciprocal weight tail $O(B_*^{-18}L)\sum_{\gamma,B}\|g_{\gamma B}\|_2^2$ after summing over $M\prime$, by the unrestricted circle bound. Apply \eqref{sel} for fixed $\gamma,B$, then sum by \eqref{st:group}. The squared bound is at most
\[
 CL\sum_{\gamma,B}\big(L^{-200}\|g_{\gamma B}\|_2^2+
                           \|e_{\gamma B}\|_2^2\big)
 \lesssim L^{-190}(\|F_{\mathcal U}\|_2^2+A_U^2).
\]
Multiply its square root by $CA_V$ and sum the $O(LE)$ choices to prove \eqref{crossfinal}. In particular all later depths for a fixed $\gamma,B$ occur in one variation supremum; no triangle over later windows is used.

At fixed $k$ bisect the ordered windows. In one generation let $X^2$ be the sum of the child norms squared and $A^2=\sum_D A_D^2$. By \eqref{crossfinal} and Cauchy--Schwarz, the parent sum is at most
$X^2+CL^{-15}(X+A)A\le(X+C'L^{-7}A)^2$.
There are $O(L)$ generations, giving error $CL^{-6}A$ per $k$. The $K_0\lesssim L/X_{i-1}$ grades cost a negligible squared error $O(K_0^2L^{-12}A^2)$. Apply Cauchy--Schwarz in $k$ and \eqref{diag} to obtain
\[
 \left\|\sum_{D,k} P_{D,i,k}\right\|_2^2
       \lesssim LE^2\frac{Z_i}{X_{i-1}}\sum_D A_D^2
       \lesssim LE^2\sum_D A_D^2 .
\]
The ungraded terms have smaller cost. There are $O(\Lambda_0)$ levels $i$, costing a further $C\Lambda_0^2$ in squared norm. In the exterior case weight by $F$ and use the $O(b/E)$ terminal generations from \eqref{comb:levels}. The resulting squared coefficient is bounded by
\[
 CL\Lambda_0^2\sum_E\frac bE\sum_{F\ge E}\frac{E^2}{F}\mathcal F_V
       \lesssim Lb\Lambda_0^3 \mathcal F_V.
\]
The inner sum $\sum_{F\ge E}F^{-1}\lesssim E^{-1}$, and there are $O(\Lambda_0)$ dyadic $E$. The corresponding squared mass factor is at most $\mathcal F_V$, since $\sum_{E,F,d}F\sum_D A_D^2\le\mathcal F_V$, and each nonempty final window has one triple $(E,F,d_D)$. In the interior case weight by $E$, obtaining the same coefficient $CLb\Lambda_0^3$ times $\mathcal E_V^{\rm in}$. As $b\sim L/\lambda$, $\lambda^2=\Lambda_0^3$, both are $O(L^2\lambda)$ times their mass factors.

Combine \eqref{edgebound}, \eqref{comb:result} and \eqref{many:paid}, and sum over entrances. This gives
$\sum_V\|G_V\|_2^2\lesssim L^3\Lambda_0^{3/2}\mathfrak m .$
By \eqref{many:rec} the adjoint norm is bounded by
$CL^2\Lambda_0^{3/4}\mathfrak m^{1/2}$. All estimates use actual test masses and remain valid under restriction to the common retained set. Restoring the deleted tests, charts, orientations and discarded blocks proves the sharp amplitude-block bound. The same amplitude decomposition as in the preceding finite-grid proof proves its strong finite-$K$ form.

To prove \eqref{refinedgrid} uniformly in $j$, for the grid $\mathcal G_j=[N,2N]\cap 2^{J-j}\mathbb Z$, $N=2^J$, take for large $j$
\[
 \begin{gathered}
 b=\lceil11000\log_2(2+j)\rceil,\quad J_0=j-b,\quad H=1+J_0\sim1+j,\\
 W_{J_0}\ge 2^{J-j}(2+j)^{11000}\ge(1+J)^{10000}.
\end{gathered}
\]
The final inequality follows from $((1+J)/(1+j))^{10000}\le
\exp(10000(J-j)/(1+j))\le2^{J-j}$ for large $j$. Split each selected interval into its depth-$J_0$ grid interval and at most two incomplete pieces. In a coarse cell the pieces are disjoint and use at most $2^b$ steps. The elementary square variation estimate costs $O(1+b)$ there; sum squares by frequency orthogonality. The resulting error is $O(L)\|F\|_2$. For the other intervals order the increment moduli $a_k$ decreasingly. If $\delta_r=1/2-1/r$, then
\[
 \left(\sum_{k>K}a_k^r\right)^{1/r}\le K^{-\delta_r}\|a\|_{\ell^2}.
\]
Take $K=\lceil H^{2/\delta_r}\rceil$. The tail costs $CH K^{-\delta_r}\|F\|_2$ by the elementary bound. The first $K$ use the sharp finite-$K$ estimate with polynomial exponent $1+2/\delta_r$. For bounded $j$ the elementary estimate suffices. Hence uniformly in $j\le J$,
\[
 \|V^r(S_RF:R\in\mathcal G_j)\|_2
       \lesssim_r L_1(1+j)^2 L_2(1+j)^{3/4}\|F\|_2,
       \qquad r>2,\quad F=(S_{2N}-S_N)F .
\]

Taking $j=J$ and decomposing intervals crossing dyadic annuli into their two endpieces and the intervening dyadic-radius interval, we obtain \eqref{goal} from \eqref{hd:dyadic} and \eqref{hd:longshort}. Indeed, $L_1(1+J)^4L_2(1+J)^{3/2}$ is comparable to $W_*(k)$ on $(2^J,2^{J+1}]$. First take finite truncations and then monotone limits. Finite variation implies the Cauchy property almost everywhere, and convergence in $L^2$ identifies the limiting function.

For square variation return to the coarse grid with $W_0=N2^{-J_0}$, $H=1+J_0$, $\ell=\log(2H)$, and $\Pi_{(u,v]}=S_v-S_u$. Put $q=2^{\lceil\log_2(2H)\rceil}$. Group the selected intervals by
$q^j\le (b-a)/W_0<q^{j+1},\qquad j\ge0.$
There are at most $1+\log(N/W_0)/\log q\lesssim H/\ell$ groups. For a fixed $j$, partition $(N,2N]$ into blocks $B$ of length $W_0q^{j+1}$, shortening the last block if needed. A selected interval meets at most two blocks, while each block meets at most $q+2$ intervals of this length group: at most one crosses each endpoint and at most $q$ lie inside. With $F_B=\Pi_BF$, the intersection intervals in each block are disjoint. Hence
\[
 \sum_{(a,b]}|\Pi_{(a,b]}F|^2
 \le 2\sum_j\sum_B\big[V_{q+2}^2(S_RF_B:R\in\mathcal G_{J_0})\big]^2.
\]
By \eqref{s5:44} and orthogonality, each fixed $j$ contributes after integration at most
\[
 C\ell^2(\log(2H(q+2)))^3\sum_B\|F_B\|_2^2
 \lesssim\ell^5\|F\|_2^2 .
\]
Take the supremum and sum in $j$ to get
\begin{equation}\label{s9:grid2}
 \|V^2(S_RF:R\in\mathcal G_{J_0})\|_2
 \lesssim H^{1/2}L_1(H)^2\|F\|_2.
\end{equation}
With $J_0=J$, \eqref{hd:longshort} and \eqref{hd:dyadic2} give \eqref{goal2}, since $HL_1(H)^4$ is comparable to $W_2(k)$ on this annulus.

For $2<r\le3$, put
$\Gamma_r=\delta_r^{-3/2}L_1(\delta_r^{-1})^{-3/2}.$
We prove
\begin{equation}\label{quantbound}
 \|\mathcal V_rf\|_2\lesssim\Gamma_r\|f\|_{L_2^5},
 \qquad
 \|\mathcal V_rf\|_{2,\infty}\lesssim\delta_r^{-1}\|f\|_{L_2^5}.
\end{equation}
The weight $L_2^5$ is larger than $W_*$ for large arguments; optimal constants are not claimed.

Let $N=2^J$, $0\le J_0\le J$, $W_0=N2^{-J_0}$, and
\[
 \mathcal G_{J_0}=[N,2N]\cap W_0\mathbb Z,\qquad H=1+J_0,\qquad
 \ell=\log(2H).
\]
Use the degree coordinate, with $\Pi_{(a,b]}=S_b-S_a$. For a dyadic divisor $U$ of $N$ with $W_0\le U\le N$, take $A-N\in U\mathbb Z$ and $[A,A+U]\subset[N,2N]$. For $G=\Pi_{(A,A+U]}G$ set
\[
 \mathcal G=[A,A+U]\cap W_0\mathbb Z,\qquad
 h_0=1+\log_2(U/W_0).
\]
For every $K\ge1$,
\begin{equation}\label{s9:45}
 \|V_K^2(S_RG:R\in\mathcal G)\|_2
 \lesssim L_1(h_0)(\log(2HK))^{3/2}\|G\|_2.
\end{equation}
Repeat \eqref{s5:38} on $[0,U]$ with $P(u)=\Pi_{(A,A+u]}$. Now
\[
 w_s=U2^{-s},\quad \ell_s=(Nw_s)^{-1/2},\quad
 1+\log(N/w_s)\lesssim H,\quad h_0\le H.
\]
The grids are aligned since $A-N$ is a multiple of $U$. The marking, tube maximal and two-set estimates use the same $H$. At each depth Theorem~\ref{thin} bounds the squared discarded cost by $CH^{-2}\|G\|_2^2$; summing over $h_0$ depths gives $O(\|G\|_2)$. Lists are unchanged and only the tree height is reduced to $O(L_1(h_0))$. Thus the good-set and comparable-amplitude bounds have this height instead of $O(L_1(H))$. Telescope the smoothed prefixes starting at width $U$, subtracting the common initial step from both endpoints (it cancels). The initial differences have width $O(U)$ and the same scaled derivatives. Apply \eqref{s5:43} and amplitude grouping as in \eqref{s5:44} to obtain \eqref{s9:45}. The spectral scale remains $N$ even for $U\ll N$.

We need one estimate for restricted tests. Let $K=2^s$, $s\ge0$, and select at each point at most $K$ disjoint intervals on $\mathcal G_{J_0}$. Write $T$ for the resulting vector of increments. Suppose the tests have an envelope $b$ supported on $E$, satisfying $|h_i(x)|\le2^{-s/2}b(x)$. On the good set $E'$ obtained at marking threshold $C_0KH^{D_b}$,
\begin{equation}\label{s9:46}
 \|T^*(\1_{E'}h)\|_2
 \lesssim\ell^2(s+\ell)^{1/2}\|\1_{E'}b\|_2.
\end{equation}
The estimate holds with $E'$ replaced by any measurable subset. If $b_0\le b(x)\le H^D b_0$ on $E$, where $b_0>0$, $D>0$, the restriction to $E'$ can be removed from both sides with constant depending on $D$.

Use threshold $C_0KH^{D_b+2D}$, taking $D=0$ for the good-set estimate alone. First restrict the tests and envelope to the good set. At one generation of the depth tree, apply the list decomposition from Proposition~\ref{list} to the trimmed and rounded intervals of \eqref{s5:39}. Each list has $O_D(KH^{C_D})$ endpoints and at rank depth $t$ at most $2^t$ nonempty blocks. Denote the grouped tests by $h_{V,Q,I}$, where $V$ is the node and $Q$ its spatial cube. For either family,
\[
 \sum_{V,Q,I}\|h_{V,Q,I}\|_2^2
 \lesssim\min\{1,H2^{t-s}\}\|b\|_2^2 .
\]
The first term uses disjointness of the tests across nodes, at most two copies after the initial splitting and at most two rank blocks per increment per depth. For the second, there are at most $H$ nodes; at each point and node only one spatial cube is relevant, and each nonempty block carries at most one test of modulus $2^{-s/2}b$. The same holds for leaves. By the single-rank estimate in Proposition~\ref{list}, Minkowski and \eqref{circle}, the output norms of a generation in $\ell^2$ sum over rank depths to at most
\[
 C_D\|b\|_2\sum_{0\le t\le s+C_D\ell}(1+t)^{1/2}
          \min\{1,H2^{t-s}\}^{1/2}
 \lesssim_D\ell(s+\ell)^{1/2}\|b\|_2.
\]
Below $s-\lceil\log_2H\rceil$ the sum decays geometrically; the other terms number $O_D(\ell)$.

In the cross terms use $B=B_0+G+e$ from \eqref{s5:40}. Estimate $\langle A,B_0\rangle$ and $\langle A',G\rangle$ separately, using $\|G\|_2\le\|B\|_2+\|B_0\|_2+\|e\|_2$. The pairing of $A-A'$ with $G$ and the endpoint errors retain the estimates leading to \eqref{s5:41}. Write $L_*=C_D\ell(s+\ell)^{1/2}$ and $X_j$ for the square-sum root of the output norms at generation $j$. By Cauchy--Schwarz on nodes,
\[
 X_j^2\le X_{j+1}^2+CL_*X_{j+1}\|b\|_2+CL_*^2\|b\|_2^2,
 \qquad X_{\rm leaf}\le L_*\|b\|_2.
\]
Iterate over $O(\ell)$ levels to obtain \eqref{s9:46} for retained intervals. The discarded blocks have adjoint norm $O(1)$. For comparable envelopes the deleted set has measure $O(H^{-4-2D}|E|)$; the omitted test norm is $O(H^{-2}\|b\|_2)$ relative to the original envelope. Restore these tests by the elementary $CH$ operator bound.

For $r>2$, let $p=r/(r-1)$. Thus $\delta_r=1/p-1/2$. Order the tests pointwise by modulus, with $|h_{(i)}|$ the $i$th largest, padded by zeros. The group $2^s\le i<2^{s+1}$ has envelope $b_s=2^{s/2}|h_{(2^s)}|$. We will use
\begin{equation}\label{s9:47}
 \sum_{s\ge0}2^{2\delta_r s}b_s^2
 \le\left(\sum_{s\ge0}2^s|h_{(2^s)}|^p\right)^{2/p}
 \lesssim |h|_{\ell^p}^2 .
\end{equation}
Here $p<2$; for $s\ge1$ each summand in the parentheses is at most twice the sum of $p$th powers in the previous rank group.

For the strong estimate split the increments themselves into larger rank groups. Let $k_j=2^{2^j\lceil\ell\rceil}$, $j\ge0$, and for any disjoint interval family let $d_i^*$ be the decreasing rearrangement of its increments. Write $V^r$ and $V_K^2$ for the corresponding grid variation. For $k_{j-1}<i\le k_j$, the bound $d_i^*\le k_{j-1}^{-1/2}V_{k_j}^2$ gives by interpolation,
\[
 \left(\sum_{k_{j-1}<i\le k_j}(d_i^*)^r\right)^{1/r}
 \le k_{j-1}^{-\delta_r}V_{k_j}^2.
\]
The first $k_0$ terms cost at most $V_{k_0}^2$. Taking the supremum and using \eqref{s5:44} on $F=\Pi_{(N,2N]}F$ gives
\begin{equation}\label{s9:rank}
 \begin{aligned}
 \|V^r(S_RF:R\in\mathcal G_{J_0})\|_2
 &\lesssim\ell^{5/2}
 \left(1+\sum_{j\ge1}2^{3j/2}e^{-c\delta_r\ell2^{j-1}}\right)\|F\|_2\\
 &\lesssim(\ell^{5/2}+\delta_r^{-3/2}\ell)\|F\|_2.
 \end{aligned}
\end{equation}
Split at $\delta_r\ell 2^{j-1}=1$ to sum the geometric growth and exponential decay separately. The same argument using \eqref{s9:45} yields
\begin{equation}\label{s9:48}
 \|V^r(S_RG:R\in\mathcal G)\|_2
 \lesssim L_1(h_0)(\ell^{3/2}+\delta_r^{-3/2})\|G\|_2.
\end{equation}

Combining \eqref{s9:rank} with \eqref{s9:grid2},
\[
 \|V^r(S_RF:R\in\mathcal G_{J_0})\|_2
 \lesssim \Gamma_r L_1(H)^{5/2}\|F\|_2.
\]
If $H\le\delta_r^{-2}$, use $H^{1/2}\le\delta_r^{-1}\lesssim\Gamma_r$ in the square estimate. Otherwise $\ell\gtrsim L_1(\delta_r^{-1})$, and the bound follows from \eqref{s9:rank}. Now take $J_0=J$; \eqref{hd:longshort} and \eqref{hd:dyadic} give the first estimate in \eqref{quantbound}.

To extend the grid estimates to increasing integer radii in $[N,2N]$ spaced at least $W_0$ apart, round each radius down to the grid. The discrepancy projections have disjoint degree supports, so the squared norms of their sum in $\ell^2$ total at most $\|F\|_2^2$. For $r\ge2$ the variation of the error sequence is at most twice its square function. If each half-open grid cell contains at most $m$ radii, their overlap is at most $m$ and the additional error is at most $C\sqrt m\|F\|_2$.

For the short-window estimates take $J_0=J$, $H=1+J$, $F=\Pi_{(N,2N]}F$. Let the interval $\mathcal I$ of radii have length at most an integer $L\ge2$, put $A=L_1(L)$, and define
\[
 m(A,\ell)=\min\{A,\ell L_1(A)\sqrt{A+\ell}\},\qquad
 M(A,\ell)=\min\{A,\ell^{3/2}L_1(A)\}.
\]
For $r>2$,
\begin{equation*}
 \begin{aligned}
 \|V^2(S_RF:R\in\mathcal I)\|_2&\lesssim m(A,\ell)\|F\|_2,\\
 \|V_1^2(S_RF:R\in\mathcal I)\|_2+
 \|V^r(S_RF:R\in\mathcal I)\|_2&\lesssim_r M(A,\ell)\|F\|_2.
 \end{aligned}
\end{equation*}
Clip the radii to $[N,2N]$ and round down to integers. There are at most $L+1$ distinct endpoints, so the elementary bound is $CA\|F\|_2$. Take $U$ the least power of two at least $\min(L,N)$. The window meets at most two aligned blocks of width $U$ in $(N,2N]$. Split at their common boundary and restrict $F$ to the corresponding bands.

In each block set $q=2^{\lceil\log_2(2H)\rceil}$. Group interval lengths as in \eqref{s9:grid2}, into $O(1+A/\ell)$ groups. For lengths in $[q^j,q^{j+1})$ use subblocks of width $\min(q^{j+1},U)$. Each increment meets at most two such subblocks, each subblock at most $q+2$ disjoint increments. The subblocks are aligned and their relative grid depths are $O(A)$. Apply \eqref{s9:45} and orthogonality: the squared bound for one group is $C\ell^3L_1(A)^2\|F\|_2^2$. Multiply by $O(1+A/\ell)$ to prove the first line. For the second use \eqref{s9:45} with $K=1$ and \eqref{s9:48} on the two initial blocks.

Finally prove the weak estimate in \eqref{quantbound}. In the splitting of \eqref{hd:longshort}, retain the $\ell^r$ norm of the short increments. For a finite harmonic sum put $p=r/(r-1)$ and, for $\lambda>0$, set
$E=\left\{x:\Big(\sum_J U_{J,r}(x)^r\Big)^{1/r}>\lambda\right\}.$
At every point of $E$ choose maximizing interval families and a dual vector $h_{J,i}$ so that $\sum_{J,i}|h_{J,i}|^p=1$ and its pairing equals the short variation. The endpoint sets are finite and the norming vector can be chosen measurably. Extend the tests by zero outside $E$. Group their ranks in each annulus as above, with envelopes $b_{Js}$.

There are at most $2^J$ nonempty increments in annulus $J$, hence at most $H=1+J$ ranks and at most $H$ marking nodes in each rank group. For $K=2^s$, the integrated marking count at a node is at most $CKH^{D_b-8}|E|$. With threshold $C_0KH^{D_b}$, taking the union of omitted sets over all annuli, rank groups and nodes costs at most
$CC_0^{-1}|E|\sum_{J\ge1}(1+J)^{-5}.$
For the initial bounded grids no exceptional set is needed. Fix $C_0$ so that the common retained set $E'$ has measure at least $|E|/2$. Use \eqref{s9:46} there for every group. Cauchy--Schwarz first over $s$, then over $J$, with $\ell_J=\log(2+2J)$, gives
\[
 \begin{aligned}
 \lambda|E'|
 &\lesssim\sum_J\|F_J\|_2\ell_J^2
 \left(\sum_s 2^{-2\delta_r s}(s+\ell_J)\right)^{1/2}
 \left(\sum_s2^{2\delta_r s}\|\1_{E'}b_{Js}\|_2^2\right)^{1/2}\\
 &\lesssim\delta_r^{-1}
 \left(\sum_J\ell_J^5\|F_J\|_2^2\right)^{1/2}|E'|^{1/2}.
 \end{aligned}
\]
The first sum in parentheses is $O(\delta_r^{-2}\ell_J)$, and \eqref{s9:47} with $p<2$ gives $\sum_{J,s}2^{2\delta_r s}b_{Js}^2\lesssim\1_E$. Thus all short increments are covered by one weak bound. The long increments cost at most $O(\delta_r^{-1/2})$ by \eqref{hd:dyadic}. Apply the weak quasi-triangle inequality in \eqref{hd:longshort}, then monotone convergence of the finite truncations, proving the second estimate in \eqref{quantbound}.

\section{Joint spectra and sharpness}\label{uncond}
Use $d\mu=d\sigma/\sigma(\mathbb S^n)$, first with finite sums and radii.

\begin{proof}[Proof of Theorem~\ref{hd:orbit}]
On the annulus compare $S_aF_J$ with
\[
 C_a F_J=\sum_{N<k\le2N}\sum_{g_J(|m|)\le a}f_{k,m},
 \qquad a=N,N+1,\ldots,2N.
\]
Along a circle orbit these are symmetric Fourier prefixes, possibly repeated or empty. Split each symmetric increment into two intervals, counting the zero frequency only once. The circle estimate \eqref{circle} costs $C\sqrt{\log(2K)}$ for $V_K^2$. It also gives the $r$-variation norm bound $C\delta_r^{-1/2}$, $r>2$. In fact, let $K_i=2^{2^i}$, and write $b_a^*$ for the decreasing rearrangement of a family of disjoint increments. Then
\[
 \left(\sum_{K_{i-1}<a\le K_i}(b_a^*)^r\right)^{1/r}
 \le K_{i-1}^{-\delta_r} V_{K_i}^2\quad(i\ge1).
\]
Use $b_a^*\le K_{i-1}^{-1/2}V_{K_i}^2$. Bound the first two increments and split $\sum_{i\ge1}e^{-c\delta_r2^{i-1}}2^{i/2}$ at $2^i=\delta_r^{-1}$, obtaining $O(\delta_r^{-1/2})$. This is the quantitative $L^2$ variation Carleson estimate (see \cite{Oberlin,CFL}). For $r=2$, the sequence $C_a$ has only $N$ steps regardless of the orbital frequencies, so take $K=N$. Applying these estimates to $F_J(R_{J,t}x)$ and integrating in $x$ gives
\[
 \|V^r(C_aF_J:N\le a\le2N)\|_2\lesssim
 \begin{cases}
 \delta_r^{-1/2}\|F_J\|_2,&r>2,\\
 L_1(N)^{1/2}\|F_J\|_2,&r=2.
 \end{cases}
\]

The multiplier of $f_{k,m}$ in $S_aF_J-C_aF_J$ is
$\1_{\{k\le a\}}-\1_{\{g_J(|m|)\le a\}}$, constant with sign on a half-open integer interval of length $D_{k,m}$ and zero elsewhere. Intersect it with $[N,2N+1)$ and split into maximal dyadic intervals $I$, at most two of each length $2^s$. Let $H_I$ be the sum of signed components assigned to $I$. At a fixed length the difference is a step function of $a$, and
\[
 \begin{aligned}
 V^2\Big(\sum_{|I|=2^s}\1_I(a)H_I:a\Big)
 &\le2\Big(\sum_{|I|=2^s}|H_I|^2\Big)^{1/2},\\
 \sum_{|I|=2^s}\|H_I\|_2^2
 &\le2\!\!\sum_{\substack{N<k\le2N,\ m\in\mathbb Z\\ D_{k,m}\ge2^s}}\|f_{k,m}\|_2^2.
 \end{aligned}
\]
Each constant block supplies endpoints to at most two nonzero increments, and the second inequality follows from joint orthogonality. Sum over $s$, obtaining $CB_J$ for the norm of the difference variation. Use \eqref{hd:longshort}, \eqref{hd:dyadic} and \eqref{hd:dyadic2}. For \eqref{hd:dist} apply Cauchy--Schwarz to $B_J$ with the summable weights $[(1+s)L_1(s)^{1+\varepsilon}]^{-1}$; for each nonzero component,
\[
 \sum_{2^s\le D_{k,m}}(1+s)L_1(s)^{1+\varepsilon}
 \lesssim L_1(D_{k,m})^2 L_2(D_{k,m})^{1+\varepsilon}.
\]
The bound \eqref{hd:block} follows by counting the nonzero scales.
\end{proof}

Thus for fixed $r>2$, if $D_{k,m}\le M_J$ on the nonzero joint components and
$\log(2+M_J)\lesssim L_2(2^J)^2L_3(2^J)^{3/4},$
then $W_*$ suffices. If the $M_J$ are uniformly bounded, no weight is required. For $r=2$, the squared weight $L_1$ is sufficient when $\log(2+M_J)\lesssim L_1(2^J)^{1/2}$. Almost everywhere convergence follows from finite variation and the $L^2$ limit.

For rotation in the first two coordinates,
\[
 \dim\{f\in\mathcal H_k:Jf=mf\}
 =\binom{k-|m|+n-2}{n-2},\qquad |m|\le k .
\]
Indeed, the fixed-frequency polynomials are generated by $(x_1\pm ix_2)^{|m|}$ times powers of $x_1^2+x_2^2$ and monomials in the other $n-1$ variables. Harmonic decomposition subtracts the degree-$(k-2)$ space, leaving monomials of degree $k-|m|$ in $n-1$ variables. Thus $g_J(a)=2a$, $M_J=1$ yields dimension $\gtrsim_n k^{n-2}$ per positive degree. On $\mathbb S^{2b-1}\subset\mathbb C^b$, the common rotation $z\mapsto e^{it}z$ and $g_J(a)=a$, $M_J=0$ include all homogeneous holomorphic and antiholomorphic polynomials. Estimates \eqref{hd:dyadic}--\eqref{hd:RM} require no joint restriction.

\begin{proof}[Proof of Theorem~\ref{hd:below}]
For any finite orthonormal family $(\phi_k)$,
\begin{equation}\label{hd:ortho}
 \left\|V^r\left(\sum_{k\le R}a_k\phi_k:R\ge-1\right)\right\|_2
 \lesssim_r\|a\|_{\ell^r},\qquad 1\le r<2.
\end{equation}
For $r=1$ use the triangle inequality. For $1<r<2$, fix any measurable choice of disjoint intervals and linearize:
$Ta(x)=\left(\sum_{k\in I_i(x)}a_k\phi_k(x)\right)_i .$
If $a$ has at most $M$ nonzero components, compress their indices in order and pad with zeros to a power of two. Each increment uses at most two blocks at a dyadic depth $d$, where there are at most $2^d$ blocks. Thus for $1\le p<2$,
\[
 \|Ta\|_{L^2(\ell^p)}\lesssim
 \sum_{d=0}^{\lceil\log_2 M\rceil}2^{d(1/p-1/2)}\|a\|_{\ell^2}
 \lesssim_p M^{1/p}\|a\|_{\ell^\infty}.
\]
Apply this to the components with $2^j\le|a_k|<2^{j+1}$ and sum. The distribution formula
\[
 \sum_j 2^j\#\{k:|a_k|\ge2^j\}^{1/p}\lesssim_p\|a\|_{\ell^{p,1}}
\]
gives $\|Ta\|_{L^2(\ell^p)}\lesssim_p\|a\|_{\ell^{p,1}}$. Choose $1\le p_0<r<p_1<2$ and $\theta$ with $1/r=(1-\theta)/p_0+\theta/p_1$. By real interpolation \cite[Theorem 5.3.1]{BL},
$(\ell^{p_0,1},\ell^{p_1,1})_{\theta,r}=\ell^r$. For $Y_i=L^2(\ell^{p_i})$, every decomposition $G=G_0+G_1$ satisfies
\[
 \|K(t,G(\cdot);\ell^{p_0},\ell^{p_1})\|_2
 \le\|G_0\|_{Y_0}+t\|G_1\|_{Y_1}.
\]
Take the infimum and use Minkowski in $L^{2/r}$:
\[
 \left\|\left(\int_0^\infty
 [t^{-\theta}K(t,G(\cdot);\ell^{p_0},\ell^{p_1})]^r\frac{dt}{t}
 \right)^{1/r}\right\|_2
 \le\|G\|_{(Y_0,Y_1)_{\theta,r}} .
\]
As $(\ell^{p_0},\ell^{p_1})_{\theta,r}=\ell^r$, interpolate $T$ into $L^2(\ell^r)$ uniformly. A measurable maximizing family exists for finite sums, proving \eqref{hd:ortho}.

Take $a_k=\|P_kf\|_2$, $\phi_k=P_kf/a_k$ for the nonzero terms. H\"older gives
\[
 \|a\|_{\ell^r}\le
 \Big(\sum_k w(k)|a_k|^2\Big)^{1/2}
 \Big(\sum_k w(k)^{-r/(2-r)}\Big)^{(2-r)/(2r)}.
\]
This proves sufficiency.

For necessity let $(Y_{k,j})_{1\le j\le d_k}$ be a real orthonormal basis in $L^2(d\mu)$ of the degree-$k$ harmonics, and use independent real standard Gaussian variables $\gamma_{k,j}$ to define
$Z_k=d_k^{-1/2}\sum_{j=1}^{d_k}\gamma_{k,j}Y_{k,j}.$
The addition formula $\sum_jY_{k,j}(x)^2=d_k$ follows from rotation invariance and integration. At each $x$ the $Z_k(x)$ are independent standard Gaussians and $\mathbb E\|Z_k\|_2^2=1$. For a finite nonzero sequence $c$ set $f=\sum_k c_k Z_k$. The random variable $Y=\sum_k|c_kZ_k(x)|^r$ satisfies
\[
 \mathbb E Y=c_r\|c\|_{\ell^r}^r,\qquad
 \mathbb E Y^2\le C_r\|c\|_{\ell^r}^{2r}.
\]
Consequently $\mathbb P\{Y>\mathbb E Y/2\}\gtrsim_r1$ by Cauchy--Schwarz. Consecutive increments give $\mathcal V_r f\ge Y^{1/r}$. Apply the weak bound at threshold $(c_r/2)^{1/r}\|c\|_{\ell^r}$; square and take expectations. Fubini gives
$\|c\|_{\ell^r}^2\lesssim\sum_k w(k)|c_k|^2 .$
Choose $c_k=w(k)^{-1/(2-r)}$ on any finite set and zero outside. The finite sums of $w(k)^{-r/(2-r)}$ are uniformly bounded, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hd:obstruction}]
Choose $k_i\in(R_{i-1},R_i]$ and let $f=M^{-1/2}\sum_{i=1}^M Z_{k_i}$. For fixed $x$, the increments multiplied by $\sqrt M$ are independent standard Gaussians $X_i$. For large $M$, put $a=\lfloor\log_2 M\rfloor$ and consider the first $2^a$ indices. Mark a dyadic block $I$ if
$|I|^{-1/2}\left|\sum_{i\in I}X_i\right|\ge u=\tfrac12\sqrt{\log a}.$
Given all variables of a child block, the normalized sum on its parent has law $(b+Z)/\sqrt2$, where $b$ is fixed and $Z$ standard Gaussian. The conditional chance of a mark is at least
$p=\mathbb P\{|Z|\ge\sqrt2u\}\gtrsim(1+u)^{-1}e^{-u^2}.$
For a symmetric interval the Gaussian probability is largest at zero translation, and the last bound follows by integrating on $[\sqrt2u,\sqrt2u+(1+u)^{-1}]$. Along the ancestor chain of each index the chance of never being covered is at most $(1-p)^a=o(1)$. The expected uncovered proportion is $o(1)$, so with probability at least $3/4$ maximal marked blocks cover half the indices. These disjoint increments contribute at least $2^{a-1}u^2/M\gtrsim L_2(M)$ in squared variation. Take a slightly smaller threshold in the weak norm, then expectations; $\mathbb E\|f\|_2^2=1$. This proves the first bound, with bounded $M$ handled by one increment.

For the stronger bound write $h=n-1$, $y=(x_3,\ldots,x_{n+1})$ and $x_1+ix_2=(1-|y|^2)^{1/2}e^{i\phi}$. The area element is a constant multiple of $dy\,d\phi$: the determinant of the transverse metric is $(1-|y|^2)^{-1}$, while the angular metric coefficient is $1-|y|^2$. Let $c_k$ normalize the degree-$k$ powers. Then
\[
 c_k^{-2}\sim_n\int_{|y|<1}(1-|y|^2)^k\,dy\sim_n k^{-h/2}
 \qquad(k\ge1).
\]
For large $N$ let $M=\lfloor\sqrt N\rfloor$, partition $N+1,\ldots,N+M^2$ into $M$ blocks $I_j$ of length $M$, and take
\[
 G(x)=\frac1M\sum_{j=1}^M\sum_{k\in I_j}c_k
             (1-|y|^2)^{k/2}e^{ik(\phi-\theta_j)}.
\]
Orthogonality gives $\|G\|_2=1$. When $|y|\le cN^{-1/2}$ the coefficients before the factor $1/M$ have modulus comparable to $N^{h/4}$. Choose independent uniform phases $\theta_j$. For fixed $\phi$, and $d=2^\nu C/M$ with $\nu\ge0$, $2d\le1/8$, let $A_d$ count the $j$ for which $d\le\dist_{\mathbb T}(\phi,\theta_j)<2d$. The mean is $Md/\pi$, and the variance at most this mean. Chebyshev's inequality bounds the chance that $A_d<Md/(2\pi)$ by $O((Md)^{-1})$. Summing over $d$ costs $O(C^{-1})$. For large fixed $C$, Fubini gives deterministic phases for which $A_d\gtrsim Md$ simultaneously on a common set of angles of measure at least $\pi$.

For these angles, divide each $I_j$ into complete subblocks of length $\lfloor1/(4d)\rfloor$: there are $\gtrsim Md$, each with phase spread $\le1/2$ and increment $\gtrsim_n N^{h/4}/(Md)$. Thus each $d$ contributes squared sum $\gtrsim_n N^{h/2}$ from $\gtrsim Md$ blocks. Sum over $\gtrsim\log M$ disjoint distance scales on a set of area $\gtrsim_n N^{-h/2}$. For bounded $N$ use one harmonic. In particular a positive weight comparable on each dyadic annulus must satisfy $w(k)\gtrsim L_1(k)$ for large $k$ if its square variation has the weak estimate. This proves sharpness of the weight $L_1$ in Theorem~\ref{hd:orbit} on the single-plane orbit subspace $m=k$.

There are at most $M^2$ selected increments; their $\ell^r$ norm is at least $M^{-2\delta_r}$ times their $\ell^2$ norm. For $2<r\le3$, choose $N=\lceil\exp(C'/(r-2))\rceil$ with fixed large $C'$. Then $M^{-2\delta_r}\gtrsim1$. Divide the resulting weak norm lower bound by the input norm, at most $C_\gamma L_2(N)^{\gamma/2}$, to get \eqref{hd:cost}. When $\gamma=0$, the lower bound agrees with the dependence on $r$ in Theorem~\ref{hd:orbit} at zero discrepancy.
\end{proof}

\appendix
\section{Euclidean estimates}\label{euclid}
The differential inequality alone does not yield the reverse square-function estimate. For Proposition~\ref{euclidean}, we use the scalar energies of \cite[Sections 2, 4 and Proposition 5.1]{Wave} at a fixed auxiliary radius and compare different signs, following \cite{Temur}.
Throughout this appendix let $d=n-1$, $p=2n/d$, $\epsilon=R^{-1}$ and $D_R=\log(2R)$, where $R$ is large. On $\T_{100}^n=\R^n/(100\Z^n)$ we use Lebesgue measure and the lattice $(2\pi/100)\Z^n$. Write $U(T)=e^{-iT|D|}$. Let $f$ be a trigonometric polynomial with $L^2$ norm one and frequency support in a fixed annulus $c_1 R\le|\xi|\le c_2 R$, $0<c_1<c_2$. In an adapted orthonormal frame write $\xi=(\xi',\xi_b)$ and put
$\kappa_\xi=(\xi_b+|\xi|)/\sqrt2,\qquad v_\xi=\xi'/\kappa_\xi .$
Restrict to a small chart $|v_\xi|\le\gamma$, $\kappa_\xi>0$. Then $\kappa_\xi$ is comparable to $R$ and the slope gives a bi-Lipschitz coordinate on directions. The frequency lattice is fixed when the frame changes.
By \cite[Proposition 5.1]{Wave}, there are constants $\gamma>0$ and $K\ge1$ depending only on the annulus and $n$. Put $a=K\epsilon$, $b=2a$, $\tau\in\R^2$ and $s=|\tau|$. For $R>4K$, the smooth nonnegative energy $F_f(T,\tau)$ constructed there satisfies
\begin{align}
 F_f(0,\tau)&\le C a^2\|f\|_p^p &&(s=2b),\label{e:top}\\
 F_f(T,\tau)&\ge c a^2\|U(T)f\|_p^p &&(s=b),\label{e:bottom}\\
 (\partial_T^2+\Delta_\tau)F_f&\le V(s) F_f,\qquad V(s)=Cs^{-2}e^{-csR}
 &&(b\le s\le3).\label{e:super}
\end{align}
The last two inequalities hold for all real $T$. Here $\epsilon$ corresponds to the parameter $h$ in \cite{Wave}. In the radial argument below we may take $R>8K$; bounded $R$ will be treated separately.
\noindent For fixed $(T,\tau)$ with $s=1$, all normalized polynomials in the chart have the same domain $\Omega$, volume element $d\zeta$ and auxiliary coordinates. By \cite[Proposition 2.2, Lemma 4.1 and (4.5)]{Wave}, the density is
\begin{equation*}
 \mu_f=\vartheta(Q)\big(J_\epsilon*_X|\mathcal A_f|^2\big)+\nu,
 \qquad 0\le\vartheta\le1,\qquad \nu\gtrsim R^{-50n+2}.
\end{equation*}
Here $J_\epsilon$ is a probability kernel in the real spatial variable $X$ and $\nu$ is independent of $f$. In that notation, $\nu=\epsilon^{50n}\det\mathsf H_{\rm fib}(r)$, where $r$ is the defining function of the fiber. By (4.4) there, the determinant of its spatial Hessian is comparable to $a^{-2}s^{-2d}$. The amplitude $\mathcal A_f$ is the time component of the column in (2.14), real-linear in $f$ with values in a fixed Euclidean space. If $f(X)=\sum_\xi c_\xi e^{iX\cdot\xi}$, its individual summands satisfy
\begin{equation}\label{e:gauss}
 |\mathcal A_{f,\xi}|\le C |c_\xi|R^{d/2}
       \exp(-cR|\operatorname{Re}W-v_\xi|^2).
\end{equation}
Indeed, the factor in (2.14) is $(\kappa_\xi/y)^{d/2}\exp(-\kappa_\xi y|W-v_\xi|^2/2)$, where $W$ is the common complex slope variable and $y=|Y|$ is comparable to one on this fiber. The time component of the polarization is bounded and the embedding of the Fourier phase is isometric.
\noindent Let $\lambda=\epsilon^{-30n}$ and denote by $B$ the fixed positive semidefinite rank-one spatial background $B_{\rm fib}$ in \cite[Section 4.2]{Wave}. Write $D_v=B+\mathsf H_{\rm fib}(v)$ for the quaternionic Hessian on the fiber with background term. The determinant is the Moore determinant of order $n$. With the cost chosen nonnegative for $v\le0$, \cite[(4.8), (4.11), Section 4.4 and Lemma 4.3]{Wave} gives
\begin{equation}\label{e:max}
 \begin{aligned}
 F_f(T,\tau)&=\max_v\left\{\int_\Omega(-v)\mu_f\,d\zeta-\mathcal E(v)\right\},\\
 \mathcal E(v)&=\lambda^{-1}\int_\Omega(-v)\int_0^1\det D_{tv}\,dt\,d\zeta .
 \end{aligned}
\end{equation}
The admissible class consists of smooth real functions $v$ with zero boundary values and $D_v>0$. The maximizer $u$ satisfies $\det D_u=\lambda\mu_f$ and $u\le0$. The class is independent of $f$. We use only these scalar variational problems and do not need a Dirichlet theorem for a new density.

\medskip
We retain the intermediate radius in the radial argument of \cite[Section 6]{Wave} and \cite[Lemma 11]{Temur}. For any smooth nonnegative $F$ satisfying \eqref{e:super}, put
\[
 H(T,s)=\frac1{2\pi}\int_0^{2\pi}F(T,se^{i\phi})\,d\phi,\qquad
 M(s)=\int_0^3\sin(\pi T/3) H(T,s)\,dT .
\]
\begin{lem}\label{e:radial}
The following estimates hold uniformly in $R$:
\begin{equation}\label{e:two}
 \int_1^2 H(T,b)\,dT\lesssim D_R M(1),\qquad
 M(1)\lesssim D_R H(0,2b).
\end{equation}
\end{lem}
\begin{proof}
First consider $\phi''+s^{-1}\phi'=(V+\beta^2)\phi$ on $[b,S]$, where $S=1$ or $3$ and $\beta=\pi/3$ or $\pi/2$. With $x=\log(s/b)$ and $A=\log(S/b)$, the equation becomes $w''=P(x)w$, where
\[
 0\le P(x)=s^2(V(s)+\beta^2)\lesssim e^{-c' e^x}+e^{-2(A-x)},\qquad
 \int_0^A \min(x,A-x)P(x)\,dx\lesssim1.
\]
The solution with $w(0)=0$ and $w'(0)=1$ satisfies
$\frac{w(x)}x=1+\int_0^x \frac{t(x-t)}x P(t)\frac{w(t)}t\,dt .$
The kernel factor is $\le\min(t,A-t)$. Positivity and Gronwall give $1\le w(x)/x\le C$. By reflection the solutions with boundary values $(0,1)$ and $(1,0)$ are comparable to $x/A$ and $(A-x)/A$. On $[1,3]$ the coefficients are bounded.
Circular averaging commutes with the Laplacian. Integrating the term $H_{TT}$ twice by parts against the sine factor gives the boundary term $(\pi/3)(H(0,s)+H(3,s))\ge0$. Hence
$M''+s^{-1}M'\le (V+\pi^2/9)M .$
Compare on $[b,3]$ with the solution of the equality having boundary values $M(b),0$. At $s=1$ this gives a lower bound $cM(b)/D_R$. The sine is bounded below on $[1,2]$, which proves the first inequality. Comparison on $[1,3]$ in turn gives $M(s)\gtrsim M(1)$ for $1\le s\le5/4$.
Regard $H(T,|\tau|)$ as a function of three real variables. On $-2<T<4$, $3/4<|\tau|<3/2$ we have $\Delta H\le C H$ with fixed $C$. Its integral on $[0,3]\times\{1\le|\tau|\le5/4\}$ is at least $cM(1)$. Consequently
$\inf_{|T|\le1} H(T,1)\gtrsim M(1).$
Indeed, $H(T,|\tau|)\cos(\sqrt{C+1}\,v)$ is nonnegative and superharmonic for small $|v|$. The mean inequality (integral on a small ball bounded by a constant times its infimum using a larger ball) along a finite chain of overlapping balls gives the lower bound.
Finally compare $H$ from below on $[-1,1]\times[b,1]$ with $cM(1)\cos(\pi T/2)\phi(s)$, where $\beta=\pi/2$, $\phi(b)=0$ and $\phi(1)=1$. This function solves the equality in \eqref{e:super} in radial coordinates and is at most $H$ on the boundary. Since $\phi(2b)\gtrsim(\log 2)/\log(1/b)$, the minimum principle at $T=0$, $s=2b$ gives the second inequality.
\end{proof}
Apply the two inequalities to the same scalar energy and use \eqref{e:top}--\eqref{e:bottom}. Cancelling $a^2$ and restoring the normalization gives
\begin{equation}\label{e:scalar}
 \|U(T)f\|_{L^p([1,2]\times\T_{100}^n)}\lesssim D_R^{2/p}\|f\|_p .
\end{equation}
This holds on the whole annulus. Use a fixed smooth angular partition on a slightly enlarged annulus; its convolution kernels have uniformly bounded $L^1$ norms after dilation and periodization. For bounded $R$ only finitely many frequencies occur.

\medskip
\begin{prop}\label{e:spacetime}
Let $f_\theta$ have frequencies in the preceding annulus within angle $C R^{-1/2}$ of directions separated by at least $cR^{-1/2}$. Then
\begin{equation}\label{e:rswave}
 \left\|U(T)\sum_\theta f_\theta\right\|_{L^p([1,2]\times\T_{100}^n)}
 \lesssim D_R^{(2+n/2)/p}
 \left\|\left(\sum_\theta|f_\theta|^2\right)^{1/2}\right\|_p .
\end{equation}
\end{prop}
\begin{proof}
For bounded $R$, sum \eqref{e:scalar} over the directions. Otherwise a finite covering and packing in balls of radius $2CR^{-1/2}$ give finitely many colors with disjoint supports in a common small chart; fix one color. Write
\[
 f=\sum_\theta f_\theta,\qquad f_\sigma=\sum_\theta\sigma_\theta f_\theta,
 \qquad \sigma_\theta\in\{-1,1\},
\]
with independent equiprobable signs. Unless all terms vanish, normalize $\|f\|_2=1$. Orthogonality gives $\|f_\sigma\|_2=1$ for every choice of signs. Thus \eqref{e:top}--\eqref{e:max} hold for all signed sums with the same constants, frame, fiber and regularizer.
\noindent Fix $s=1$. For given auxiliary coordinates call a cap near if $|v_\theta-\operatorname{Re}W|\le C_0\sqrt{D_R/R}$, where $v_\theta$ is the slope of its center. There are at most $O(D_R^{d/2})$ near caps. For the remaining caps, \eqref{e:gauss}, the lattice-point count $O(R^n)$ and Parseval give
\[
 \left|\sum_{\theta\ {\rm far}}\mathcal A_{f_\theta}\right|^2
 \lesssim R^{n+d}e^{-c C_0^2D_R}\le C R^{-50n+2}
\]
if $C_0$ is large enough. After the positive convolution and cutoff this error is absorbed by $\nu$. Apply Cauchy--Schwarz to the near caps and use the real-linear identity $\mathbb E_\sigma|\mathcal A_{f_\sigma}|^2=\sum_\theta|\mathcal A_{f_\theta}|^2$. Then pointwise on the fiber,
\begin{equation}\label{e:dom}
 \mu_f\le B_*\,\mathbb E_\sigma\mu_{f_\sigma},
 \qquad B_*=C D_R^{d/2}\ge1 .
\end{equation}
\noindent Let $u$ maximize \eqref{e:max} for $f$ and put $X_0=\int_\Omega(-u)\mu_f\,d\zeta$. Then $0\le F_f\le X_0$ and $0\le\mathcal E(u)\le X_0$. For $0<t\le1$, the function $tu$ is an admissible test for every signed problem since $D_{tu}=(1-t)B+tD_u>0$. The rank-one determinant identity in \cite[Lemma 3.2, (3.7)]{Wave} gives
$\det D_{zu}=z^n\det D_u+z^{n-1}(1-z)\,\mathsf C(D_u):B,\quad 0\le z\le1,$
where $\mathsf C$ is the cofactor matrix, $A:B=\operatorname{Re}\operatorname{tr}(AB)$, and both terms are nonnegative. In $\mathcal E(tu)$, absorbing the factor $t$ in the inner integral gives $\int_0^t\det D_{zu}\,dz$. The ratios of the two terms to their integrals on $[0,1]$ are $t^{n+1}$ and $t^n(n+1-nt)$, respectively. In particular,
$\mathcal E(tu)\le(n+1)t^n\mathcal E(u).$
Use $tu$ in \eqref{e:max} for $f_\sigma$ and average. By $-u\ge0$ and \eqref{e:dom},
\[
 \mathbb E_\sigma F_{f_\sigma}
 \ge (t/B_*-(n+1)t^n)X_0.
\]
With $t=[2(n+1)B_*]^{-1/(n-1)}$, we obtain, for every $T$ and $|\tau|=1$,
\begin{equation}\label{e:energysign}
 F_f\lesssim B_*^{n/(n-1)}\mathbb E_\sigma F_{f_\sigma}
 \lesssim D_R^{n/2}\mathbb E_\sigma F_{f_\sigma}.
\end{equation}
Apply the first inequality of \eqref{e:two} to $f$, then \eqref{e:energysign}, and finally the second inequality of \eqref{e:two} to each $f_\sigma$. With subscripts on the corresponding energies,
\[
 \begin{aligned}
 a^2\int_1^2\|U(T)f\|_p^p\,dT
 &\lesssim D_R M_f(1)
 \lesssim D_R^{1+n/2}\mathbb E_\sigma M_{f_\sigma}(1)\\
 &\lesssim D_R^{2+n/2}\mathbb E_\sigma H_{f_\sigma}(0,2b)
 \lesssim D_R^{2+n/2}a^2\mathbb E_\sigma\|f_\sigma\|_p^p .
 \end{aligned}
\]
Khintchine's inequality and homogeneity prove \eqref{e:rswave}.
\end{proof}

Starting with the periodic estimate \eqref{e:scalar}, we follow the extension argument in \cite[Section 9]{Wave}, keeping track of the logarithmic loss and the freedom to translate tubes.
\noindent Fix $0\le\psi\in C_c^\infty((1,2))$, $\psi\ne0$, and $\chi\in C_c^\infty((1/2,2))$ equal to one near $1$. Put
\begin{equation}\label{e:mult}
 \begin{aligned}
 m_R(\xi)&=\chi(|\xi|/R)\wh\psi(|\xi|-R),\\
 m_R(D)f&=\int_1^2\psi(T)e^{iRT}U(T)\chi(|D|/R)f\,dT .
 \end{aligned}
\end{equation}
By H\"older's inequality and \eqref{e:scalar}, $\|m_R(D)\|_{L^p(\T_{100}^n)\to L^p(\T_{100}^n)}\lesssim D_R^{2/p}$. Let $K_R$ be the Euclidean inverse Fourier transform of $m_R$. Then
$|K_R(x)|\le C_M R^{-M}(1+|x|)^{-M}\qquad (|x|\ge4)$
for every $M$. This follows by repeated integration by parts in $\eta=\xi/R$ in the phase $R(x\cdot\eta-T|\eta|)$ of \eqref{e:mult}. For $1/2\le |x|\le3$,
\begin{equation}\label{e:kernel}
 K_R(x)=c_n R^{d/2}|x|^{-d/2} e^{iR|x|}\psi(|x|)
           +O(R^{d/2-1}),\qquad c_n\ne0 .
\end{equation}
Spherical stationary phase gives the two terms $(\rho|x|)^{-d/2}e^{\pm i\rho|x|}$ up to constants and an error $O((\rho|x|)^{-d/2-1})$ ($\rho=|\xi|$). Replace $\rho^{d/2}$ by $R^{d/2}$ using the first absolute moment of $\wh\psi$; removing the cutoff gives a rapidly decreasing error. Fourier inversion yields $\psi(\pm|x|)$, with only the positive sign nonzero.
\noindent Write $Eg(X)=\int_{\mathbb S^{n-1}}e^{iX\cdot\omega}g(\omega)\,d\sigma(\omega)$. On $[-50,50)^n$ take $f_R(r\omega)=e^{-iRr}\psi(r)g(\omega)$ and extend it periodically. The torus convolution kernel is the periodization of $K_R$. If $L\ge1$, $R\ge4L$ and $|X|\le L$, the preceding tail estimate bounds all noncentral translates. Since
$|r\omega-X/R|=r-X\cdot\omega/R+O(L^2/R^2)\quad(1\le r\le2),$
we obtain from \eqref{e:kernel}
\[
 R^{-d/2}m_R(D)f_R(X/R)
 = c'_n Eg(-X)+O\big((1+L^2)R^{-1}\|g\|_1\big),
 \quad c'_n=c_n\int r^{d/2}\psi(r)^2\,dr\ne0 .
\]
Choose $R=(4+L)^{3+n/p}$. The error has $L^p(B(0,L))$ norm at most $C\|g\|_p$, and $R^{n/p-d/2}=1$. Modulation of $g$ translates the center of the ball. Hence
\begin{equation}\label{e:ext}
 \|Eg\|_{L^p(B(z,L))}\lesssim [\log(2+L)]^{2/p}\|g\|_{L^p(\mathbb S^{n-1})}.
\end{equation}

\noindent Put $u=p/2=n/(n-1)$ and $D(\delta)=\log(2/\delta)$ for $0<\delta\le1$. Let $T_j$ be tubes of length one, radius $C\delta$ and centers $a_j$, with $\delta$-separated directions $\omega_j$. For sufficiently small $c>0$, define
\[
 C_j=\{\omega\in\mathbb S^{n-1}:|\omega-\omega_j|<c\delta\},\qquad
 g_j(\omega)=e^{-i\delta^{-2}a_j\cdot\omega}\1_{C_j}(\omega).
\]
These caps are disjoint. For $x\in T_j$, the phase difference from the cap center is at most $Cc+c^2/4$, since $1-\omega\cdot\omega_j=|\omega-\omega_j|^2/2$. Thus $|Eg_j(\delta^{-2}x)|\gtrsim\delta^d$ on $T_j$. First restrict the centers to one unit cube, so the tubes lie in a ball of fixed radius. For $b_j\ge0$ apply \eqref{e:ext} to $\sum_j\sigma_j\sqrt{b_j}g_j$ on the ball dilated by $\delta^{-2}$, take the $p$th moment in the signs and change variables. By Khintchine's inequality and disjointness of the caps,
\[
 \delta^{dp-2n}\int_{\R^n}\left(\sum_j b_j\1_{T_j}\right)^u
 \lesssim D(\delta)^2\delta^d\sum_j b_j^u .
\]
Since $dp=2n$, summing over the cubes of centers by bounded overlap gives
\begin{equation*}
 \left\|\sum_j b_j\1_{T_j}\right\|_u
 \lesssim D(\delta)^{4/p}\left(\delta^d\sum_j b_j^u\right)^{1/u}.
\end{equation*}
Duality with $u'=n$ controls the $\ell^n(\delta^d)$ norm of the tube averages. On a maximal $\delta$-net, choose centers approaching the supremum in each direction. Fixed enlargements of the radius and, where necessary, twice the length cover the tubes in neighboring directions. A tube of twice the length is covered by two unit tubes. The directional cells have area $O(\delta^d)$. Thus, for the supremum $\mathcal K_\delta$ of normalized tube averages over translations in each direction,
\begin{equation}\label{e:kak}
 \|\mathcal K_\delta g\|_{L^n(\mathbb S^{n-1})}
 \lesssim D(\delta)^{4/p}\|g\|_{L^n(\R^n)}.
\end{equation}
\noindent Let $\mathcal P_\delta g(x)$ be the directional supremum of averages of $|g|$ on the $\delta$-neighborhood of $x+u\omega$, $1/2\le u\le1$. Restrict $x$ to a unit cube $Q$ centered at zero by translation. After coordinate permutations we need only consider $|\omega_n|\ge n^{-1/2}$ with fixed sign. Write $x=(x',t_0)$ and fix $t_0$. For small $\delta$ the integration region is in $5Q$ and satisfies $1/(4\sqrt n)\le |y_n-t_0|\le2$. The projective map
\[
 (y',y_n)\longmapsto(Y',Y_n)=
 \left(\frac{y'}{y_n-t_0},\frac1{y_n-t_0}\right)
\]
is uniformly bi-Lipschitz there and maps the axis to the line $Y'=\omega'/\omega_n+x'Y_n$, with direction $(x',1)/|(x',1)|$ independent of $\omega$. Its image is covered by a bounded number of unit tubes in that direction of radius $C_n\delta$. With the slice and sign fixed, the transformed function is the same for all $x'$ and $\omega$. By change of variables its $L^n$ norm is at most $C\|g\|_{L^n(5Q)}$. The surface Jacobian from $x'$ to the direction is bounded above and below on the cube. Apply \eqref{e:kak}, integrate in $t_0$ and sum the $n$th powers over $Q$. For larger $\delta$ use ball averages. Hence
$\|\mathcal P_\delta g\|_n\lesssim D(\delta)^{4/p}\|g\|_n .$
A tube containing $x$ is covered by a tube centered at $x$ with doubled dimensions. After rescaling split the two half-rays into portions $\rho/2\le u\le\rho$ for dyadic $\delta\le\rho\le1$ and a remaining ball of radius $O(\delta)$. The normalized contributions are bounded by $C\rho$ times dilates of $\mathcal P_{\delta/\rho}$ and $C\delta$ times a ball average. The operator norm is at most
\[
 C\delta+C\sum_{\rho} \rho [\log(2\rho/\delta)]^{4/p}
 \lesssim D(\delta)^{4/p}.
\]
Taking $\delta$ comparable to $q^{-1}$ proves \eqref{NK} uniformly in the length scale. For fixed tube dimensions the bound also holds on the torus by periodic extension: cut off the periodic function to a large cube, apply the Euclidean estimate on the cube minus the boundary strip of the tube diameter, divide by the volume and let the cube expand.

\medskip
To prove \eqref{RS}, dilate the frequencies by $R=q^2$. The shell is $\big| |\xi|-R\big|\le C$, with cap radius $O(R^{-1/2})$ in direction. Constants allow arbitrary fixed enlargements. First work on $\T_{100}^n$ with trigonometric polynomials $f_\theta$ having these supports.
\noindent Each cap is contained in a box
$\xi=R\theta+s\theta+\sqrt R\,z,\qquad z\perp\theta,\qquad |s|,|z|\le C_1 .$
Choose a smooth cutoff $\rho_\theta$ equal to one on this box, supported in its double, with uniform derivative bounds in $(s,z)$. On the double box,
$|\xi|-R=\frac{2s+|z|^2+s^2/R}{\sqrt{(1+s/R)^2+|z|^2/R}+1}$
has uniformly bounded derivatives of every order. Choose $\psi$ in \eqref{e:mult} with integral one and support sufficiently close to a fixed $T_0\in(1,2)$ that $|e^{iT_0 v}\wh\psi(v)-1|\le1/2$ throughout the bounded range of $v=|\xi|-R$. For large $R$, $\chi$ equals one on these boxes. Define
\[
 g_\theta=(\rho_\theta/m_R)(D)f_\theta,\qquad
 m_R(D)g_\theta=f_\theta ,
\]
extending the symbol by zero outside the double box. Its Euclidean convolution kernel is bounded in modulus by
$C_M R^{d/2}(1+|x\cdot\theta|+\sqrt R\,|x-(x\cdot\theta)\theta|)^{-M}.$
by integration by parts in the box coordinates. Periodizing this majorant gives a positive kernel $B_\theta$ of uniformly bounded integral. For $0\le w\in L^n(\T_{100}^n)$, Cauchy--Schwarz gives
\[
 \int\sum_\theta|g_\theta|^2w
 \lesssim\int\sum_\theta|f_\theta|^2\,\sup_\varphi (B_\varphi*w).
\]
Decompose the majorant into tube averages of length $2^j$ and width $2^j/\sqrt R$, $j\ge0$, up to fixed changes of size, with coefficients $O(2^{-j(M-n)})$. Take $M>n$, apply the periodic version of \eqref{NK} termwise and dualize with $(p/2)'=n$. We obtain
\begin{equation}\label{e:inverse}
 \|(g_\theta)_\theta\|_{L^p(\ell^2)}
 \lesssim D_R^{2/p}\|(f_\theta)_\theta\|_{L^p(\ell^2)} .
\end{equation}
The frequency supports have not increased. Apply \eqref{e:mult}, H\"older's inequality in time, \eqref{e:rswave} and \eqref{e:inverse} to obtain
\begin{equation}\label{e:period}
 \left\|\sum_\theta f_\theta\right\|_p
 \lesssim D_R^{(2+n/2)/p}\|(g_\theta)_\theta\|_{L^p(\ell^2)}
 \lesssim D_R^{(4+n/2)/p}\|(f_\theta)_\theta\|_{L^p(\ell^2)} .
\end{equation}
Here the losses come from the energy comparison and the square root of the tube loss; \eqref{NK} uses only \eqref{e:scalar}.
\noindent Let $f_\theta$ now be Schwartz functions on $\R^n$ with the dilated frequency supports. By dilating a smooth compactly supported function in frequency and normalizing, choose a Schwartz function $\eta$ with compact Fourier support satisfying $|\eta|\ge1$ on $Q=[-50,50)^n$. For $z\in\Z^n$ and $\alpha$ uniform on $[0,2\pi/100)^n$, put
\[
 G_{\theta,z,\alpha}(x)=\sum_{k\in\Z^n}e^{-i\alpha\cdot(x+100k)}
       \eta(x+100k-100z)f_\theta(x+100k).
\]
These are periodic trigonometric polynomials. At the lattice frequency $\xi$, their Fourier coefficients are $100^{-n}$ times the Fourier transform of $\eta(\cdot-100z)f_\theta$ at $\xi+\alpha$. The frequency supports are enlarged by a bounded amount, allowed in \eqref{e:period}. By orthogonality,
\[
 \mathbb E_\alpha e^{i\alpha\cdot(x+100z)} G_{\theta,z,\alpha}(x)
 =\eta(x) f_\theta(x+100z).
\]
Apply Jensen's inequality on $Q$ and then \eqref{e:period}. The square function of the periodized family is at most
\[
 C\sum_{k\in\Z^n}(1+|k-z|)^{-n-1}
       \left(\sum_\theta|f_\theta(x+100k)|^2\right)^{1/2}.
\]
Apply Young's inequality on $\Z^n$ to the sum of $p$th powers over $z$, then integrate over $Q$. This proves \eqref{e:period} on $\R^n$. For general band-limited $L^p$ functions, multiply by a Schwartz cutoff tending to one with Fourier support shrinking to zero, allowing a fixed enlargement. Rescale by $R=q^2$ to obtain \eqref{RS}. For bounded $q$ the number of directions is bounded and the tube averages are controlled by ball averages. This completes the proof of Proposition \ref{euclidean}.\hfill$\square$

\clearpage
\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China
(Nos. 12571109 and 12371105). It was also supported by the National Key Research and Development Program of China (No. \mbox{2022YFA1005700}).

\section*{AI disclosure}
OpenAI's ChatGPT (Codex, GPT-6) assisted with the literature search, the development and verification of mathematical arguments, and the preparation of the English text and \LaTeX{} source.

\end{document}